\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Angular momentum and almost sure completeness for Newtonian bodies}}
\title{Angular momentum and almost sure\\ completeness for Newtonian bodies}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 2, 2027}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\rank}{rank}
\newcommand{\R}{\mathbb R}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\usepackage[title]{appendix}
\begin{document}
\maketitle
\begin{abstract}
For $N\ge3$ Newtonian bodies of arbitrary fixed positive masses in dimension $d\ge2N-4$, almost every initial state gives a collision-free classical solution for all real time.
This extends Barry Simon's question in three dimensions, keeping the inverse-distance potential.
If the angular momentum matrix about the center of mass has rank greater than $2N-6$, a finite endpoint requires a collision of exactly one pair.
For seven, eight, nine and ten bodies we lower the sufficient dimension to six, eight, twelve and fourteen, respectively.
The hand proofs in Appendices I and J track pair binding energy through repeated encounters and estimate the volume of states in which a departing body approaches another particle.
Lean checks the general rank and dimension results using a confined-collision estimate from Graham's and Tanaka's Lean developments.

This work has not yet been reviewed by experts.
The proofs, the Lean formalization and the text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
What prevents escape in finite time? For $N$ bodies we use the rank of the $d\times d$ skew-symmetric angular momentum matrix $L$. Merging a pair means replacing it by its total mass at its center of mass with that center's velocity. At fixed energy the internal angular momentum lost in merging a closest pair is $O(\sqrt r)$ at separation $r$. The remaining rank is at most $2N-4$. A second merger leaves $N-2$ bodies and rank at most $2N-6$. If the original rank exceeds $2N-6$, it is at least $2N-4$ by parity. Then the second-smallest distance controls how fast a pair's binding energy (the negative of its relative energy) can grow.

Fix $N\ge3$, $d\ge2$ and masses $m_i>0$. For distinct positions $q_i\in\R^d$ and velocities $v_i$ consider
\[
 \dot q_i=v_i,\qquad \dot v_i=\sum_{j\ne i}m_j\frac{q_j-q_i}{|q_j-q_i|^3}.
\]
Write $\bar q,\bar v$ for the center-of-mass position and velocity. With $a\wedge b=ab^{\mathsf T}-ba^{\mathsf T}$ put
\[
 L=\sum_i m_i(q_i-\bar q)\wedge(v_i-\bar v).
\]
Write $z$ for the initial positions and velocities, with positions distinct, and $x$ for the classical solution through $z$ from time zero towards the endpoint under consideration.
\begin{theorem}\label{thm:main}
(a) If $\rank L>2N-6$, at each finite endpoint of the maximal classical solution all positions have limits and exactly one unordered pair has equal limits.
\par (b) If $d\ge2N-4$, for Lebesgue almost every initial state with distinct positions in full phase space the solution exists without collision for all real times.
\end{theorem}

We call the conclusion of part (b) almost sure completeness. In dimension $d\ge2N-4$ almost every state has $\rank L\ge2N-4$. Part (a) then leaves only collisions, which Fleischer and Knauf \cite{FK} show occur on a null set.

For fixed $m_i>0$ and potentials $-m_im_j/|q_i-q_j|$, Lebesgue almost every state in full phase space also gives a collision-free classical solution for all real times in four further ranges. The hand proofs cover $N=7,d=6$ and $N=8,8\le d\le11$ (Theorem~\ref{slow:theorem}, Appendix~\ref{sec:slow}), and $N=9,d=12,13$ and $N=10,d=14,15$ (Theorem~\ref{nine:result}, Appendix~\ref{sec:nine}). Lean checks Theorem~\ref{thm:main} and several auxiliary lemmas (Section~\ref{sec:formal}).

Simon \cite[Problem 1A]{Simon} asked for a proof that in three dimensions the set of initial states without global solutions ``has measure zero in $\R^{6N}$''. For three bodies there, Painlev\'e ruled out noncollision singularities. Weierstrass stated and Sundman proved that triple collision requires zero angular momentum \cite[\S4]{AD}. Together these give part (a) in that case.

Saari (1977) \cite{Sa} proved almost sure global existence for two, three and four bodies in dimensions two and three. For four bodies Fleischer (2018) \cite{Fl} treated inverse powers $0<\alpha<2$. Knauf (2018) \cite{Kn} proved an asymptotic velocity theorem in $d\ge3$. Graham \cite[Corollary 1]{five} obtained almost sure global existence for four Newtonian bodies in $d\ge2$ and five in $d\ge4$, and in \cite[Theorem 1]{G} for six in $d\ge4$ and seven in $d\ge7$.

For three bodies in $\R^4$, Albouy and Dullin \cite[\S4 and (8)]{AD} bounded all mutual distances away from zero at fixed energy and fixed angular momentum $L$ of rank four. Alagappan \cite[item 13]{A} announced that a finite singularity forces rank at most $2N-4$, giving almost sure completeness for $d\ge2N-2$. That deposit states the results without proofs. For eight bodies Theorems~\ref{thm:main} and~\ref{slow:theorem} lower fourteen to twelve and then eight.

The use of distance to matrices of lower rank goes back to the same work of Albouy and Dullin and the closest-pair argument for six bodies in Graham \cite[Theorem 1]{G}. For a related use of two small contributions to angular momentum for seven bodies in dimensions ten and eleven see Graham \cite[Appendix H, Lemma 16]{G}. A single merger leaves open binary collision at rank $2N-4$. The second bounds the second distance below in terms of the largest binding energy, floored at one. For sufficiently large binding the maximizing pair is uniquely closest, and the bound on the second distance gives at most exponential growth of the binding energy.

On a bounded time interval, fixed nonzero angular momentum in a plane bounds projected inertia away from zero. For $\rank L\ge2r$ with $r=N-4$, this excludes a forest of four sufficiently short edges. See the hand argument in Remark 2 after Lemma~\ref{tools:plane} and the proof of Proposition~\ref{expand:grid}. We then use the stopping rule of the preprint submitted by Tanaka \cite[\S3]{Tanaka} and the weighted departure method of Graham \cite[\S3 and Appendix C]{G}, with additional restrictions on successive approaches.

\section{Proof of Theorem \ref{thm:main}}
Work in the center-of-mass frame. The total momentum vanishes and $L$ is constant by cancellation of the torques of each pair. Differentiation gives the conserved energy
\[
 H=K-\sum_{i<j}\frac{m_i m_j}{r_{ij}},\qquad
 K=\tfrac12\sum_i m_i |v_i|^2,\qquad r_{ij}=|q_i-q_j|.
\]
Put $\mu_{ij}=m_i m_j/(m_i+m_j)$ and define the relative energy $e_{ij}$ of the pair and the largest binding energy $B$, with a floor of one, by
\[
 e_{ij}=\tfrac12\mu_{ij}|v_i-v_j|^2-\frac{m_i m_j}{r_{ij}},\qquad
 B=\max\{1,\max_{i<j}(-e_{ij})\}.
\]
Let $r\le R$ be the two smallest distances, one entry per unordered pair, including ties. In the next two lemmas and their proofs, constants may depend on the individual solution and its endpoint $T$, but are uniform in time along that solution. The positive constant $C$ may change from line to line.

\begin{lemma}\label{lem:isolation}
If $\rank L>2N-6$ and $T$ is a finite endpoint of the maximal solution, then there exists $c>0$ for this solution such that $R\sqrt B\ge c$ from time zero up to but excluding $T$.
\end{lemma}
\begin{proof}
Suppose $R\le1$. At a fixed time replace a closest pair $i,j$ by their mass at their center with the velocity of that center. Expanding the two quadratic expressions shows that $K$ decreases by $\frac12\mu_{ij}|v_i-v_j|^2$ and $L$ loses
$\mu_{ij}(q_i-q_j)\wedge(v_i-v_j)$.
Since $K\le C/r$, this matrix has Frobenius norm at most $C\sqrt r$. The remaining kinetic energy is
\[
 H-e_{ij}+\sum_{\{a,b\}\ne\{i,j\},\,a<b}\frac{m_a m_b}{r_{ab}}
 \ \le\ C(B+1/R).
\]
Take a second pair realizing $R$. If it shares a body with the first pair, replace that body by the first pair's center of mass. In either case two distinct bodies remain to be merged, at distance at most $R+r$ by the triangle inequality. Merging these masses costs at most $CR\sqrt{B+1/R}$ in angular momentum norm.

The remaining $N-2$ masses have zero mass averages of both position and velocity. Their position and velocity vectors therefore span a space of dimension at most $2(N-3)$, containing the range of their angular momentum matrix. The distance $\delta$ from $L$ to matrices of that rank or less is positive by closedness. Thus
\[
 0<\delta\le C(\sqrt R+R\sqrt B).
\]
Whenever $\sqrt R<\delta/(2C)$, we have $R\sqrt B\ge\delta/(2C)$. Otherwise $R\sqrt B\ge R\ge(\delta/(2C))^2$ since $B\ge1$. For $R>1$ we have $R\sqrt B>1$ directly.
\end{proof}

\begin{lemma}\label{lem:cap}
If $\rank L>2N-6$ and $T$ is a finite endpoint of the maximal solution, then $B$ is bounded from time zero up to but excluding $T$.
\end{lemma}
\begin{proof}
Whenever $B$ exceeds a sufficiently large fixed $B_0>1$, a maximizing pair has distance at most $C/B<R/2$ by Lemma \ref{lem:isolation}. It is uniquely closest. Every other pair has $-e_{ab}\le C/R\le C\sqrt B/c<B$ for large $B$, so the maximizer is locally unique. The accelerations on its members due to all other masses differ by at most $Cr/R^3$. Indeed their joining segment stays at distance at least $R/2$ from every other body, and the derivative of $u/|u|^3$ has operator norm $2/|u|^3$. The mutual acceleration cancels the derivative of the potential in $e_{ij}$. Hence, using $K\le C/r$ for $r\le1$,
\[
 |B'|\le C|v_i-v_j|r/R^3\le C\sqrt r/R^3\le CB^{-1/2}B^{3/2}=CB.
\]
Integrating $(\log B)'$ from time zero or the last crossing of $B_0$ in either direction gives $B(t)\le \max(B(0),B_0)\exp(C|t|)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Suppose first that $\rank L>2N-6$ and the forward endpoint $T$ is finite. Then $r\to0$. Otherwise at times tending to $T$ every distance would exceed a fixed positive number and energy would bound all speeds. On balls of uniform radius about those states the field and its derivative are uniformly bounded, independently of the positions. Local existence and uniqueness would continue the solution past $T$.

By Lemmas~\ref{lem:isolation} and~\ref{lem:cap}, $R$ stays bounded below. Thus near $T$ a fixed pair is closest by continuity. The proof of Lemma \ref{lem:isolation} bounds the kinetic energy after merging, hence the speeds of the center and the other bodies. Their positions have limits. Both members approach the limit of the merged position, and $R$ rules out any other coincidence. The center of mass moves affinely, and time reversal gives the backward assertion.

For $d\ge2N-4$ it suffices to make one minor of order $2N-4$ of $L$ nonzero at one state. This minor is then a nonzero polynomial in the initial data, whose zero set has measure zero. Form the two lists $\sqrt{m_i}q_i,\sqrt{m_i}v_i$ and apply the same orthogonal change of basis in the label index to both, taking the last basis vector proportional to $(\sqrt{m_i})_i$. The sum of wedges is invariant, and deleting the last term subtracts the center motion. The remaining $N-1$ pairs of vectors can be prescribed freely. Take $N-2$ pairs of successive coordinate vectors with disjoint supports and the last pair zero. The leading minor of order $2N-4$ is then one.

We use the full phase volume consequence of Fleischer and Knauf \cite[Theorem 2.5]{FK}. For $N\ge2$, $d\ge2$ and fixed positive masses with this potential, consider initial states with distinct positions and canonical momenta. Those for which the forward solution ends in finite time with all positions converging form a Lebesgue null set. The Newtonian inverse-distance potential satisfies their hypotheses. The maps $(q_i,v_i)_i\mapsto(q_i,\pm m_i v_i)_i$ are invertible linear maps. By time reversal and part (a), the two pullbacks exclude finite forward and backward endpoints, respectively, for almost every state.
\end{proof}

\section{Sufficient dimensions}\label{sec:table}

Let $D(N)$ be the first positive integer dimension in which almost sure completeness holds for every choice of positive masses. Let $D_\infty(N)$ require it in that dimension and every higher one. The exceptional set may depend on the masses. Embedding a solution into higher dimension puts it in a null subset of the larger phase space, so we assume no monotonicity. Table~\ref{tab:bounds} gives the best bounds we know, including reported results, with
$L_0\le D(N)\le D_\infty(N)\le U$.
\par For seven through ten bodies Theorems~\ref{slow:theorem} and~\ref{nine:result}, together with Theorem~\ref{thm:main} and Graham \cite[Theorem 1]{G}, give $U=6,8,12,14$, respectively. For every $N\ge7$ the dimensions $4\le d<U$ remain open here.
\begin{table}[ht]
\centering
\begin{tabular}{crrl}
\hline
Bodies $N$ & $L_0$ & $U$ & Source of sufficiency from $U$ up\\
\hline
1 & 1 & 1 & Free motion\\
2 & 2 & 2 & Relative angular momentum\\
3 & 2 & 2 & Theorem~\ref{thm:main}\\
4 & 2 & 2 & Graham \cite[Corollary 1]{five}, see also \cite{Sa,Fl,Kn}\\
5 & 2 & 2 & OpenAI \cite[Theorem 1.1(i)]{OA}, Graham \cite[Corollary 1]{five}\\
6 & 4 & 4 & Graham \cite[Theorem 1]{G}\\
7 & 4 & 6 & Theorem~\ref{slow:theorem}, Graham \cite[Theorem 1]{G}\\
8 & 4 & 8 & Theorems~\ref{slow:theorem} and~\ref{thm:main}\\
9 & 4 & 12 & Theorems~\ref{nine:result} and~\ref{thm:main}\\
10 & 4 & 14 & Theorems~\ref{nine:result} and~\ref{thm:main}\\
$\ge11$ & 4 & $2N-4$ & Theorem~\ref{thm:main}\\
\hline
\end{tabular}
\caption{Lemma~\ref{table:elementary} gives $L_0=2$ for $2\le N\le5$. The five-body upper bound uses reported results in dimensions two and three and the lower bound of four uses the escapes reported in \cite[Theorem 1.1(i)]{OA}. The columns give bounds on the two thresholds, not a classification at intermediate dimensions.}
\label{tab:bounds}
\end{table}

The first two rows follow from elementary bounds.
\begin{lemma}\label{table:elementary}
For $N=1$ both thresholds equal one. For $N=2$ both equal two.
For every $N\ge2$ and every choice of positive masses, almost sure completeness fails in one dimension.
\end{lemma}
\begin{proof}
For one body the solution is affine. For two in $d\ge2$ the conserved wedge of the relative position and velocity is nonzero outside a polynomial null set. Its squared norm is at most $C(r^2+r)$ by energy at separation $r$. Hence $r$ stays bounded below, velocities stay bounded and continuation applies. Conversely for $N\ge2$ in one dimension take strictly ordered positions with the leftmost body moving faster to the right than the rightmost. While the solution is regular the order persists. The span is concave with negative initial derivative by attraction at both extremes. It cannot stay positive up to the zero of its initial tangent. This open set has positive volume.
\end{proof}

For $N=2,3,4$ see also Saari in $d=2,3$ and for $N=4$ see Fleischer and Knauf (Section~1). In dimensions two and three we use the statement in \cite[Theorem 1.1(i), \S1.1]{OA} for Liouville volume on the full phase space, including center-of-mass motion. It reports almost sure completeness through five bodies and positive volume of finite-time escapes from six bodies on. These are classical solutions with the Newtonian force. Normalizing total mass $M$ to one amounts to using time $\sqrt M\,t$ and dividing velocities by $\sqrt M$. This and the passage between velocities and momenta preserve null sets. For five bodies in three dimensions see also the preprint submitted by Tanaka \cite[Theorem 1.1]{Tanaka}. In the center-of-mass frame the preprints sponsored by Ashish Bora also treat four bodies in dimensions two and three \cite[Theorem 1.1]{B4} and five in dimension three \cite[Theorem 1.1]{B5} for ranges of powers including the Newtonian case.

A lower bound on projected inertia rules out too many independent short edges. We stop when a triple reaches a prescribed radius and track the pair's binding energy across encounters. For seven and eight bodies we group slow departures and sum the signed changes within each group. For nine and ten we exclude by phase volume the outgoing passages that could bring another body back too soon. Notation is local to each argument.

\section{Formal verification}\label{sec:formal}

In \texttt{RankThreshold}, Lean checks both lemmas used in Theorem~\ref{thm:main}. The theorem \texttt{simple\_binary} proves (a) for each solution $x$ from $z$ that cannot continue through the given endpoint. For (b), \texttt{global} proves \texttt{Claim}, existence for all real times with distinct positions for almost every regular state. Uniqueness on compact intervals (\texttt{Cited.Segment.unique}) identifies the classical solution.

The printed proof uses Fleischer and Knauf \cite{FK}. For \texttt{global}, at a finite endpoint of generic rank, binding stays bounded, positions stay bounded and the second distance stays bounded below. Exhaustion by boxes and scales puts such initial states in the null sets of \texttt{NBody.confined\_null}. We reuse the \texttt{NBody} development accompanying Graham \cite[Appendix H]{G}. It generalizes \cite[Proposition 2.3(ii)]{Tanaka} via \cite[\S4]{five} and includes modules directly adapted under the MIT license from the five-body Lean project maintained by Toru Tanaka. Both axiom checks list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In the \texttt{lean/} directory of the \href{https://doi.org/10.5281/zenodo.25888468}{Zenodo archive for this paper} (select version 2), run \texttt{lake exe cache get} and \texttt{lake build}. There \texttt{Challenge.lean} restates Theorem~\ref{thm:main} and specializes it, for instance to eight bodies in dimension twelve. See \texttt{Supplement.lean} for Lemmas~\ref{table:elementary}--\ref{tools:plane}, \ref{incident:tool1}, \ref{incident:transfer}--\ref{expand:displacement} and~\ref{exterior:flight}. Lean checks their statements, sometimes by different proofs. Other appendix arguments, including Theorems~\ref{slow:theorem} and~\ref{nine:result}, are by hand. Table~\ref{tab:bounds} also uses the cited literature.

\begin{appendices}

\section{Volume and separation estimates}\label{sec:tools}
Unnumbered supporting arguments are by hand. G with B.1 or D.4 means Graham \cite{G}. Other bare appendix letters refer to this paper. We work forward on compact boxes of regular initial data up to a fixed time horizon $T$. We can exhaust the regular set by countably many such boxes. We can further restrict to compact subsets on which a specified nonzero singular value of $L$ stays above a positive constant whenever the claimed rank is generic. Indeed, for $2r\le\min(d,2N-2)$ use $r$ disjoint coordinate planes, with a position and a velocity along their two axes in each of $r$ independent mass-normalized relative modes. This makes a minor of order $2r$ nonzero. Time reversal treats the other endpoint. In Appendices~\ref{sec:core}, \ref{sec:aim} and the power comparison of~\ref{sec:across}, $m$ means $N-4$, $N-3$ and $\max(x,e_1,0)$ respectively.

The center variables stay in fixed boxes and we suppress them. In relative coordinates, momenta are conjugate unless velocities are specified. For a pair of masses or groups with relative position $x$ and reduced mass $\mu$, $p_x=\mu\dot x$. Its kinetic term is $|p_x|^2/(2\mu)$. For a triple $C$ use a closest pair with this coordinate, its center $g$ and the remaining particle $f$. Put $y=q_f-q_g$, $p=\mu_y\dot y$, and $\Lambda=x\wedge p_x+y\wedge p$. Write $H_C$ for the internal energy in the triple center frame. All Jacobi changes used here have constant nonzero Jacobian. Angular momentum is the sum of the relative wedges, invariant under a linear change of relative positions with the inverse transpose on momenta. Throughout, $\lesssim$ allows constants depending on the boxes, masses, dimension, horizon and fixed comparison constants. The large parameter $v$ tends to infinity. A power saving absorbs any fixed number of logarithms.
\subsection*{Occupation and tight pairs}
For a nonnegative phase function $a$ and initial set $D$,
\[
 \int_D\int_0^{\min(T,T_z)}a(\phi_t z)\,dt\,dz
 \le T\int a(z)\,dz ,
\]
where $T_z$ is the forward lifetime. At each time the surviving flow is injective and preserves volume by the zero divergence of the smooth vector field on the regular set. This proves the bound by Tonelli's theorem. It applies to enlarged measurable sets of instantaneous states, even if our use of the estimate concerns only orbits ending by $T$. Thus a crossing carrying charge at least $c$ costs at most the right side divided by $c$ in initial volume. For estimates tending to zero we can take a common subsequence along which charges tend to zero almost everywhere, by summable bounds and Markov's inequality. On each orbit ending by $T$, events requiring an unbounded speed or an arbitrarily small separation move into every final time interval by compactness of earlier subintervals.

We recall Graham \cite[Appendix A.1--2]{G}. When no triple is within a fixed large multiple of $v^{-2}$ and no pair has binding greater than $v^2$, group pairs within $v^{-2}$. The pairs are disjoint, their internal energies are bounded below by $-v^2$, and all intergroup potentials are $O(v^2)$. Energy bounds group speeds by $Cv$ and pair internal energies above by $Cv^2$. The same reasoning works for any fixed enlargement of the grouping radius with corresponding triple exclusion. Thus tight momenta are $O(|x|^{-1/2})$. On such an interval each particle moves at most $10v^{-2}$ in time $\delta v^{-3}$ for sufficiently small fixed $\delta$. Stop at the first violation. Two partners would make an initial triple within $42v^{-2}$. A partner once met stays within $41v^{-2}$, so its pair center speed is $O(v)$. Use center travel plus $2v^{-2}$ between first and last contact and the unpaired bound otherwise. This improves the provisional displacement. For the mass inertia $I$ about the center, kinetic energy $K$ and total energy $E$, $I''=2K+2E\ge-C$. Taylor's inequality back to zero gives $I\lesssim1+|I'|$. At the time in question $|I'|\lesssim 1+v\sqrt I$ by grouping, so positions are $O(v)$ even after repeated restarts.

At fixed positions and other momenta the total energy confines $|p_x|^2$ to an interval of bounded length. For $|x|\lesssim v^{-2}$ and $|p_x|\lesssim|x|^{-1/2}$ the volume in $(x,p_x)$ is at most
\[
 C\int_0^{Cv^{-2}} r^{d-1-(d-2)/2}\,dr\lesssim v^{-d-2}.
\]
Another tight pair with internal energy $O(v^2)$ costs $O(v^{-d})$ even with weight $1+|p_x|/v$, by inserting $v^2(1+r^{-1/2}/v)$ in the integral. For fixed caps on the remaining variables and internal energies, a finite ending under these bounds is null. Some distance approaches zero on a sequence by continuation. A crossing at distance in $[\xi,2\xi]$ takes at least $c_v\xi^{3/2}$, while its volume is $O_v(\xi^{(d+2)/2})$. Sum over disjoint pair choices and use occupation, then let $\xi$ decrease to zero. Countably enlarged fixed caps are allowed.

\subsection*{Triangular coordinates}
For $k\le d$ relative modes $(X_i,P_i)$ with $\sum X_i\wedge P_i$ in a ball of fixed radius about any prescribed bivector, use Graham \cite[Appendix A.3]{G}. Outside a null set write
$X_i=\sum_{j<i}t_{ji}e_j+r_i e_i$ in its Gram--Schmidt frame, $r_i>0$. Successive polar coordinates give density a constant times $\prod r_i^{d-i}$ in these entries and frame measure. Write $P_{ij}=P_i\cdot e_j$. In each normal direction solve the $k$ angular components for the normal momenta with determinant $\prod r_i$. In the frame use components $i,j$ for $i<j$ in descending order of $i$, solving for $P_{ij}$ with coefficient $r_i$. The remaining terms are
$\sum_{\ell>i}(X_\ell\cdot e_i)P_{\ell j}-\sum_{\ell\ge j}(X_\ell\cdot e_j)P_{\ell i}$.
This cancels the density exactly. We may integrate in bounded angular errors, free lower triangular momenta including the diagonal, and flat triangular positions. A translation fixed by earlier variables changes no factor. Positions and momenta $O(W)$ thus cost $O(W^{k(k+1)})$. For a last position of size $O(U)$ we can replace $W^k$ by $U^k$. Alternatively integrate this mode first at cost $O((WU)^d)$ and translate the angular ball for the rest. Together these give
\[
 C W^{k(k-1)}\min\{(WU)^k,(WU)^d\}.
\]

\subsection*{Outgoing Kepler coordinates}
We spell out Graham \cite[Appendices C.1 and C.3]{G}, allowing $sw^2$ merely larger than a sufficiently large constant. On an outgoing slab suppose $|y|\asymp s$, $|p|\asymp w$, $p\cdot y\gtrsim sw$, $|y\wedge p|\lesssim\lambda$. Start the reference pair at $(y,p)$ with $\dot Y=P/\mu_y$, $\dot P=-kY/|Y|^3$, $k>0$ fixed.
\begin{lemma}\label{tools:kepler}
Take $m=1/\mu_y>0$, $s,w>0$ and a unit vector $e$ along $y$, with
$e\cdot y\ge s$, $m e\cdot p\ge2w$ and $sw^2\ge6km$.
These normalizations hold after decreasing the lower scales by fixed factors for $sw^2$ sufficiently large.

(a) A forward reference orbit exists and every such orbit has the same limit $p'=P(\infty)$, with $|y\wedge p'|\le(3/2)|y\wedge p|$.

(b) At fixed $y$ the map $p\mapsto p'$ is bi-Lipschitz on this domain. The correction has Lipschitz constant at most $1/2$, the map at most $3/2$ and its inverse at most two.

(c) Write $d=n+2$ with $n\ge0$. For $v>0$, $\lambda\ge0$, fix $A,B,C\ge0$ and $\delta>0$. Integrate on any measurable set of $(y,p,x,p_x)$ satisfying the outgoing conditions above with $e=y/|y|$, $|y|\le Bs$, $|p|\le Cw$, $|y\wedge p|\le\lambda$, and
\[
 v^2\le |x|^{-1}-K,\quad K\ge0,\qquad |p_x|\le A|x|^{-1/2},\qquad
 a(y,p,x)\le |p_x|^2\le a(y,p,x)+\delta
\]
for some $K$ at each point and a fixed function $a$.
The integral of $|p|^3/(sv^2)$ is $O(v^{-d-2}w^2\lambda^{d-1}(w/v)^2)$ before restrictions on the direction and size of $p'$ within the shell.
\end{lemma}
\begin{proof}
Lean names below are relative to \texttt{RankThreshold}. Use \texttt{scattering}, \texttt{correction\_map} and \texttt{kepler} in \texttt{Outgoing}. The projection grows at speed at least $w$ since the impulse up to first failure is at most $k/(sw)$. Subtract two such motions on the common half-space. The kernel for the difference of impulses has integral $2km\int_0^\infty t(s+tw)^{-3}dt\le1/6$ times the supremum momentum difference. Taking transverse components gives the same estimate against the initial transverse speed.
For (c), divide the binary binding by the coefficient of $1/|x|$ and absorb fixed constants in $v$. Then $K$ is the nonnegative kinetic term in these units. At fixed outer data a bounded total energy interval gives the displayed interval for $|p_x|^2$. The bound in \texttt{Outgoing.kepler} has powers $v^{-n-4}\lambda^{n+1}$, as required since $n=d-2$.
\end{proof}
\subsection*{Remark 1 (proved by hand)} In $C+\alpha y$ below, $C$ is the mass center of the triple. A scalar $C$ in an estimate still denotes a constant.
When the binary has binding $\gtrsim v^2$ and $|p_x|\lesssim |x|^{-1/2}$, integrate it first by the energy shell at cost $O(v^{-d-2})$. Change $p$ to $p'$ at bounded cost. Write $y=t'p'+e$, $e\perp p'$, $|e|\lesssim\lambda/w$, $t'\asymp s/w$. At fixed $p'$ the measure is $|p'|\,dt'\,de$. Thus the charge $|p|^3/(sv^2)$ costs at most
\[
 C v^{-d-2}w^2\lambda^{d-1}(w/v)^2
\]
times the outer volume and the allowed fraction of a $Cw$ ball in $p'$. Indeed the inner factors after the binary are $s(\lambda/w)^{d-1}w^d w^3/(sv^2)$. At fixed $t'$ and fixed sheared outer variables one may use the fraction of momenta allowed for some admissible $e$. Alternatively choose a measurable orthonormal frame on $p'^\perp$ and impose a uniform fraction bound at fixed transverse coordinates in that frame. At fixed $t'$ subtract $t_0=\mu_y t'$ times velocity from each outer position, a shear preserving volume and the outer wedge sum. An exterior edge of separation $L_0$ and velocity $V$ now has separation $L_0-t_0V$, with unchanged wedge. For a point at $C+\alpha y$ with corrected velocity $\dot C+\alpha p'/\mu_y$, its relative separation from an outsider after the same subtraction is, up to orientation, $X-\alpha e$, where $X$ measures the sheared outsider from the sheared center. The corresponding velocity is $u-\alpha p'/\mu_y$ with $u$ relative to the center. Passing to $X$ in a wedge costs at most $C(\lambda/w)|V|$. When needed we retain this error. Here and below $C$ in a position formula denotes the mass center of the triple.

\subsection*{Projected momentum}
A restriction on reachable states will give a uniform lower bound on singular values of the position matrix.
\begin{lemma}\label{tools:momentum}
In a fixed unit direction write $x_i,u_i$ for projected positions and velocities. If a proper nonempty set $A$ lies above all other labels by a gap $D>0$, then
\[
 \sum_{i\in A}m_i u_i\ge -C(1+D^{-1/2}).
 \tag{P}\label{tools:P}
\]
\end{lemma}
\begin{proof}
For \texttt{Shadow.momentum\_box} maximize $\sum_A m_i(x_i-b)+a\,m(A)^2$ over subsets, total mass $M$. Insertion and deletion force gaps $\ge a(m_i+m_j)$ at a maximizing cut. Thus active second derivatives are $\ge-C/a^2$ by cancellation. Adding $Ct^2/(2a^2)$ makes the maximum convex (increase $C$ slightly and test a chord at an interior maximum). Comparing backward slopes over $a^{3/2}$ at scales $a,2a$ costs $O(a^{-1/2})$ since the values differ by at most $aM^2$. Double to one or use the initial bound near zero. Take $b$ the lowest upper position and $a=D/(2M)$ so the given split maximizes.
\end{proof}
In particular for two groups with relative state $(Y,U)$, $R=|Y|$, $W=|U|>0$, $J=|Y\wedge U|$, suppose $Y\cdot U\le-RW/2$. Collapse them to their joint center, and let $A$ now be the span of all remaining relative positions, allowing other groups as well. If all groups, including any others collapsed in forming this span, have diameter at most $\delta$ and $b=\operatorname{dist}(Y,A)$, then
\[
 b\lesssim\delta+J/W+R/W+(R/W)^{2/3}.
\]
Indeed when $b\gg\delta$ project along the normal component of $Y$. The two groups are extreme with gaps $\gtrsim b$ from the rest. Apply \eqref{tools:P} at both ends. The projected relative velocity is at least $-C(1+b^{-1/2})$ and at most $-Wb/(2R)+J/R$, giving the result.

\subsection*{A lower bound on the position matrix}

\begin{lemma}\label{tools:plane}
Use positions relative to the center of mass.

(a) For a fixed plane with orthonormal basis $e,f$, put $I_P=\sum_i m_i|\operatorname{proj}_P q_i|^2$, $\ell=|e^{\mathsf T}Lf|$. Uniformly in the plane,
\[
 \kappa\ell\le I_P'+C(I_P^{1/4}+I_P^{1/2})
 \tag{Q}\label{tools:Q}
\]
for some $\kappa>0$.

(b) If $r\ge1$ and $\rank L\ge2r$ on the compact box, the $r$th largest singular value of the centered mass-weighted position matrix stays bounded below by a positive constant.
\end{lemma}
\begin{proof}
The declarations \texttt{Shadow.centered\_Q} and \texttt{Shadow.centered\_singular} implement the following argument.
At an instant choose axes $a,b$ in this plane so every nonzero projected difference has both coordinate magnitudes at least $\kappa$ times its length. Each difference excludes rotations of total length $O(\kappa)$, so a small fixed $\kappa$ works. Keep the axes fixed in computing the derivative. Order by decreasing $a$ coordinate. At every positive consecutive gap $D$ let $U,V$ be the two components of the momentum of the upper set. Both directions $a\pm(\kappa/2)b$, normalized, give a gap $\gtrsim D$ across the same split. Thus $(\kappa/2)|V|\le U+C(1+D^{-1/2})$. Multiply by $D$ and sum. By zero total momentum and summation by parts, $\sum D V=\sum m_i(a\cdot q_i)(b\cdot v_i)$ and likewise for $U$ with $a$ twice. Add the inequality with axes interchanged. The two signed cross sums control $\ell$ by the triangle inequality, the diagonal sums give $I_P'/2$, and every gap is $O(\sqrt{I_P})$. This proves \eqref{tools:Q}.

For $\ell\ge\eta>0$, $I_P$ starts uniformly positive by compactness and has positive derivative whenever sufficiently small. Suppose $\rank L\ge2r$ on our compact box. In every subspace of dimension $d-r+1$ there is a plane with $\ell\ge\eta$ uniformly. Otherwise by compactness a limiting subspace has zero skew restriction, giving rank at most $2(r-1)$ by separating the rows and columns outside it. At any instant take the subspace perpendicular to $r-1$ leading left singular vectors of $Q=(\sqrt{m_i}q_i)_i$. Every plane there has $I_P\le2\sigma_r(Q)^2$, with singular values in decreasing order. The uniform bound applied from time zero to the selected fixed plane therefore gives $\sigma_r(Q)\gtrsim1$ throughout.
\end{proof}
\subsection*{Remark 2 (proved by hand)}
In particular $N-r$ short edges forming a forest are impossible below a fixed length. Replacing each component by its mass center would give a matrix of rank at most $r-1$ within a constant times that length. For $r=N-3$, at a sufficiently small triple all other separations are bounded below. The $N-3$ exterior Jacobi positions treating the triple as one point have least singular value bounded below, by the same perturbation estimate in mass-normalized coordinates. For $r=N-4$ the conclusion instead excludes a forest of four short edges.

\section{Averaging between encounters and volume estimates for triples}\label{sec:ordinary}
Work in the center frame on a compact set of regular initial data, with
fixed positive masses and time horizon \(T\).  Write \(h=v^{-2+\epsilon}\),
\(\lambda=vh\), with \(0<\epsilon<1\) fixed.  On an ordinary interval
every triple has mass radius \(S\ge h\) and every pair has internal energy
at least \(-v^2\).  All estimates extend by continuity to the ends of
such intervals.  The stopping test always uses the actual pair energies,
including at a restart.

For the selected pair let \(g\) be its center, \(x\) its relative
position, \(p_x\) the conjugate momentum, \(\mu\) the reduced mass and
\(k\) the mass product.  Put
\[
 e=\frac{|p_x|^2}{2\mu}-\frac{k}{|x|},\qquad
 \widehat e=e/v^2,\qquad
 D=\min_j |Y_j|,\qquad U=\min_{i<j}|Y_i-Y_j|,
\]
where \(Y_j=q_j-g\) and both minima range over the other particles.
We make the construction on the band
\(\mathcal B=[-1.4,-.2]\) of values of \(\widehat e\), with room to
extend it to an open neighborhood.  Even on \([-2,-.1]\) we have
\[
 |x|\lesssim v^{-2},\qquad |x||p_x|\lesssim v^{-1},
 \qquad D\gtrsim h .
\]
Indeed the first two inequalities follow from the energy of the pair,
and adjoining any other particle gives the third by the triple test.

We use the grouping estimates of Appendix~\ref{sec:tools}.  Pairs within
a fixed multiple of \(v^{-2}\) are disjoint and will be called tight.
Take the multiple large enough to include the selected pair on the
enlarged band.
The grouping gives $O(v)$ speeds except inside tight pairs. Use the scaled difference $B_1$ of the true and merged exterior potentials (divide by $v^2$).
\begin{lemma}\label{ordinary:averaging}
Let \(R=v^2D\), \(\rho=v^2\min(D,U)\) and \(r=v^2|x|\).
On the band \(\mathcal B\) with \(U\gtrsim h\), for each fixed integer
\(n\ge4\) there is a smooth scaled energy \(\mathcal A\) satisfying
\begin{equation}\label{ordinary:average}
 |\mathcal A-\widehat e|\lesssim R^{-3},\qquad
 |\dot{\mathcal A}|\lesssim v^3\rho^{-n}/r .
\end{equation}
The dot denotes physical time.  On any collection of \(J_0\) disjoint
ordinary intervals of total length at most \(T\),
\begin{equation}\label{ordinary:virial}
 \sum_I\int_I \mathbf{1}_{\mathcal B}(\widehat e)\,\frac{dt}{r}
 \lesssim T+v^{-3}J_0 .
\end{equation}
In particular if \(J_0=O_T(v^3)\), the integral of
\(|\dot{\mathcal A}|\) over its indicated region is \(o(1)\) for
\(n\epsilon>3\), and that of \(v^2|\dot{\mathcal A}|\) is \(o(1)\)
for \(n\epsilon>5\).
\end{lemma}

\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.
We give the details of G, Appendix B.1, equation (5), for the enlarged
band and any fixed number of slow variables.  Use scaled coordinates
\(\xi=v^2x,\ \pi=p_x/v,\ Z_j=v^2Y_j\), with scaled conjugate slow
momenta \(P\) and time \(\tau=v^3t\).  The Hamiltonian in these units is
\[
 \mathcal H=\widehat e+H_0(Z,P)+B_1(\xi,Z),\qquad
 \widehat e=|\pi|^2/(2\mu)-k/r,\qquad r=|\xi|.
\]
Here \(H_0\) has a fixed positive kinetic form and the potential with
the pair replaced by its mass at \(g\).  The difference \(B_1\) of the
true and merged exterior potentials has zero constant and linear terms
in \(\xi\), since the first moment about \(g\) vanishes.  For bounded
\(\xi\), Taylor's formula for inverse distance gives
\[
 |B_1|\lesssim r^2R^{-3},\qquad
 |\partial_\xi B_1|\lesssim rR^{-3}.
\]
All fixed orders of \(\xi\) derivatives are \(O(R^{-3})\) and each
slow position derivative gains a factor \(O(\rho^{-1})\).  These bounds
hold on balls of radius \(c\rho\) in \(Z\), with \(R,\rho\) evaluated
at the center and \(c>0\) sufficiently small.

Freeze an energy parameter \(E\), put \(\eta=H_0-E\), and consider
\[
 K_E=r(\mathcal H-E)=r\bigl(|\pi|^2/(2\mu)+\eta\bigr)-k+rB_1 .
\]
On \(K_E=0\) we have \(\eta=-\widehat e-B_1\) in a compact positive
interval.  Enlarge that interval and the bounds on \(E,P\) by fixed
margins.  With \(b=(2\mu\eta)^{1/2}\), the time-one flow generated by
\(-(u\cdot z)\log b\) sends new pair variables to
\((\xi,\pi)=(u/b,bz)\), shifting the slow variables by the flow of
\(-\log b\) for time \(u\cdot z\).  Both \(\eta\) and \(u\cdot z\)
are invariant under the change.  The unperturbed part becomes
\[
 \omega J-k,\qquad \omega=(2\eta/\mu)^{1/2},\qquad
 J=|u|(1+|z|^2)/2 .
\]
Regard \(z,-u\) as position and momentum.  The cotangent lift of inverse
stereographic projection identifies \(J\) with cotangent norm on the
unit \(d\)-sphere.  Its flow \(\phi_t\) has period \(2\pi\) by great
circle motion.  We work on a compact annulus \(0<c_1\le J\le c_2\)
containing the required set in its interior, since
\(\omega J=k-rB_1\) on the energy surface.

The perturbation is smooth across the omitted pole.  Indeed
\(|u|=2J/(1+|z|^2)\), and the entries of \(u\) and \(u\cdot z\) are,
up to sign, covector evaluations on translations and dilation.  In the
chart \(z'=z/|z|^2\) these fields are
\(|z'|^2 e_i-2z'_i z'\) and \(-z'\), respectively, with \(e_i\) the
coordinate vectors.  In particular the slow shift has bounded duration.
It changes \(Z\) by \(O(1)\) and \(P\) by \(O(\rho^{-2})\), since the
slow potential gradients are \(O(\rho^{-2})\).  The same estimates
hold with any fixed number of derivatives in the rescaled slow balls,
\(P,E\) and the compact annulus charts, by differentiating the flow
equations over bounded times.  Thus the transformed perturbation
\(rB_1\) is \(O(R^{-3})\) in these norms.

For completeness put \(M_j=R^{-3}\rho^{3-j}\).  A fast Poisson bracket
multiplies the two size bounds and a slow bracket gains a further
\(\rho^{-1}\), allowing one derivative of each factor.  Suppose the
remainder is \(L=O(M_j)\) and all perturbation terms already retained
are \(O(M_3)\) and commute with \(J\).  Use the time-one flow of
\[
 \chi=\frac{1}{2\pi\omega}\int_0^{2\pi}(t-\pi)L\circ\phi_t\,dt .
\]
With \(\dot f=\{f,H\}\) for the flow of \(H\), integration by parts gives
\(\{\chi,J\}=(L-\langle L\rangle)/\omega\), where the brackets
\(\langle\ \rangle\) denote circle average.  Pullback therefore replaces
\(L\) by \(\langle L\rangle\) modulo \(O(M_{j+1})\).  The bracket with
\(\omega\) is slow, products \(M_3M_j\) are \(O(M_{j+1})\), and the
second order integral remainder has this bound since the first bracket
is \(O(M_j)\) and the vector field of \(\chi\) is \(O(M_j)\) in the
rescaled charts.  The same argument bounds derivatives, starting with
sufficiently many for the fixed number of steps.  Shrink the enlarged
domains by a fixed margin at each step.  The balls serve only to
estimate the flows, so the formulas agree on overlaps.

Transporting \(J\) back at order \(n\) gives \(\widetilde J=J+O(M_3)\)
in regularized variables, with \(\{\widetilde J,K_E\}=O(M_n)\).
Take \(\mathcal A=-\mu k^2/(2\widetilde J^2)\) at \(E=\mathcal H\).
The relation for \(\omega J\) gives
\(\mathcal A=-\eta+O(M_3)=\widehat e+O(M_3)\).  Since \(E\) is constant
on the orbit and \(X_{K_E}=rX_{\mathcal H}\) there, division by \(r\)
and \(M_n\le\rho^{-n}\) give \eqref{ordinary:average}.

For \eqref{ordinary:virial} take a smooth nonnegative \(\zeta\) equal
to one on \(\mathcal B\) and supported in \((-2,-.1)\).  No lower
bound on \(U\) is needed.  In scaled time,
\[
 \frac{d}{d\tau}\bigl(\zeta(\widehat e)\xi\cdot\pi\bigr)
       =\zeta(\widehat e)k/r+O(1).
\]
Indeed the Kepler terms give \(2\widehat e+k/r\), the tidal force is
\(O(rR^{-3})\), and \(r|\pi|\) is bounded on the support, so the
derivative of the cutoff is bounded there.  The primitive is bounded.
Integrate once on each entire ordinary interval and return to physical
time.  This proves \eqref{ordinary:virial} and the assertions on variation
since \(\rho\gtrsim v^\epsilon\) wherever averaging is used.
\end{proof}

Write $F=\widehat e+B_1$, $\mathcal P=1+\sum |p_a|/v$ over other tight pairs, $\widetilde D=(\sum m_j/|Y_j|)^{-1}$. Tidal work gives $|\dot{\widehat e}|\lesssim v^{-3}D^{-3}$. In $F$ it cancels, leaving gradients $O(v^{-6}D^{-4})$ in the exterior positions. In both $F$ and $\widetilde D$ subtract the two gradients per mass across a tight pair of length $l$. Its internal contribution relative to the center bound is $O(l|p_a|/(vD))=o(1)$. Hence $|\dot F|\lesssim v^{-5}D^{-4}$ and $|\dot{\widetilde D}|\lesssim v$. On an ordinary segment with $-1.1\le\widehat e\le-.35$, all outsider separations and distances to $g$ except $|y|$ at least $c/v$, $v^2\mathcal A$ differs from $e$ by $O(v^{-4}|y|^{-3}+v^{-1})$ and $\operatorname{Var}(v^2\mathcal A)=o(1)$ for $n\epsilon>5$.
We now give the volume bound for the remaining rates.  All volumes are
Lebesgue volumes, with the conserved quantities in fixed bounded sets
and with the center variables suppressed.  Write \(m=N-3\), and assume
\(2\le m\le d\).  Constants in dyadic shells may be enlarged by fixed
factors.
\begin{lemma}\label{ordinary:second}
On the ordinary band suppose \(h\lesssim u_0\lesssim v^{-1}\).
On \(U\le2u_0\) and a dyadic \(D\) shell the phase volume with weight
\(\mathcal P\) is at most a constant times
\begin{equation}\label{ordinary:second-volume}
 v^{-d-2}(vu_0)^d v^{m(m-1)}
      \min\{(vD)^d,(vD)^m\}.
\end{equation}
Suppose in addition that \(U=o(D)\), \(D\lesssim v^{-1}\), and that
only the selected pair and the pair realizing \(U\) can be tight.
Take the nearest outsider, replacing it by the center of the \(U\)
pair if it belongs to that pair.  A bound \(L\lesssim v\) on the
speed of this point relative to \(g\) gains a factor \((L/v)^d\)
in \eqref{ordinary:second-volume}.
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

Pay $v^{-d-2}$ for the selected shell, $(vu_0)^d$ for the $U$ pair (if tight, $v^{-d}$ even with weight), and $v^{-d}$ for each further tight pair. After merging there is a vector of length $O(D)$ to the nearest outsider. If $U\gg D$ retain the actual nearest difference alongside the $U$ edge, extending the forest to relative coordinates with bounded multiples of $v$ for conjugate momenta. Apply the triangular estimate to the remaining $j\le m$ modes. For $vD\le1$ the small factor is $(vD)^d$, otherwise the bound increases with $j$. In the last assertion integrate the short center mode first at cost $(DL)^d$.
\end{proof}

For a triple with center \(C\) choose a closest pair, breaking ties
by label.  Use its \(x,p_x,g\) as above, and let \(y=q_f-g\) for the
third member \(f\), with conjugate momentum \(p\) and reduced mass
\(\mu_y\).  Thus
\[
 S^2=\mu|x|^2+\mu_y|y|^2,\qquad
 \Lambda=x\wedge p_x+y\wedge p .
\]
The outer points are \(C\) and the \(m\) exterior particles.  Let \(Q\)
be their least separation.  Assume \(S\lesssim1\), \(S\le cQ\) for
a sufficiently small fixed \(c\), and \(|\Lambda|\lesssim\lambda\).
Take the outer positions and momenta to be \(O(v)\).  We give the
form of Graham \cite[(12)]{G} needed without a bound on the third body's speed and
with restrictions on directions or on an outer edge.
\begin{lemma}\label{ordinary:shell}
At fixed outer variables, on a dyadic \(S\) shell the inner volume is
\(O(S^{d+1})\).  Write
\[
 w=\max(S^{-1/2},|p|),\qquad
 W=\max(w,|P_1|,\ldots,|P_m|),
\]
where \(P_i\) are the outer Jacobi momenta.  On dyadic \(w,W\) shells
the inner volume is also bounded by
\begin{equation}\label{ordinary:inner}
 C_1 W^{-d-2} S w\lambda^{d-1}.
\end{equation}
If \(|x|\lesssim v^{-2}\) is imposed one may replace \(W\) in the
negative power by \(\max(W,v)\).  If the radial component of \(p\)
along \(y\) ranges over length \(O(B)\), one may replace the factor
\(w\) by \(B\).  A restriction of \(y/|y|\) to a fraction \(\alpha\)
of the sphere at fixed outer variables multiplies the bound by
\(\alpha\).
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

The other two sides and $|y|$ are comparable to $S$ by shortest-side choice. Energy gives $|x|\lesssim W^{-2}$ and a $2d$-momentum shell of volume $O(|x|^{1-d})$. Integration gives $S^{d+1}$, or $S^{d-1/2}$ with crossing weight $|\dot S|/S\lesssim |x|^{-1/2}/S$. For the refinement put $\nu=y/|y|$ and replace $p_\perp$ by $\delta=p_\perp+\iota_\nu(x\wedge p_x)/|y|$, of size $O(\lambda/S)$, with unit Jacobian. At fixed $\delta$ and radial momentum the kinetic form in $p_x$ has nonnegative minimum and Hessian at least $\mu^{-1}I$. Completing squares gives shell volume $O(|x|^{1-d/2})$. Integrate to $W^{-2}$ or the smaller cutoff, then pay $S^d(\lambda/S)^{d-1}$ times radial length, uniformly in direction.
\end{proof}

On $s\le S\le2s$, $|x|\lesssim v^{-2}$, $v^2s\ge1$, $|p|\le B$, $B\ge s^{-1/2}$, we have $S\dot S=x\cdot p_x+y\cdot p$, hence $|\dot S|\lesssim B$. The area formula and occupation bound the integrated number of crossings averaged in level by $C_T V\alpha v^{-d-2}B^2\lambda^{d-1}$ for outer volume $V$. Critical levels are null. Since $I\lesssim 1+|\dot I|$ and $|\dot I|\lesssim W\sqrt I+1$ by the same identity, outer positions are $O(B_0)$ for $B_0=\min(v,W)$. Thus $Q\asymp U$ costs $B_0^{m(m-1)}\min((B_0U)^d,(B_0U)^m)$ outside, or for a prescribed edge in position and velocity balls of radii $L,P_0$ pay $B_0^{m(m-1)}(LP_0)^d$ by fixing it first. Above $Cv$ we have $w=W$, giving geometric summation.

\section{Incident edges on an outgoing passage}\label{sec:incident}
On a slab of radius $\sigma$ use $m=N-3$ and assume
\begin{equation}\label{incident:slab}
\begin{gathered}
 S\asymp\sigma\lesssim1,\quad \dot S\ge0,\quad
 e_x=\frac{|p_x|^2}{2\mu_x}-\frac{m_1m_2}{|x|}\le-cv^2,
 \quad |\Lambda|\lesssim\lambda,\\
 v^{-2}=o(\sigma),\qquad v^{-1}\lesssim\lambda\lesssim1,\qquad
 |p|\asymp w,\quad 1\le w\lesssim v,\\
 \lambda=o(\sigma w),\quad \sigma w^2\ge C_* .
\end{gathered}
\end{equation}
Here \(m_1,m_2\) are the binary masses, \(c>0\) is fixed, the outer
positions and velocities are \(O(v)\), and \(C_*\) is sufficiently
large for the fixed constants. We do not require the separation
assumption of Lemma~\ref{ordinary:shell} for this slab.
Binding gives \(|x|\lesssim v^{-2}\) and
\(|p_x|\lesssim |x|^{-1/2}\). In particular \(|x||p_x|\lesssim v^{-1}\).
Thus \(|y\wedge p|\lesssim\lambda\) and the radial identity forces
\(y\cdot p\gtrsim\sigma w\).
Write $Y,P$ for the Kepler reference orbit from $y,p$ (mass parameter $1/\mu_y$ in the velocity law). Take $p'=P(\infty)$ as above with $k=m_fM_g$, $M_g=m_1+m_2$. Write $y=t'p'+e_\perp$, $t_0=\mu_y t'\asymp\sigma/w$. The tail impulse gives
\begin{equation}\label{incident:tail}
 |P(t)-p'|\lesssim\frac1{w(\sigma+wt)},\qquad
 \left|Y(t)-\frac{t+t_0}{\mu_y}p'\right|
 \lesssim E_0,\qquad E_0=\frac{\lambda}{w}+\frac{\log(2v)}{w^2}.
\end{equation}

Call an edge between outsiders an O edge and an edge from \(f\) or
\(g\) to an outsider an F edge. Orient F edges towards the outsider.
For \(j=f,g\) write \(q_j=C+\alpha_j y\), where
\(\alpha_f=M_g/(m_f+M_g)\) and \(\alpha_g=-m_f/(m_f+M_g)\).
For the initial physical difference \(L_i\) on the collapsed
configuration and its velocity \(u_i\), set
\begin{equation}\label{incident:lines}
 X_i=L_i-t_0u_i,\quad V_i=u_i+\theta_i p',\quad
 A_i(t)=X_i+(t+t_0)V_i,\qquad J_i=|X_i\wedge V_i| .
\end{equation}
Here \(\theta_i=0\) on O and \(\theta_i=-\alpha_j/\mu_y\) on F
from \(j\). On O this is \(L_i+tu_i\). On F it uses the free
motion of \(C\) and the affine approximation in
\eqref{incident:tail}. We always test the exact line wedge \(J_i\).
The initial transverse error is part of the trajectory estimate.

Two F edges to the same outsider are called siblings. They have the
same \(X_i,u_i\), and their coefficients are nonzero and of opposite
sign. Their lines differ at equal times by a vector of length
$\asymp (t+t_0)w$.
At any two times a convex combination canceling $p'$ gives the collapsed separation at the mean time. Incidence means sharing a vertex after collapse. Recompute the shear on changing slab.

\paragraph{Counting lines.}
After paying $v^{-d-4}\lambda^{d-1}w^4$ we integrate in the sheared modes and $dp'/w^d$. One evaluation in radius $r$ and speed $H$ costs $v^{m(m-1)}(rH)^d$ by fixing that mode first. For F with $|X|\asymp U$, $J\le B$, $|V|\lesssim H$, put $D_1=\min(H,B/U)$, $B_1=U(w+D_1)$. The cost up to logarithms is
\[
 v^{m(m-1)}HU B_1^{m-1}\min(1,B_1)^{d-m}\min(1,D_1/w)^{d-1}.
\]
Take this mode first in triangular order. Bounding $r_1P_{1j}$ by $O(B_1)$ costs $B_1^{m-1}/\prod_{j>1}r_j$ in the free first column by the triangular angular equations, and $\min(1,B_1)^{d-m}$ in normal errors. Inverse heights integrate logarithmically (discard heights below $v^{-A}$ by flat volume for arbitrarily large $A$). The $p'$ tube has transverse radius $O(D_1)$ and axial fraction $O(\min(1,H/w))$, reducing the free axial length $O(w+H)$ to $O(H)$.

For lengths $r,R$ at $u\le t$ with speed bounds $H,K$ dominating one and the respective radii, put $\alpha=r/H,\ \beta=R/K$ and $D=\max(t-u,\alpha,\beta)$, optionally clipping $\alpha$ to $t+t_0$ in this maximum. Round $u$ down and $t$ up on the two meshes and move out another $\min(\alpha,D')$ and $\beta$ respectively for dyadic $D'\in[D,2D)$. If $D<\alpha$ then $t\le D$ so the first move is still $O(D)$. The shifted times $s_i$ (add $t_0$) have gap comparable to $D$, with $O(HKD/(rR))$ choices. Siblings cost $v^{m(m-1)}HK(rR/D)^{d-1}$ by the evaluation determinant $|s_2-s_1|^d$. Distinct incident edges cost
\[
 v^{(m-2)(m-1)}(HK)^mD^{m-d}(rR)^{d-1},
\]
with extra factor $\min(1,(H/w)^{d-m+1})$ for a clipped mesh and at least one F. Indeed write $A$ for the inverse Gram matrix of the mass-normalized difference rows, $b=A\theta$. With $X_i+s_iV_i$ fixed, the angular sum on their span $\sum A_{ij}X_i\wedge u_j$ has quadratic part
$A_{12}(s_2-s_1)V_1\wedge V_2+\sum s_i b_i V_i\wedge p'$.
The shared mass gives $A_{12}\ne0$, and $b_2\ne0$ for an F since the two F coefficients are equal or of opposite signs and the shared reciprocal mass is smaller than either diagonal of the Gram matrix. Fix $p'$ and complete a translated wedge with coefficient of size $D$. Put it last among $m-1$ modes, paying $D^{-d}(DHK)^{m-1}$ by flat coordinates. Alternatively fix $V_1$ and pay $(H/w)^d s_2^{-d}(s_2wK)^{m-1}$ since $s_2\ge D$ on the clipped mesh.

\begin{lemma}[Upper energy of a perturbed pair]\label{incident:tool1}
On a regular interval starting at \(a\), suppose a relative position \(z\ne0\) satisfies
\[
 \ddot z=-\kappa z/|z|^3+F,\qquad
 E=|\dot z|^2/2-\kappa/|z|,\qquad \kappa>0.
\]
Let \(H\ge1,\ b\ge H^{-2},\ D_*(t)=b+H(t-a)\) for \(t\ge a\).
If \(|z(a)|\lesssim b,\ E(a)\le C_1H^2\) and
\(|F(t)|\le\delta D_*(t)^{-2}\) with \(\delta\) sufficiently small,
then
\[
 E(t)\le C_2H^2,\qquad |z(t)|\lesssim D_*(t).
\]
If in addition \(|z(a)|\gtrsim H^{-2}\), then
\(|z(t)-z(a)|\lesssim H(t-a)\).
\end{lemma}
\begin{proof}
In \texttt{Incident.upper\_energy}, impose a large cap and integrate speed outside $b$ to get the radius bound. On a last rise from half the cap, $(z\cdot\dot z)'\gtrsim H^2+1/|z|$. Since $|z\cdot\dot z|\lesssim HD_*$, each dyadic $D_*\asymp D$ gives path length $O(D)$ by Cauchy--Schwarz. Work sums to $O(\delta/b)$, too small. Starting above a multiple of $H^{-2}$ gives bounded speed $O(H)$ until halving, after which the elapsed time absorbs the initial radius.
\end{proof}
Use the initial state \eqref{incident:slab} and let \(t\) denote
elapsed time from that state. For each F edge let \(\ell_i\)
be its actual length, measured to the center for an edge to \(g\).
Set
\[
 P_F(u)=\sum_{i\ \mathrm{F}}\ell_i(u)^{-2},\qquad
 E_q=\frac{v^{-4}}{\sigma^3 w},\qquad n=y(0)/|y(0)|.
\]
For \(j=f,g\) let \(B_j\) be its individual line,
\[
 B_j(t)=C(0)+t\dot C(0)+\alpha_j(t+t_0)p'/\mu_y .
\]
Together with the free outsider lines these give \eqref{incident:lines}.
\begin{lemma}[Binding, projection and comparison]\label{incident:tool2}
On a regular interval from zero suppose the binary binding stays
within a factor two of its initial value,
\(n\cdot y(t)\ge c_2(\sigma+wt)\) for a sufficiently small fixed
\(c_2>0\), and \(v^{-2}=o(\inf_{i,t}\ell_i(t))\).
Then
\begin{align}
 |e_x(t)-e_x(0)|
 &\lesssim v^{-1}\left(\frac1{\sigma^2 w}
                +\sum_{i\ \mathrm{F}}\int_0^t\ell_i(u)^{-3}\,du\right),
                  \label{incident:binding}\\
 |p(t)-p(0)|&\lesssim\frac1{\sigma w}+\int_0^t P_F(u)\,du .
                  \label{incident:projection}
\end{align}
If the right sides are respectively \(o(v^2)\) and a sufficiently
small fraction of \(w\), both provisional bounds improve strictly
and \(\dot S\asymp w\). For \(j=f,g\) one has
\begin{align}
 |q_j(t)-B_j(t)|&\lesssim E_0+t E_q
                   +\int_0^t(t-u)P_F(u)\,du ,\label{incident:position}\\
 |\dot q_j(t)-\dot B_j|&\lesssim
 \frac1{w(\sigma+wt)}+E_q+\int_0^t P_F(u)\,du .
                  \label{incident:velocity}
\end{align}
The last two inequalities have a stopped form. For \(0\le a\le t\),
assume the hypotheses only through \(a\). Then
\begin{align}
 &\big|q_j(a)+(t-a)\dot q_j(a)-B_j(t)\big| \notag\\
 &\qquad\lesssim E_0+t E_q+
       \int_0^a(t-u)P_F(u)\,du+\frac{t-a}{w(\sigma+wa)} .
                  \label{incident:stopped}
\end{align}
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

Across the binary differential acceleration is $O(|x|r^{-3})$ from distance $r$, and the point approximation costs $O(v^{-4}r^{-4})$ by cancellation. Use $|x||\dot x|\lesssim v^{-1}$ for work and integrate the acceleration for $p$. Small impulse preserves the initial cone, hence the projection and radial derivative. For $e=y-Y$ subtract on the common half-space to get $|\ddot e|\lesssim |e|/(\sigma+wu)^3+F_0$, $F_0=v^{-4}(\sigma+wu)^{-4}+P_F$. In $\sup_{u\le a}|e(u)|/u$ the first kernel has norm $O(1/(\sigma w^2))$, absorbable. The remaining bound is $C\int_0^a(1-u/a)F_0\,du$. Thus subsequent displacement due to the kernel costs at most $C\int_0^a(t-u)F_0\,du/(\sigma w^2)$ since $t(1-u/a)\le t-u$. Add center acceleration and extrapolate the Kepler tangent using the tail impulse.
\end{proof}

A line of speed $H\ge1$ spends $O(r/H)$ in radius $r$. Thus impulse costs $\pi/J$ by integration, or $O(1/(Hb))$ above radius $b$. The displacement at $t$ costs $O((|A(t)|/b+\log(2+TH/b))/H^2)$ since $H(t-u)\le|A(t)|+|A(u)|$. For two incident lines, exclusion of $rR\le v^\xi D/H$ makes a source bin cost $O(v^{-\xi}R/D)$ in impulse and $O(v^{-\xi}R)$ in displacement when residence is $O(r/H)$. At a target mark of mesh $R/K\le D$ the lever $R+K(t-u)$ gives torque integral $O(v^{-\xi}RK)$. Conversely a source mark $b=B/H^2$ forces $R\gtrsim v^\xi H(t-a)/B$ after time $a$, also $R\gtrsim v^\xi b/B$ if $D\ge b/H$. These bounds use actual residence, even when larger test speeds are allowed.

\begin{lemma}[Transfer along an increasing passage]\label{incident:transfer}
Fix the triple and speed shell with \(v,w>0\). Let \(0<\sigma_1<\sigma_2\).
Take \(A,k,c_4>0\) as the constants in \(0\le S(u)\le A\sigma_1\),
\(\dot S\ge kw\) and the length bound below.
Suppose each contributing time \(u\) in \(S\asymp\sigma_1\)
supplies a set of later times \(t\) of length at least
\(c_4\sigma_2/w\) in \(S\asymp\sigma_2\), with \(\dot S\gtrsim w\)
on \([u,t]\). Assume a measurable relation of such time pairs.
Then the integral on the contributing times of
\(w^3/(\sigma_1 v^2)\) is bounded by a constant times the integral
of \(w^3/(\sigma_2 v^2)\) on any measurable set containing the
supplied times.
\end{lemma}

\begin{proof}
For fixed \(t\), any two contributing earlier times differ by
\(O(\sigma_1/w)\), by integration from the earlier one.
Integrating the indicator of the relation in both orders gives
the assertion. Comparable speed shells cost only fixed factors.
The estimate applies to a sum over a partition of the later states.
No individual line restriction has to persist along the passage.
\end{proof}
This is the argument of \texttt{Incident.transfer}.

\section{Expansion from a projected cut}\label{sec:expand}
Write \(m_A=\sum_{i\in A}m_i\) and \(m_{\min}=\min_i m_i\).
Let \(I\) be a compact interval of regular motion of length at most one.
Fix a set \(B\) of at least two labels. Suppose that the acceleration
of each member of \(B\) due to labels outside \(B\) is bounded by \(F\ge0\)
on \(I\). Write \(q_B\) for the center of mass and \(d_B\) for the
diameter of the group. Given a unit vector \(e\), put
\[
 x_i=e\cdot(q_i-q_B),\qquad i\in B.
\]
We use an orientation \(\varepsilon\in\{1,-1\}\) of time. At \(t\in I\)
a projected cut with gap \(l\) and outward momentum \(p\) means that
for some \(e\) and some nonempty proper subset \(A\) of \(B\),
\begin{equation}\label{expand:cut}
 \min_{i\in A}x_i-\max_{j\in B\setminus A}x_j\ge l,
 \qquad
 \varepsilon\sum_{i\in A}m_i\dot x_i\ge p .
\end{equation}

\begin{lemma}\label{expand:growth}
Fix \(C_0,c_0,c_1>0\). There are positive constants \(K,c_2,C_2\)
depending only on these constants, the masses and \(F\), with the
following property. Suppose
\[
 0<D\le1,\qquad U\sqrt D\ge K,\qquad d_B(t)\le C_0D
\]
and there is a projected cut at \(t\) with gap \(c_0D\) and outward
momentum \(c_1U\) in orientation \(\varepsilon\).

(a) Then
\begin{equation}\label{expand:diameter}
 d_B(t+\varepsilon\tau)\ge c_2 U\tau-C_2D
 \qquad(\tau\ge0,\ t+\varepsilon\tau\in I).
\end{equation}
(b) For fixed \(B,D,U\) the times satisfying the hypotheses in either
orientation have total length \(O(D/U)\).
\end{lemma}

\begin{proof}
In \texttt{Group.growth} use the projected maximum from (P) in the group frame with level at the initial gap midpoint and $a=\alpha D+\delta U\tau$. For small $\alpha$ the prescribed cut uniquely maximizes initially. Integrating the active lower curvature bound $-C(1+a^{-2})$ as before loses at most $C(1+1/(\alpha\delta UD))$ in slope. Choose $\delta$ small then $K$ large to absorb this and the bonus slope. The maximum is at most $m_B(d_B+C_0D)+a m_B^2$. Comparing two qualifying times of the same orientation proves \texttt{Group.length}.
\end{proof}
Work in the overall center frame on a regular interval \(J\) starting
at zero and contained in \([0,T]\). For \(v\ge1\) suppose that at every
time the labels admit a partition into sets of diameter at most
\(b_v=o(1)\) whose centers have speeds at most \(C_3v\).
Singletons are allowed. The partition may depend on the time.
\begin{lemma}\label{expand:displacement}
Take a mass floor \(\mu>0\) with \(m_i\ge\mu\), and write \(V=C_3v>0\), \(b=b_v\ge0\).
Under this partition hypothesis, for any \(t_0,t\in J\),
\begin{equation}\label{expand:move}
 \max_i |q_i(t)-q_i(t_0)|\lesssim v|t-t_0|+b_v .
\end{equation}
\end{lemma}
\begin{proof}
For \texttt{Move.displacement} take constant $2\mu a>b_v$ so active sets consist of whole parts. The maximum changes by $O(v|t-t_0|)$, approximating $\sum m_i(x_i-\zeta)_+$ within $O(a)$ uniformly in level $\zeta$. Its second difference in level about a current coordinate, at step its distance to the nearest initial coordinate, is at least that distance times $\mu$ for the positive-part sum and initially zero. Thus projected labels stay within $O(v|t-t_0|+a)$ of the initial set. By continuity they stay in a connected component of these intervals. Let $a$ decrease to $b_v/(2\mu)$.
\end{proof}
Let \(Q\) have columns \(\sqrt{m_i}q_i\), with singular values in
decreasing order. We use the plane barrier of
Appendix~\ref{sec:tools} in the following form. On compact regular
initial data where the conserved centered angular momentum matrix
has rank at least \(2r\), one has
\(\sigma_r(Q(t))\ge\eta>0\) uniformly at regular times up to \(T\).
Put \(k=N-1-r\).

\begin{proposition}\label{expand:grid}
Under these hypotheses there are fixed \(\rho,c>0\) such that for
large \(v\) each cell of the grid of step \(c/v\) starting at zero,
intersected with \(J\), admits a fixed partition into groups \(B\)
satisfying
\begin{equation}\label{expand:forest}
 \sum_B (|B|-1)\le k,\qquad
 |q_i-q_j|\ge\rho/2\quad\text{for labels in different groups}.
\end{equation}
Each group has bounded diameter and the acceleration of every member
due to the other groups is uniformly bounded. For fixed \(D,U\)
as in Lemma~\ref{expand:growth}, the total time on \(J\) at which
some such group satisfies the diameter and cut hypotheses is
\begin{equation}\label{expand:time}
 O\big((1+Tv)D/U\big).
\end{equation}
\end{proposition}

\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.
A forest of \(k+1\) edges of length at most \(\rho\) leaves
\(N-k-1=r\) components, counting isolated vertices. Replacing
positions by component centers changes \(Q\) by \(O(\rho)\) in
operator norm, since each path has at most \(N-1\) edges.
The new matrix has rank at most \(r-1\) by centring, impossible
for \(\rho\) sufficiently small. At the left endpoint of each cell
join all labels at distance at most \(\rho\) and take the connected
components. A spanning forest gives the size bound. Choose \(c\)
small and then \(v\) large so that \eqref{expand:move} gives
displacements at most \(\rho/4\) in a cell. This proves separation
and bounds the diameters by \((N-1)\rho+\rho/2\).
The exterior force bound follows at once. Apply
Lemma~\ref{expand:growth} separately to each group in each cell and
sum. There are at most \(N\) groups per cell and \(O(1+Tv)\) cells.
\end{proof}
For two clumps of diameter $o(D)$ filling a group at separation comparable to $D$ and relative speed at least $U$, orient time to make velocity and separation acute or perpendicular, and project on the bisector. This supplies the cut when $U\sqrt D$ is large.

\section{Triple encounters and variation of the binding energy}\label{sec:core}
Consider forward endpoints by $T$ outside the collision null set for $N=8$, $8\le d\le11$, or $N=7$, $d=6$. Localize at rank at least $2m$, now $m=N-4$, excluding four short forest edges. Indeed merging their components would leave centered rank at most $m-1$ after an arbitrarily small perturbation, against Lemma~\ref{tools:plane}. The outer points after merging a triple
are \(C\), carrying the triple mass, and the \(N-3\) other bodies.
For each outer edge let \(R\) be its length and \(u\) the relative
velocity. Put \(Q=\min R\) and let \(H^*\) be the conserved total
energy less the kinetic and mutual potential energy of the outer
points.

Take \(v\) tending to infinity through powers of two and set
\begin{equation}\label{core:scales}
 \begin{gathered}
 \epsilon=.00001,\quad h=v^{-2+\epsilon},\quad
 \lambda=vh,\quad s=v^{-a},\quad a=1.97,\quad M=v^\beta,\\
 \begin{array}{c|ccc}
 N & \beta & \kappa & J=m(m+1)\\ \hline
 8 & .635 & 1.65 &20\\
 7 & .19 & 1.19 &12
 \end{array}
 \end{gathered}
\end{equation}
Here \(v^{-\kappa}\) will be a preliminary separation at a hit.
Start both tests at time zero. Stop if any actual pair energy is
at most \(-v^2\), giving this test priority at ties. Otherwise,
when any triple first reaches \(S=h\), mark a hit. Its \emph{core}
is the closure of the component of \(S<s\) containing the hit,
bounded by the first equality \(S=s\) in each direction. Suspend
the tests until the forward end and apply them there immediately.
The backward part is taken out of the preceding interval on which
the tests were active. The remaining intervals are called ordinary.
Adjacent cores may share an endpoint.

\begin{proposition}\label{core:visits}
Outside sets of initial outer measure tending to zero, the procedure
on orbits with \(t_+\le T\) reaches a binding stop after
\(O(1+Tv/s)\) cores with disjoint interiors. On every core the
outer positions and velocities are \(O(v)\), and
\begin{equation}\label{core:bounds}
 \begin{gathered}
 MR(M+|u|)\ge1,\qquad Q\gtrsim (Mv)^{-1},\qquad
 |\Lambda|\lesssim\lambda,\\
 |H_C|+|H^*|\lesssim v^2,\qquad
 |H_C-H^*|\lesssim S^2 Q^{-3}.
 \end{gathered}
\end{equation}
Moreover,
\begin{equation}\label{core:variation}
 \sum_{\text{cores }I}\operatorname{Var}_I H^*=o(v^2).
\end{equation}
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

Each hit has a preceding ordinary test span $cv^{-3}$ with $S=O(h)$ by displacement, since at restart the old radius is $s$ and all others are $\gtrsim(Mv)^{-1}$. Exclude a tight pair meeting an outside label. It persists with enlarged constants. Merge tight pairs then groups meeting the triple, removing at least three modes at costs $v^{-d-2},(hv)^d,(hv)^d$. Without it, the triple costs $v^{-2d-2+2d\epsilon}$ by the energy shell and outer speeds are $O(v)$, spin $O(\lambda)$. Exclude $Q\le v^{-\kappa}$ by paying $(v^{1-\kappa})^d$ for that edge throughout. Then velocities change by $O(v^{2\kappa-3})=o(M)$, so $Z=MR(M+|u|)\le4$ at the hit implies bounded product throughout, costing $M^{-d}$ per shell. With rate $v^3$ and remaining $v^J$ the exponents are $J+1-2d+2d\epsilon$ less $d$ times $1,\kappa-1,\beta$ respectively, all negative.

In either direction impose $Z\ge1$ and doubled speed and spin bounds. Dipole cancellation gives the energy estimates, outer force error $O(s^2R^{-4})$ and torque $O(s^2\sum R^{-3})$. By Lemma~\ref{ordinary:shell} an outer edge in balls $L,P$ costs at most $(LP)^d v^\nu$ up to logarithms, $\nu=J-2d+(d-1)\epsilon-a$, since $J>d+1$ and $h^{d+1}v^J$ is smaller. For $1\le Z\le2$, $|\dot Z|\lesssim Mv^2$, $LP\lesssim M^{-1}$, so crossing costs exponent $\nu+2+\beta-d\beta<0$. For eight and $|u|\lesssim M$ also integrate $s^2R^{-4}/M,vs^2R^{-3}$ on $R=v^{-k}$. Pointwise exponents $-2a+4k-\beta,1-2a+3k$ are negative to $1.13,.97$ respectively, thereafter add $\nu+d(\beta-k)$, giving negative decreasing powers.

Choose large $H$, then $L\gg H$. Among 16 successive speed bands $[L^iM,L^{i+1}M)$ starting at $M$ one is empty at the hit. Join points below its lower edge $D$ and provisionally keep velocity changes below $HD$. Across components projection on the initial velocity difference of size $U\ge LD$ gives residence $O(R/U)$ above radius $\gtrsim1/(MU)$, hence integrals of $R^{-2},R^{-3}$ at most $CM,CM^2U$. Within a component the potential costs $O(MHD)$. Its centered kinetic energy is bounded by $CD^2+CHDM+o(HDM)$ by work against cross forces and the force errors (for seven use $s^2M^8=o(1)$). Center impulse is $O(M)$, improving the cap. Spin changes by $O(s^2M^2v)$ across components and $o(v^{-1})$ within, using the second rate or $s^2M^6$ for seven.

The backward boundary cannot pass the preceding restart, where this triple has radius $s$ or is separated on the larger scale $(Mv)^{-1}$. An unfinished forward core with $S$ approaching zero is null by the weighted shell $S^{d-1/2}$, otherwise the bounded binary argument applies as on ordinary pieces. Each backward transit from $s$ through $s/2$ takes $\gtrsim s/v$ since $|S\dot S|\lesssim vS+\sqrt S$. Thus the process stops. Apply the grid once over the entire span, using tight pairs or the core triple as moving parts. In $v^{-2}|\dot H^*|$ only $O(s^2/(vR^4))$ remains per incident edge. For seven use $R\gtrsim v^{-1.19}$, for eight the first slow rate above. For eight, faster close edges with speed $U\gg M$ fill a group with the triple and $RU^2\gtrsim U/M$. Expansion gives integrated cost $O(s^2R^{-3}/U)\lesssim s^2M^3v^2=v^{-.035}$ per shell.
\end{proof}

Use the average in Appendix B with smooth cutoffs $\psi_i$ decreasing from one to zero on $[d_i,2d_i]$ and $\eta$ increasing from zero to one on $[u_0,2u_0]$, where $d_1=v^{-1},d_0=v^{-1.23},u_0=v^{-1.99}$. Put
\[
 a_{ij}=\widehat e+\psi_1(\widetilde D)(F-\widehat e)+\psi_0(\widetilde D)\eta(U)(\mathcal A-F).
\]

Let \(\chi\) be smooth and nondecreasing, with \(\chi(t)=t\)
on \([-1.05,-.4]\) and constant on either side of
\([-1.2,-.3]\). Write \(A_{ij}=v^2\chi(a_{ij})\), extending
by the corresponding constants times \(v^2\) outside the
construction band. This agrees near the band edges since
\begin{equation}\label{core:approx}
 |v^2 a_{ij}-e_{ij}|\lesssim v^{-4}D^{-3}
        \lesssim v^{2-3\epsilon}=o(v^2).
\end{equation}
At a core end the only pair that can be on the band is the
closest pair in that triple, by \eqref{core:bounds} and
\(s^{-1}=o(v^2)\). Then \(D\asymp s\), and the error in
\eqref{core:approx} is \(O(v^{1.91})\). A stop at exit uses the
actual binding even if it is beyond the construction band.

\begin{proposition}\label{core:ordinary}
On almost every orbit under consideration, along a common
subsequence of scales as above, the ordinary intervals \(I\)
satisfy
\[
 \sum_I V_I=o(v^2),\qquad
 V_I=\sum_{i<j}\operatorname{Var}_I A_{ij}.
\]
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

The virial estimate integrates the averaged derivative to $o(1)$, taking $n\epsilon>5$. Raw work where $D\gtrsim d_1$ is bounded and tends to zero pointwise as the band disappears. For $D\gtrsim d_0$ the $F$ and distance transition rates are $O(v^{-5}d_0^{-4})$. It remains on $U\le2u_0$, $D\asymp v^{-k}$, $1\le k\le2$, to pay exponents $-5+4k$ and, for the $U$ cutoff where $k\ge1.23$, $-3.01+3k$ since $|\dot U|\lesssim v$ there. Add $J-2-(.99+k)d$ by Lemma~\ref{ordinary:second}. Both sums are negative except possibly for eight with $k\le1.44$. There $U=o(D)$ and the two pairs and nearest link exhaust the forest. Split relative speed to the nearest clump at $v^z$, $z=.82$ up to $k=1.38$ and $.95$ thereafter. Below it subtract $d(1-z)$, above it use grid time $O(vD/v^z)$ since $2z>k$, giving $-4+3k-z,-2.01+2k-z$. All maxima are at most $-.07$. Take a common summable subsequence.
\end{proof}

\section{Line counts at a fast departure}\label{sec:aim}
Take $N=7,d=6$ or $N=8,8\le d\le11$ with Appendix E's localization, $m=N-3$, $L=1+\log v$, $w=v^z$, $.985\le z\le1$. Use $s,\lambda,\epsilon$ from Appendix E. Take the outgoing hard binary slab of Appendix C with $|y|\asymp\sigma$, $y\cdot p\gtrsim\sigma w$, spin $O(\lambda)$, outer data $O(v)$ and (P) for physical cuts. Use $\sigma=v^{-1.26}$ for seven, and $v^{-1.66}$ or $v^{-1.26}$ for eight (cases I and II). Use $U=|X|$, time $[0,T]$ and cost equal to volume times $w^3/(\sigma v^2)$, giving the common factor $I_d=v^{-d-4}\lambda^{d-1}w^4$.
\begin{proposition}\label{aim:tests}
Outside a set of cost \(O(v^{-\eta})\) for some fixed \(\eta>0\),
the following conclusions hold simultaneously.

\smallskip
\noindent
\emph{Single lines.}
Every outsider line of type \(\mathrm O\) satisfies
\(|A(t)|>v^{-1.80}\). For a line of type \(\mathrm F\) put
\(H=\max(1,|V|,U^{-1/2})\) and \(\ell=\log_v H\). Then
\begin{equation}\label{aim:single}
 J>\max(v^{-\beta},U v^{-1.17}),\quad
 \beta=
 \begin{cases}
 \min\{.717,(2+5\ell)/7+.002\},&N=8,\\
 .22,&N=7 .
 \end{cases}
\end{equation}
In particular \(|A(t)|>(t+t_0)v^{-1.17}\).

\smallskip
\noindent
\emph{Siblings.}
The two lines to the same outsider satisfy
\begin{equation}\label{aim:siblings}
 J_1J_2>U v^{.08}.
\end{equation}

\smallskip
\noindent
\emph{Distinct incident edges.}
Take two distinct edges sharing a vertex after collapsing \(f,g\)
to \(C\). For eight bodies require at least one \(\mathrm F\) line.
For seven bodies include two \(\mathrm O\) lines as well.
At times \(0\le u_*\le t\le T\) suppose
\[
 |A_1(u_*)|\le r,\quad |A_2(t)|\le R,\quad
 H\ge\max(1,|V_1|,r),\quad K\ge\max(1,|V_2|,R).
\]
Here \(r,R\ge v^{-4}\), and all four upper scales are at most
\(Cv\), allowing fixed powers of \(L\). Put
\begin{align}
 \alpha&=r/H,\qquad \rho=R/K,\qquad
 \ell=\min(1,\log_v H),\qquad k=\min(1,\log_v K),\notag\\
 D&=
 \begin{cases}
 \max\{t-u_*,\min(\alpha,t+t_0),\rho\},&N=8,\\
 \max\{t-u_*,\alpha,\rho\},&N=7 .
 \end{cases}\label{aim:gap}
\end{align}
Then
\begin{equation}\label{aim:ordered}
                  rR>L^{20} v^\xi D/H .
\end{equation}
For eight bodies take the largest applicable entry in
\[
 \begin{array}{c|ccc}
  &\text{always}&\ell\le .73& k\le .73\\ \hline
  \xi&.00004&.22(1-\ell)&.55(1-k)
 \end{array}
\]
and for seven take \(\xi=.14\), increased to \(.30\) if \(k\le .23\).
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

Allow fixed enlargements and suppress logs. For O take $B=v^{-1.80}, W=\max(1,|V|)=v^p$. A $B/W$ mesh costs $I_d v^{m(m-1)}(BW)^d W/B$, enough except for eight at $d=8,p>.84$. Up to $v^{-1.6}$ gain that time factor. Later at mesh time $a$, project normal to the remaining four position columns. Write $P$ for this projection and $Y_i=L_i$ for physical collapsed differences. At height $b=|PY_i|\gg\sigma$ the two extremes have gaps comparable to $b$. By (P), $b\lesssim B+a(1+b^{-1/2})$, hence even including small heights $|PV_i|\lesssim(\sigma+B)/a+1+a^{-1/3}\lesssim v^{.534}$. Save $4(p-.534)$ powers at fixed frame, leaving exponent at most $-.464+7\epsilon$.

For F use Appendix C's first-column bound. For $J\le B$ with unrestricted speed the outer wedge is $O(B+Uw)$, the $p'$ fraction at most $C\min(1,B/(Uw))^{d-1}$. Splitting $Uw$ at $B,1$ gives cost $\lesssim I_d v^{m(m-1)+1}B^{d-1}/w$, enough for constant $\beta$. Thus $U\gtrsim v^{-1.717}$ since $J\lesssim Uv$. With speed $H$ the bound is $I_d v^{m(m-1)}HU^m w^{m-d}D_1^{d-1}$, $D_1=\min(H,B/U)$, up to constants. Use $U^5D_1^7\le B^7 H^4$ for the variable exponent, or $D_1=v^{-1.17}, U,H\lesssim v$ for the axial cutoff. Each extra dimension saves a power. For siblings let $b\le B$ be the two wedges. Subtraction bounds $|X\wedge p'|$ and hence $|X\wedge u|$ by $O(B)$. Failure requires $b\le b_*=\min(B,Uv^{.08}/B)$, costing a fraction $O((b_* /(Uw))^{d-1})$ at fixed outer data. Thus the cost is $\lesssim I_d v^{m(m-1)+1}(v^{.08}/w)^{d-1}U\min(1,B^{m-d})\min(1,B^2/(Uv^{.08}))^{d-1}$. The last three factors have product at most one. For $U>1$ split at $B=\sqrt U$, using $d-m\ge2$ above and monotonicity of $B^{2(d-1)}\min(1,B^{m-d})$ below. The exponents for eight and seven are at most $-.39493$ and $-2.58495$ respectively.

For ordered tests Appendix C gives
$I_d v^{(m-2)(m-1)+(d-1)\xi} D^{m-1}H^{m+1-d}K^m$
times the clipping gain. For seven the exponent is at most $-9+4z+5\epsilon+5\xi-\ell+4k<0$. For eight at $d=8$ it is at most
$7\epsilon+7\xi+4\log_v D-2(1-\ell)-5(1-k)$,
decreasing by at least one per added dimension. Only $\ell,k\ge.999,D\ge v^{-.001}$ need attention. Even without clipping gain the exponent is at most $.00235$. Single bounds imply $r,R\lesssim v^{.932}$ (even a $v^{-1.93}$ floor suffices). For $u_*\le v^{-.012}$ save that factor on the first mesh. Otherwise project off the remaining three position columns and $p'$. At rounded physical times $a_i$ we have $Pu_i=-PY_i/a_i+O(v^{.944})$.

We use the following argument here ($c_i=1/a_i$) and again below for $Pu_i=-c_iPY_i+O(E)$. For rates $c_i$ between $c_*$ and $B_*c_*$ and error $E$, project along the larger projected edge of length $b$. In the three-label frame all remaining centers project to zero. Both extremes are at distance $\gtrsim b$ from zero. Group adjacent heights with gap below $\delta b/B_*$ for small fixed $\delta$. For $b/B_*\gg\sigma$, (P) bounds the extreme mean velocity difference below by $-C(1+\sqrt{B_*/b})$. It is at most $-c_* b/2+O(E)$ since leaves in the common vertex's group differ from it by at most $2\delta c_* b+O(E)$ and the other extreme moves inward. Thus $b\lesssim v^{.944}$ and $|Pu_i|\lesssim v^{.956}$. In the completed wedge the translations project to $O(v^{.932}/D)$. Take the first translated speed as last position. Its height $h'$ over the remaining frame has flat measure, with directional fraction $O(\min(1,v^{.956}/h')^4)$ after removing at most the extra direction $p'$. Integration saves $.043$ powers.
\end{proof}

\section{Two incident edges between outsiders}\label{sec:oo}
Continue with eight bodies only, $s_1=v^{-1.66}$, $s_2=v^{-1.26}$ and $sw^2$ sufficiently large. Write $E_{\rm bin}$ for the hard pair energy and $\Lambda$ for triple spin.
At radius \(\sigma\) the slab conditions are
\begin{equation}\label{oo:slab}
 S\asymp\sigma,\qquad S'>0,\qquad |\Lambda|\lesssim\lambda,\qquad
 |p|\asymp w,\qquad E_{\mathrm{bin}}\le -c v^2 .
\end{equation}
We retain the outer bounds $O(v)$ of Appendix F. Negligible occupation means the time integral of the cost rate integrated also over initial data is $O(v^{-\eta})$ for some $\eta>0$. Here $SS'=x\cdot p_x+y\cdot p$ gives the previous slab hypotheses.
For two distinct incident \(\mathrm O\) edges in order take
\(0\le u\le t\le T\) and upper radii \(v^{-4}\le r,R\lesssim v\) for
\(|A_1(u)|,|A_2(t)|\), respectively.  Take
\[
 H\ge\max(1,|V_1|,r),\qquad K\asymp\max(1,|V_2|,R),\qquad
 H,K\lesssim v.
\]
Thus the first speed may be enlarged.  We use dyadic scales throughout,
with constant factors understood.  Put \(\mathcal L=1+\log v\).
The ordered test is
\begin{equation}\label{oo:test}
 \begin{gathered}
 \alpha=r/H,\qquad \beta=R/K,\qquad
 D=\max(t-u,\alpha,\beta),\qquad \xi=.00002,\\
 r\gtrsim H^{-2},\qquad rR\lesssim
       \mathcal L^{20} v^\xi D/H .
 \end{gathered}
\end{equation}
In particular we retain \(\alpha\) when \(u=t=0\).
Put $H=v^{1-a},K=v^{1-j},e=1-z$. Appendix C gives $I_d v^{12+(d-1)\xi}D^4H^{6-d}K^5$, at most $v^{2a-5j-4e+.00021}D^4$. For $a\le.01$ this suffices unless $j\le.005,D\ge v^{-.006}$. Then $r,R\lesssim v^{.811}$. Save $.05$ on the first mesh if $u\le v^{-.05}$, otherwise the previous projection argument without $p'$ gives heights $O(v^{.861})$ and projected speeds $O(v^{.912})$. Take translated $V_2$ last as position. Its height range saves $.083$ by reverse triangle inequality. For $a\ge.01$ call O edges outside the three-label triangle external.
\begin{lemma}\label{oo:isolate}
At fixed scales the weighted volume for \eqref{oo:test} with
the additional condition \(|A_i(s_*)|\lesssim U\) for one specified
external \(\mathrm O\) or any \(\mathrm F\) edge, at a prescribed
\(s_*\in[0,T]\) and \(H\le U\lesssim v\), is bounded up to
logarithms by
\begin{equation}\label{oo:extra}
 C v^{a-4j-4e+.00023}(U/v)^3 .
\end{equation}
Without the additional condition the same bound holds with the
last factor omitted, uniformly before integrating the normalized
\(p'\) ball.
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

After merging the three outsiders shear the remaining Jacobi modes to $Z_i=Q_i+s_*P_i$. Along any unit normal to their position span, projected physical data satisfy $\sum m_l q_l u_l\ge-C(1+\max|q_l|)$ by summing (P) over gaps with gap weights. With $b$ the absolute component of $V_2$, Jacobi products bound this sum above by
$-s_*|P_{\rm proj}|^2-ctb^2+C(H+R)(H+b)$
since $Y_1=O(H)$, $Y_2=-tV_2+O(R)$ and the internal contribution is bounded. As $\max|q_l|\lesssim H+R+tb+s_*|P_{\rm proj}|$, absorption gives $tb\lesssim H+R$. Bin $F=t+\beta$. The fourth height for translated $V_2$ costs fraction $O((H+R)/(FK))$ while mesh count is $O((1+F/\alpha)(1+\min(F,D)/\beta))=O(FD/(\alpha\beta))$. Thus gain $(H+R)/K\lesssim L^{20}v^{-a+j+\xi}$. Rotate residual modes to put the extra difference along $Z_3$ modulo known terms and bounded multiples of both speeds. Integrate fourth position first at fixed frame, fixing $V_2$, and absorb $V_1$ into the radius. All three entries of $Z_3$ now cost $O(U)$ each.
\end{proof}
\begin{proposition}\label{oo:prop}
Apart from times of negligible occupation, the slab at \(s\) supplies
an increasing passage through the slab at \(s_1\), with the rate
transfer described below.  At either \(\sigma=s_1\) or \(\sigma=s_2\)
the times satisfying \eqref{oo:slab} at which
\eqref{oo:test} holds for some choice of edges and scales have
negligible occupation.  The same conclusion holds for times at which
any \(\mathrm O\) line comes within \(v^{-1.80}\) of zero.
The savings are uniform in the shells and summable over dyadic
increases of \(v\) under the same instantaneous hypotheses.
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

First enlarge from $s$ to $s_1$ over $\tau=Cs_1/w$. For either type exclude distances $\le1/(MJ_0)$, $J_0=\max(1,|V|)$, $M=v^{.64}$. The corresponding mesh costs $I_d v^{20} M^{-d}(1+\tau Mv^2)$, exponent at most $-.11993$. Keeping distances comparable gives impulses $O(M)$ by projection or $\tau M^2$ at bounded speed. With half binding and outward projection comparable to $\sigma+tw$, Appendix C gives errors
\[
 E_0+tE_q+O\left(\int_0^t(t-u)P(u)\,du\right),\quad
 E_0=O(\lambda/w+w^{-2}L),\quad E_q=O(v^{-4}/(\sigma^3 w))
\]
with $P$ the sum of relevant external inverse squares. This is $o(v^{-1.64})$ here. Mutual impulse $O(1/(sw))$ is a small fraction of $w$, hard work $O(v^{-1}(1/(s^2w)+v^{1.64}M))=o(v^2)$, improving both bounds. Spin gains $O(s_1 M)$ (use the integrated torque with diameter $O(s_1)$), and $S'\asymp w$. The bounded binary endpoint exclusion applies. A full later slab has length $\gtrsim s_1/w$ with generating times in length $O(s/w)$ by monotonicity. Fubini transfers charge.

The single-$\mathrm O$ exclusion $|A(t)|>v^{-1.80}$ on $s_1,s_2$ is proved with uniform power savings in Proposition~\ref{aim:tests}, giving negligible occupation by Appendix~\ref{sec:tools}. This exclusion and \eqref{oo:test} give the bound $r,R\lesssim v^{.811}$ used above for $a\le.01$. For the remaining ordered tests put $q=a-4j-4e+.0005$. Require $q\ge0$ and every external O and every F length $\gtrsim v^{1-q/2}$, since a mesh of step $U/v$ leaves two powers in \eqref{oo:extra}. Write the smallest external O length capped at $v$ as $v^{1-b_O}$, and on F put $P_i=\max(1,|X_i|,|V_i|)=v^{1-c_i}$,
$W_i=\min(P_i,\inf |A_i(t)|/(t+t_0))=v^{1-b_i}$ up to constants. Axial and seven transverse widths in $p'$ cost $O(P_iW_i^7/w^8)$, so require $7b_i+c_i\le q+8e$. Thus
$n=.0003+\max(j,b_O,\max b_i)\le.0003+(a+.0005)/2$,
$P_*=\max(0,\max(b_i+c_i-e))\le(a+.0005)/4$
using $c_i\le b_i$ and $4e\le a+.0005$. Set $L_0=v^{1-n}$, $A=L_0^{-2}, B=(KL_0)^{-1}$. Then $H\ll L_0\ll K$ and $R=o(K)$, so the third outsider has speed comparable to $K$ relative to the first pair.

Stop at diameter $10A$ or distance $B$ of the third from either member, including initial inequalities. Until then cap first relative energy at $C_0 L_0^2$ and third relative velocity change at $C_1L_0$. Cut off the first separation smoothly to zero below $A$, unchanged above $2A$. This costs $O(A)$ in position where both third distances exceed $8A$, giving modified speed $O((1+\sqrt{C_0})L_0)$. Projecting along the initial third velocity therefore bounds both impulses by $O(1/(KB))=O(L_0)$. Work is $O((1+\sqrt{C_0})L_0^2)$ by the extra gradient factor $|x|/A$ below $A$ for separation $x$. This improves both caps. Outsider errors $O(L_0t+A)$ are small on external lines by the strict margins. Their forces are bounded, so the hard work and projection estimates persist and spin gains $O(Lw\sum(W_iP_i)^{-1})=O(Lv^{-1+P_*})$ by integrating $(t+t_0)/|A_i|^2$ using projection or position dominance. Thus all comparisons persist. Without a stop only disjoint pairs remain, a null endpoint case.

At any unit approach of the third, $|x|\lesssim H$. Indeed until the first, bounded forces and the gradient below $1/2$ give the same work argument with cap $C_0H^2$. At any later such approach after time $\Delta$ the third projection advances $\gtrsim K\Delta$ but both relative positions are $O(H+L_0\Delta+A)$. For a preceding window of length $\ell$ transfer as above with multiplicity $O(\sigma/w)$, using the original slab directly for earlier stops. Longitudinal length $O(w)$ and the spin bound give $I_d v^{(d-1)P_*}/\ell$ up to logs. At small diameter take $\ell=cA/K$. Cutoff motion keeps diameter $O(A)$ and integrating $(L_0+|x|^{-1/2})^d$ costs $O((AL_0)^d)$. At distance alone take $\ell=cB/K$, so $4A\le |x|\lesssim H$, $|x'|=O(L_0)$. Fix the rapid edge first, leaving the other member in translated balls of sizes $H,L_0$ last. Thus total costs are bounded up to logs by
\[
 I_d v^{(d-1)P_*+12}
 \left((AL_0)^d(AK)^d K/A+H^4L_0^4(BK)^d K/B\right).
\]
At eight the exponents are $-3-4e+.00007+7P_*+9(1-j)-22(1-n)$ and at most $-.75a+.002595$, strictly negative and decreasing in $d$.
\end{proof}

\section{Fast departures from a triple}\label{sec:fast}
The lower radius test used below is in Appendix~\ref{sec:oo}. Use the localization and notation of Appendices E--G, with $L=1+\log v$, $s_1=v^{-1.66}$ and $s_2=v^{-1.26}$, writing $e_x$ for binary energy.
\begin{proposition}\label{fast:rate}
Restrict to the initial data above with forward endpoint at most \(T\). On the outgoing slab \(s/2\le S\le s,\ \dot S>0\), suppose that
\[
 e_x\le-cv^2,\quad |\Lambda|\lesssim\lambda,\quad
 |p|\asymp w,\quad w\asymp v^z,\quad .985\le z\le1,\quad sw^2\ge C_*,
\]
with outer positions and speeds \(O(v)\). Use dyadic bins \([w,2w)\) at the starting time and keep \(w\) fixed on each transfer. The speed range allows fixed factors, and we choose \(C_*\) sufficiently large even after all fixed enlargements. For seven bodies require also \(Q\gtrsim v^{-1.19}\). There is an \(\eta>0\) such that outside initial measure \(O(v^{-\eta})\) the time integral over these states of
\begin{equation}\label{fast:charge}
                  \frac{w^3}{sv^2}
\end{equation}
is \(O(v^{-\eta})\), also summed over dyadic speed bins. In particular the exceptions for \(w\asymp v\) are summable over dyadic increases of \(v\).
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

For seven go directly to $s_2$ over $Cs_2/w$, retaining separation by $O(vs_2/w)=o(v^{-1.19})$, outer impulse $O(v^{.135})$ and external work $O(v^{.325})$. For eight restart at $s_1$. Stay there in case I, when some F has $U\le v^{-1.22}$. Otherwise enlarge again to $s_2$ (II), using the short test on O with $M=v^{.70}$, exponent $\le-.14493$. F distances stay $\gtrsim v^{-1.22}$ by displacement, giving impulse $O(v^{.195})$. Only one O can be small by the forest bound. On it relative self-displacement is $O(LM/J_0)$ for $J_0\ge v^{.72}$ and $O((s_2/w)^2v^{4.26})$ otherwise. Other forces there are bounded. These improve comparisons as before (spin uses F forces only). Restart with $E_0=O(v^{-1.97}L)$ and $E_q=O(v^{-.005})$ in I, $O(v^{-1.205})$ in II including seven.

Apply the tests of Appendices F and G. Mark first line entry into $b=L^4/H^2$, $H=\max(1,|V|,U^{-1/2})$ (use physical initial length on O), delaying F to at least $t_*=Uv^{-.85}$. At F entry $H<L^4v^\beta$, hence $H\le v^{.72}$ or $v^{.23}$ respectively. The delay fits since $U\lesssim b+TH$, with length comparable to $U$ through $t_*$. At mark $a$ we have $U\lesssim b+aH$. For ordered tests enlarge speeds to dominate radii at logarithmic cost. Incident marks of distinct labels are impossible since
$bb'H/D\lesssim L^{12}\min(H^2/K^2,K/H)$
for second scale $K$. If clipped with gap below $b/H$ and $K>H$, reverse at the second mark with first radius $O(b)$ to get $O(L^{12}H/K)$ instead. A marked F has sibling speed comparable to $w$, excluding sibling entry.

Continue with distances comparable through each mark, retaining binding and projection. Before a mark residence in $r$ is $O(r/\max(1,|V|,r))$ even at low speed by immediate entry or delay. O sources then satisfy the lower radius test of G. Thus Appendix C bounds every stopped displacement on distinct incident targets by a small fraction of target length. Siblings use $t/J_1\le v^{-.08}|A_2(t)|$. Self-displacement costs relative $O(L/(H^2b))$ by projection, or $O(t_*^2/U^3)$ on delay. The affine errors are small by the single bounds in II. In I use the short F at zero, $rH'\lesssim v^{-.22}$ with $H'=\max(1,|V|,r)$. Every other outsider's F has length $\gtrsim v^{.22}t$ and test speed $\gtrsim v^{.22}$. It cannot mark since $1\lesssim U\lesssim b+v^{-.22}bH$ would force logarithmic speed. For the short outsider use $t/|A|\le U/J$.

At an F mark the forward and reverse allowances $(\delta,\gamma)$ are $(.22(1-\ell),.55(1-\ell))$ or $(.14,.30)$ respectively. Substitution gives $\beta-\ell<\min(\gamma,2\delta)$ and $-4+6\beta-2\ell<0$. Distinct incoming impulses per bin cost $O(v^{-\gamma}b/\max(a-u,b/H))$, with lever $O(b+H(a-u))$. Through $t_*$ the self and sibling impulses times $U$ cost $O(v^{-.85}+v^{-.08}J)$. The velocity errors from Kepler tail and quadrupole times $U$ are $O(v^{.85}/w^2+UE_q)=o(J)$ by the case split. Since $HE_0=o(J)$ and $Ht_*=o(U)$, the actual wedge at $t_*$ equals $X\wedge V+o(J)$. Thereafter sibling and mutual distances dominate $tw$, giving torque $O(U/(t_*w^2)+HL/w^2)=o(J)$ even with log losses. Use whole group spin for $g$, differing after normalization by $O(v^{-1})$, so internal torques cancel. At either type of mark velocity errors are $O(H)$ by the impulse bounds and $H^{-2}\lesssim|q(a)|\lesssim b$ for actual separation $q$.

Afterwards cap relative energy by $C_0H^2$ and retain wedge norm $\ge J/2$ for F. Thus $|q|=O(D_*)$, $D_*=b+H(t-a)$, and on F $|q|\gtrsim L^{-4}v^{-2\beta}$ by energy. Through $b/H$ reverse at equal times to bound external impulses per bin by $O(v^{-\gamma}H)$ on F, similarly with the basic allowance on O (for eight O against O use distance $\gtrsim v^\xi b/L^4$). Later use distance $\gtrsim v^\xi H(t-a)/L^4$. Total external impulse is $o(H)$, torque on F up to logs $O((v^{-\gamma}+v^{-2\delta})/H)=o(J)$ besides the tails. On the first $cH^{-3}$ work is $o(H^2)$ including quadrupole $O(v^{-4}H^6)$. Later external acceleration is smaller than $D_*^{-2}$ by a power. Apply Appendix C's positive excursion estimate. The extra quadrupole is radially negligible and monotonicity of $q\cdot\dot q$ bounds total time per $r$ shell by $O(r/(H+r^{-1/2}))$. Its work sums to $O(L^{12}v^{-4+6\beta})=o(H^2)$.

Hard work before a $g$ mark uses F impulse $O(v^{.717})$ and floor $v^{-1.717}$, hence costs $O(v^{1.434})$ besides mutual work $O(v^{1.955})$. Afterwards take total group energy. External work adds $O(v^{.72})o(H)$ by the relative speed bound. Subtract relative energy and $O(v^{-4}|q|^{-3})$, both $o(v^2)$. Thus binding persists and velocity errors on $f,g$ are $o(w)$, improving projection. For later targets retain earlier stopped weights $t-u$ by Appendix C. After a mark the additional error $O(H(t-a))$ is negligible by forward separation or sibling growth, using the center impulse and the initial speed bound until $cH^{-3}$, then $|q|=O(D_*)$. On the other member use its own forces plus both mutual tails $O((t-a)/(aw^2))$. Continuity now closes all estimates. Only disjoint pairs can shrink. Their shell volumes $O_v(r^{d/2})$ against crossing times $\gtrsim_v r^{3/2}$ exclude finite ends. Transfer and Markov give the assertion.
\end{proof}
\begin{proposition}\label{fast:exits}
Under the core bounds of Section~\ref{sec:core}, outside an additional set of initial measure tending to zero, \(|p|\le D_0v\) on the portions of the cores with \(S\ge h\), for a sufficiently large fixed \(D_0\). For sufficiently large fixed \(K\), at exits with \(-e_x\ge .45v^2\), including a stopping exit, one has
\[
               \sum_{|p|\ge K s^{-1/2}} |p|^2=o(v^2).
\]
\end{proposition}

\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.
We use the argument of G, Appendix D.4, with a smaller outgoing slab. The bounds available on the complete cores independently of the satellite cap are
\[
 |H_C|+|H^*|\lesssim v^2,\qquad |\Lambda|\lesssim\lambda,\qquad
 Q\gtrsim v^{-\nu},\qquad
 \nu=\begin{cases}1.635&N=8,\\1.19&N=7,\end{cases}
\]
and the outer positions and velocities are \(O(v)\). At the entrance \(e_x\ge-v^2\) by the active binding test, also at a shared endpoint from which the procedure continues. Thus \(|p|=O(v)\) there by the triple energy identity. At a closest-pair tie with \(S\ge h\) all triple-frame speeds are \(O(v)\), since all three sides are comparable to \(S\) and \(1/h=o(v^2)\).

While \(S\ge h\) and \(|p|\ge D_0v/2\), energy forces \(e_x\le-c|p|^2\) for large \(D_0\). The pair is unique and
\[
 |x|\lesssim |p|^{-2},\qquad |\dot p|\lesssim S^{-2},
 \qquad (|y|^2)''\gtrsim |p|^2 .
\]
Indeed the external distances dominate \(S\), and the acceleration term in the second derivative is \(O(1/S)\). A shell \(S\asymp R\) on such a component takes total time \(O(R/v)\). This follows by applying the second derivative bound to the interval where \(|y|^2\le C R^2\), splitting at its minimum if necessary. Dyadic summation gives impulse \(O(1/(hv))=o(v)\). Hence a first failure of the cap on \(S\ge h\) requires a preceding attainment of \(h\) with \(|p|\ge D_0v/2\).

Choose \(V=2^jv\), \(j\ge0\), comparable to the speed at this crossing. Trace the motion backwards to \(S=A/V^2\) and, if necessary, forwards to \(s(V)=V^{-1.97}\). After fixing \(D_0\), choose \(A\) large and fixed, then take \(v\) sufficiently large. While the speed is within a factor two of the crossing speed and \(S\ge A/V^2\), the same energy argument gives \(e_x\le-cV^2\), \(|x|=O(V^{-2})\) and uniqueness, now using \(1/S\le V^2/A\). The same convexity estimate with \(V\) in place of \(v\) gives impulse \(O(V/A)\), improving the speed bound. In going backwards one must reach the lower radius, even if there are intervening crossings of \(h\), since otherwise the entrance speed would exceed its bound. The lower radius is \(o(h)\). At its last attainment before the specified crossing we have \(|\Lambda|=O_A(1/V)\), by \(|y||p|=O(A/V)\) and \(|x||p_x|=O(1/V)\).

At the specified attainment of \(h\), convexity of \(|y|^2\) and the chord from the lower radius over time \(O(h/V)\) give \(y\cdot p\gtrsim hV\). Since \(|x\cdot p_x|=O(1/V)=o(hV)\), the identity \(S\dot S=x\cdot p_x+y\cdot p\) gives a positive derivative of \(S^2\). As long as the speed comparison holds, \(S\) continues to grow past \(h\) up to the required upper radius if this has not already been reached.

Use the first completion of the slab \([s(V)/2,s(V)]\) after this lower point. For large \(D_0\) the slab lies strictly inside \(s(v)\). If \(s(V)\le h\) it is completed by the specified crossing. Otherwise the extension to its upper end is allowed by the independent core bounds up to \(S=s(v)\). This includes the case in which \(h\) is inside the slab. Up to first completion the elapsed time from the lower point is \(O(s(V)/V)\) by convexity. The external torque is \(O(S^2Q^{-3})\) by subtraction of the field at \(C\), so it adds at most
\[
 O\left(\frac{s(V)^3v^{3\nu}}{V}\right)
       =o(1/V),\qquad 3\nu\le4.905<5.91 .
\]
In particular \(|y\wedge p|=O_A(1/V)\) on the slab. The derivative of \(|y|^2\) there is positive by convexity and comparison with its value at the lower point. Since \(s(V)V^2\to\infty\), the spin bound and \(S\dot S=x\cdot p_x+y\cdot p\) give \(\dot S\asymp V\). We have a full outgoing passage of duration at least \(c s(V)/V\), with all hypotheses of Proposition~\ref{fast:rate} at scale \(V\), including the seven-body separation. Its charge is bounded below by a positive constant. The exceptional measures sum to \(O(\sum_{j\ge0}(2^jv)^{-\eta})=o(1)\), excluding the failure even for unbounded \(V/v\).

Finally take \(w\le |p|<2w\) at each exit in the stated sum, with \(K\) large enough that \(sw^2\ge K^2/4\) covers the required lower bound. We now have \(w\lesssim v\). At the exit \(\dot S\ge0\), and \(|\Lambda|+|x||p_x|=o(sw)\) forces \(\dot S\asymp w\). Continue backwards inside \(s/2\le S\le s\) with binding at least \(.40v^2\). While \(|p|\) stays within a factor two of its exit value the same spin argument keeps \(\dot S\asymp w\) with positive sign. Hence the duration is \(O(s/w)\), the impulse \(O(1/(sw))\) is a small fraction of \(w\) for large \(K\), and the hard work is at most
\[
                  O\left(\frac{v^{-1}}{s^2w}\right)
                       =O(v^{1.955})=o(v^2),
\]
by \(Q\gg s\) and the field gradient estimate. These improve the bounds, and the earlier hit guarantees the lower end of the passage. Its duration is at least \(cs/w\), so it contributes \(\gtrsim w^2/v^2\) to \eqref{fast:charge} integrated in time. The passages have disjoint interiors. Proposition~\ref{fast:rate} at the original scale now gives the sum required in Section~\ref{sec:slow}.
\end{proof}

\section{Slow departures and the end of the argument for seven and eight bodies}\label{sec:slow}
Use Appendix E, writing $\rho$ for the forest threshold, $\mathcal B=-H_C$ at successive entrances and exits. Identify shared ends, necessarily the same triple by exterior separation. At either end $\mathcal B=-e-|p|^2/(2\mu_y)+O(1/s)$, hence $\mathcal B=-e+o(v^2)$ at exits with binding at least $.45v^2$ by Proposition~\ref{fast:exits}. From any ordinary end with binding at least $(.50-o(1))v^2$, trace that pair backwards. It cannot reach $.46v^2$ since $D\gtrsim h$ makes replacement error $o(v^2)$ and clipped variation is $o(v^2)$ on the identity band. Thus no such pair comes from time zero. A binding stop forces a listed value at least $(1-o(1))v^2$ even for overshoot, and every upward step ending above $.54v^2$ costs $o(v^2)$ by tracing or core variation. Take the first value reaching $.80v^2$ and the last below $.55v^2$ before it. On the inclusive stretch we have
\begin{equation}\label{slow:rise}
 \mathcal B_{\rm first}\le .56v^2,\qquad
 \mathcal B_{\rm last}\ge .80v^2,\qquad
 .50v^2\le\mathcal B_j\le .85v^2
\end{equation}
On each gap from exit $o$ to entrance $i$ use the persistent pair, $b=-A$ for its clipped energy $A=A_{ij}$, $E=b-\mathcal B$. Then
\begin{equation}\label{slow:sign}
 \mathcal B_i-\mathcal B_o=E_o-E_i+b_i-b_o,\qquad
 |b_i-b_o|\le V_I,\qquad \sum_I V_I=o(v^2).
\end{equation}
At ends $E=|p|^2/(2\mu_y)+O(1/s)$ by $v^{-4}s^{-3}=o(1/s)$. Put $L=v^{.99},P=L^2$. Cut gaps with $E_o>P$ or $V_I>P$, and cores with variation of $H^*$ above $P$. These number $o(v^2/P)$ with total positive increments $o(v^2)$ by Proposition~\ref{fast:exits} since $Ls^{1/2}\to\infty$, $E_i\ge-o(P)$ and core discrepancy is $O(v^{.965})$. Remaining cores have oscillation $\le P+o(P)$ and gaps cost at most $3P$, improved to $-18P$ if $E_i>20P$. Call gaps with $E_i\le20P$ weak. In subdividing the entire span, isolate boundary entries and cut steps crossing or touching boundaries, at most two per boundary.
Write \(m_0=\min_i m_i\), \(m_*=\sum_i m_i\) and \(m_A=\sum_{i\in A}m_i\). Fix a finite set of unit directions containing the coordinate axes. We may arrange that at each configuration some \(d\) of them form a basis with uniformly bounded inverse and satisfy
\begin{equation}\label{slow:basis}
       |e\cdot(q_i-q_j)|\ge\kappa |q_i-q_j|
       \quad\text{for all pairs and every chosen basis vector }e .
\end{equation}
Indeed for a randomly rotated orthonormal basis the probability of failure at \(2\kappa\) for a given vector and nonzero difference is \(O_d(\kappa)\), by the area of an equatorial band. Sum over \(d\binom N2\) choices and then approximate the successful frames by a sufficiently fine finite net. The choices can be uniform over the dimensions in the theorem. Fix \(B>1\) with \(\kappa B>4m_*\), increasing it so \(3B>m_0\).

\begin{lemma}\label{slow:subdivision}
Take eight scales fixed independently of \(v\), denoted by \(a>0\) for which the bands \([am_0,3Ba]\) are pairwise disjoint. The span in \eqref{slow:rise} can be divided into \(O(1+v/L)\) open intervals and their boundary points with the following properties. On each open interval there is one of the scales \(a\) and a fixed partition into components with mutual distances at least \(3Ba\). Within each component,
\begin{equation}\label{slow:motion}
 |(q_i-q_j)(t)-(q_i-q_j)(u)|\le C_1(a+L|t-u|).
\end{equation}
At any time in the interval, partition one component further into sets with all distances between sets at least \(Ba\). The velocities of the mass centers of these sets differ by at most \(C_1L\). The constant \(C_1\) is independent of the scales.
\end{lemma}

\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.
For a direction \(e\) put \(x_i=e\cdot q_i\). Use the subset scores of Section~\ref{sec:tools}, keeping track of subset mass. Let \(F(r,t)\) be the upper boundary at mass \(r\) of the convex hull of
\[
             (m_A,F_A(t)),\qquad
 F_A(t)=\sum_{i\in A}m_i x_i(t)+a m_A^2,
\]
including the empty and full sets. At fixed \(r\), \(F(r,t)\) is the maximum of finitely many smooth functions of time. Indeed the point on the polygon is either a vertex or lies on a segment joining points of distinct masses. Thus we use the individual scores at mass \(r\) and the linear interpolants between scores whose masses straddle \(r\). Their weights are independent of time.

Every subset occurring with positive weight in a maximizing combination touches the same supporting line of slope \(\ell\). It therefore maximizes \(F_A-\ell m_A\). Testing deletion and insertion gives
\begin{equation}\label{slow:vertex}
 x_i\ge\ell-2am_A+am_i\quad(i\in A),\qquad
 x_j\le\ell-2am_A-am_j\quad(j\notin A).
\end{equation}
Such a subset is separated from its complement by at least \(2am_0\). Its score has derivative \(O(v)\) by the momentum bound, and second derivative bounded below by \(-C_a\) by cancellation of internal forces. The same bounds hold for every active combination. Consequently
\[
                     F(r,t)+C_at^2/2
\]
is convex in time with one-sided slopes \(O(v)\). For convexity first increase \(C_a\) strictly. A positive interior maximum above a chord would be attained there by an active smooth branch with strictly positive corrected second derivative, which is impossible. Pass to the limit. The slope bound follows by one-sided differentiation of the finite maximum. The same \(C_a\) works at all masses.

Take all distinct subset masses \(0=r_0<\dots<r_n=m_*\). For all these masses, scales and directions simultaneously, cut at the first passages of successive multiples of \(L\) by the nondecreasing corrected right derivatives. For each multiple strictly between the infimum and supremum of a right derivative, take the infimum of the times when the derivative is at least that multiple. Coalesce coincident cuts, including those caused by a jump over several levels. The total number of intervals is \(O(1+v/L)\). On each open interval both one-sided derivatives of each corrected function range over an interval of length at most \(L\). The derivative of any corrected active branch lies between them.

For one scale and direction write
\[
 Z_j(t)=\frac{F(r_j,t)-F(r_{j-1},t)}{r_j-r_{j-1}}
                 \quad(1\le j\le n).
\]
Choose one time of simultaneous differentiability in the open interval and put \(d_j=Z_j'\) there. The functions \(Z_j\) are Lipschitz and
\begin{equation}\label{slow:difference}
                 |Z_j'-d_j|\le \frac{2L}{r_j-r_{j-1}}
                    \quad\text{almost everywhere}.
\end{equation}
The correction cancels in the difference. This bound also holds for the difference quotient in mass of derivatives of any two active branches at the indicated masses, at every interior time. In particular the tolerance is independent of \(a\).

Order labels by decreasing \(x_i\), giving each a successive interval of mass length \(m_i\). By \eqref{slow:vertex} each polygon vertex is a prefix of this order with a strict gap at an internal vertex. Thus each maximal straight side contains whole consecutive labels. Its slope \(\ell\) equals their mass average of \(x_i\) plus \(a(r'+r'')\) for its endpoint masses \(r'<r''\). Insertion at the left vertex and deletion at the right give
\[
             \ell-2ar''\le x_i\le\ell-2ar'
\]
for every such label. In particular the slope assigned to a label differs from its coordinate by at most \(2am_*\). Labels less than \(am_0\) apart in projection must share a side.

For this open time interval put indices \(j,k\) in the same class if \(Z_j=Z_k\) at some interior time, taking the transitive closure. The classes are consecutive by concavity. For \(j<k\) the difference \(Z_j-Z_k\) is nonnegative. If \(d_j-d_k\) in absolute value exceeds the sum of the two tolerances in \eqref{slow:difference}, this difference is strictly monotone with derivative bounded away from zero in absolute value almost everywhere. It cannot vanish inside. Hence all the \(d_j\) in one class differ by \(O(L)\), by a chain of at most \(n\) indices. At a class boundary there is always a strict vertex. Its prefix is locally constant by the positive gap, so each label stays in one class.

Let \(\bar d\) be a representative speed of a class. The polygon slope assigned to a label of this class varies continuously. Indeed along any convergent sequence of times one can pass to a fixed ordering, which is still admissible at the limit, where tied labels share a side. After subtraction of \(\bar d t\) this slope is a continuous selection of finitely many \(O(L)\)-Lipschitz functions, hence has the same Lipschitz bound. To see this, subtract a line of slope strictly larger than the common Lipschitz constant. At each point only branches tied there can occur sufficiently close to it, so the selection strictly decreases immediately to its right. Its minimum on any compact subinterval is therefore at the right endpoint. Apply this also to the negative selection and let the excess slope decrease to zero. It follows that
\begin{equation}\label{slow:label}
 |x_i(t)-x_i(u)-\bar d(t-u)|\lesssim a+L|t-u|.
\end{equation}

For a threshold \(b\) form the graph joining labels whose distance is less than \(b\) at some time in this open interval. As \(b\) increases, its partition into connected components can change at most \(N-1\le7\) times. For one of our eight bands the two endpoint partitions agree. Take this partition. Different components are separated throughout by at least \(3Ba\). Paths at the smaller threshold put all labels of each component in a common class for each direction. Applying \eqref{slow:label} on the coordinate axes gives \eqref{slow:motion}.

Finally take the basis in \eqref{slow:basis} for the instant of the proposed further partition. No polygon side can meet two of its sets, or two different components, since projected coordinates on a side differ by at most \(4am_*\). At each of the two vertices of a side use the score of the actual prefix as an active branch. The difference of their time derivatives divided by the side's mass is the projected mean velocity on that side. By the one-sided bounds used in \eqref{slow:difference} it differs from the mass-weighted average of the corresponding \(d_j\)'s by at most \(2L/(r''-r')\). Thus it is within \(O(L)\) of the common class speed even at a time of nondifferentiability. Average over the sides of each set, which need not be adjacent, and use the bounded inverse of the basis. All constants in these comparisons depend only on the finite mass grid, the masses and the frames. This proves the lemma.
\end{proof}

\begin{theorem}\label{slow:theorem}
Let \(N=7,\ d=6\), or \(N=8,\ 8\le d\le11\). Fix positive masses and take the pair potentials \(-m_i m_j/|q_i-q_j|\). For Lebesgue almost every initial state in the full space of positions and velocities, the classical solution exists without collision for all real time.
\end{theorem}
\begin{proof}This theorem is proved by hand and is not machine-checked in this paper.

Choose scales with $(3B+C_1)a\ll\rho$. Remove end layers of length $1/L$ in each interval (the whole interval if shorter than $2/L$). At interior entries collapse the triple. Within components velocities now differ by $O(L)$ by the lemma unless a collapsed edge has length $R<2Ba$. There is at most one, by the forest condition. Combine its ends in the lemma. They form an isolated group for time $c/L$ both ways by \eqref{slow:motion}. At speed $w\ge L$, $Rw^2\gtrsim w/M\to\infty$, $s/R=o(1)$. Appendix D expansion in one direction gives diameter $\gtrsim cw/L-O(R)$, hence $w=O(L)$. Therefore $\mathcal B=K_{\rm comp}-H+O(P)$ by exterior potentials $O(v^{1+\beta})$, where $H$ is total energy and component center kinetic energy $K_{\rm comp}$ varies by $O(v)$ under bounded forces.

Split each layer into a bounded number of lengths $\le c/L$. Within components join labels closer than $\rho/10$ once at a reference time. These groups stay separated by \eqref{slow:motion}. Only one can contain listed triples, with at most four members. Its internal energy varies by $O(v)$ by subtraction of bounded cross potentials, center energy and complement energy. The latter has power $O(v)$ by grouping tight pairs on ordinary intervals, using $|x||p_x|\lesssim v^{-1}$ for differential work. This settles groups of three.

For four, write $X,U$ for fourth relative position and velocity against the listed triple. Then $J=H_4+\mathcal B=\mu|U|^2/2-\Phi$ with cross potential magnitude $\Phi\asymp1/|X|\lesssim v^{1+\beta}$. Through the last $J\le B_0P$ and one further step the rise is $O(P)$ for fixed large $B_0$. On remaining cores $J\ge(B_0-2)P$ so $(X\cdot U)'\ge |U|^2/2$.

On a weak gap start forward at $o$ if $X\cdot U\ge0$, or backwards at $i$ if $X\cdot U\le0$. Keep this triple and write $R,w$ for starting length and speed. Provisionally $|X|\ge(R+wt)/3$, $r=|y|\le\delta|X|$ for small fixed $\delta$. Impulse is $O(1+(Rw)^{-1})=O(M)=o(w)$, improving the first bound and giving the same radial inequality. Subtraction in $H_4$ bounds $H_C$ change by $O(vM+R^{-1})=o(P)$. Thus $H_C-A=O(P)$ using weak endpoint bounds and variation. The tidal discrepancy $O(v^{-4}r^{-3})=o(1/r)$ since $r\gtrsim h$ and $D\asymp r$. Hence $|p|\lesssim L+r^{-1/2}$ and $r\lesssim s+t^{2/3}+Lt$ by scalar comparison. Dividing by $R+wt$ gives $O(s/R+(Rw^2)^{-1/3}+L/w)<\delta/3$ for large $B_0$. This proves continuation and fixes the triple at both ends since the fourth stays much farther than $s$.

Between gaps costing $-18P$, at most one weak gap remains untreated, passing from strictly negative to strictly positive radial product. On either resulting run project along the initial velocity while its change stays below half its size. Shell times $O(D/L)$ down to $D\gtrsim v^{-1-\beta}$ give total impulse $O(1+v^{1+\beta}/L)=o(P/v)$, closing the comparison. Thus net change is $o(P)$ by $J$. With $m$ negative gaps the rise is at most $(m+1)(3+o(1))P-18mP=O(P)$. Summing over cuts gives $o(v^2)+O(P)(O(1+v/L)+o(v^2/P))=o(v^2)$, contradicting \eqref{slow:rise}. Exhaust localization and reverse time.
\end{proof}

\section{From departures to completeness for nine and ten bodies}\label{sec:nine}
\begin{theorem}\label{nine:result}
Let \(N=9\) and \(d\in\{12,13\}\), or \(N=10\) and
\(d\in\{14,15\}\). Fix positive masses and use the pair potentials
\(-m_im_j/|q_i-q_j|\). For Lebesgue almost every initial
state in the full phase space the classical solution exists without
collision for all real time.
\end{theorem}
\begin{proof}This theorem is proved by hand and is not machine-checked in this paper.

Localize as in A with $m=N-3$ angular planes, excluding three short forest edges. For a small triple all exterior distances and the least singular value of the collapsed Jacobi position matrix $X$ are bounded below. Write $U$ for its velocity.
Let \(v\) tend to infinity through integers. Put
\(h=v^{-2+\epsilon}\), \(\lambda=vh\). We use \(\rho\) for the radius
at either end of a visit and \(\sigma\) for the lower radius of the
outgoing slab. The last column gives the lowest speed exponent in
the departure estimate.
\begin{equation}\label{nine:scales}
\begin{array}{c|c|c|c|c|c}
 (N,d)&\epsilon&s&\rho&\sigma&z_0\\ \hline
 (9,12),(9,13)&.00001&v^{-.79}&2s&s&.50\\
 (10,15)&.000001&v^{-1.9998}&s&v^{-1.1}&.9999\\
 (10,14)&.000001&v^{-1.9998}&s&v^{-1.008}&.9999
\end{array}
\end{equation}
Use Appendix E's stopping rule with $\rho$ replacing the core radius, calling the components visits. At a hit outer speeds are $O(v)$ and spin $O(\lambda)$ by grouping. Exterior accelerations are bounded while small, so by dipole cancellation
\begin{equation}\label{nine:energy}
 \begin{aligned}
 -C_2 v^2&\le H_C\le C_2, & H^*-H_C&=O(S^2),\\
 |\dot H^*|&\lesssim v S^2, & |\dot\Lambda|&\lesssim S^2 .
 \end{aligned}
\end{equation}
Thus total $H^*$ variation is $O(Tvs^2)=o(v^2)$ and spin remains $O(\lambda)$. Lemma~\ref{exterior:flight} supplies the free lower bound also on enlargements. All hits approach the endpoint uniformly on a fixed ending orbit by compactness of earlier subintervals. As before ends inside visits are null by shell cost $O_v(\xi^{d-1/2})$ at $S\asymp\xi$, or by bounded binary continuation when $S$ stays positive (third acceleration bounded between closest ties, speeds bounded at ties). Each incoming half transit takes $\gtrsim s/v$ by $|S\dot S|\lesssim vS+v^{-1}$. Hence $O_T(1+v/s)$ visits suffice to reach a stop.

Consider regular states on the orbits under consideration with
\begin{equation}\label{nine:slab}
 \sigma\le S\le2\sigma,\quad \dot S>0,\quad
 e\le-cv^2,\quad |p|\asymp w,\quad |\Lambda|\lesssim\lambda,\quad
 |X|+|U|\lesssim v .
\end{equation}
Here \(w\asymp v^z\), \(z_0\le z\le1\), and we impose the lower bound
on the least singular value in the tangent free motion for \(0\le t\le\tau\). The conserved bounds
and the necessary projected momentum inequalities of
Section~\ref{sec:tools} are understood. All fixed factors in these
conditions are allowed, with \(c>0\) fixed. The following are the
precise properties we use.
\begin{itemize}
\item Each dyadic speed shell has a measurable exceptional set.
The phase integral of its indicator with weight
\begin{equation}\label{nine:rate}
                  \frac{w^3}{\sigma v^2},
\end{equation}
is \(O(v^{-\delta})\) for some \(\delta>0\), summed over shells and
labels. Windows may be enlarged to include the fixed factors above.
\item Outside these windows, up to the regular endpoint, the binary
remains hard and every other distance stays larger than \(h\) by
a factor tending to infinity. This holds for a further time
\(\tau_0w^2/v^2\) for nine bodies and a fixed time \(\tau_0>0\) for
ten bodies, with \(\tau_0\) sufficiently small. An endpoint within
that time can only be a bounded collision.
\end{itemize}
These are the conclusions of Proposition~\ref{exterior:departure} for nine
bodies, Lemma~\ref{fifteen:departure} for ten in dimension fifteen and
Proposition~\ref{across:result}, using Sections~\ref{sec:fourteen}
and~\ref{sec:shoot}, for ten in dimension fourteen.
Take a sufficiently small common horizon in these estimates. The argument of Proposition~\ref{fast:exits} gives $|p|\le Dv$ on visits above $h$. Indeed a failure gives the same dyadic $V$, lower crossing and impulse $O(V/A)$, now continuing to $2\sigma(V)$ even beyond the visit by exterior separation. At first doubling of $|y|$ the secant gives $(|y|^2)'\gtrsim V|y|$, hence growth through the slab, with added spin $O(\sigma(V)^3/V)$. This passage of charge bounded below must be exceptional since a good point guarantees fixed further time. Sum over $V$ and use occupation.

On ordinary pieces use $A=v^2\mathcal A$ from Appendix B out to $\widetilde D=c_0/v$, interpolating to raw energy by twice this distance. In this neighborhood all other labels are separated by the forest condition. For either smooth clip $\phi$ below, constant on either side of $[-1.2,-.3]$, the summed variation of $\phi(A/v^2)$ is $o(1)$. The transition costs $O(v^{-1})$ per time, the bounded raw rate vanishes pointwise eventually, and the average uses $n\epsilon>5$ with virial integral $O(T+v^{-3}(1+Tv/s))$. At ends only the closest pair can contribute, $H_C=e+|p|^2/(2\mu_y)+O(1/s)$ and scaled replacement error is $O((v^2s)^{-3})$.

At hard exits ($e\le-.45v^2$) take $w=|p|$ above $v^{.40}$ for nine or $K_0s^{-1/2}$ for ten. Spin and outward sign give $\dot S\asymp w$. Project along initial $y$. While the projected speed retains half its lower bound and binding exceeds $.3v^2$, impulse and work are respectively $O((sw)^{-1}+t)$ and $O(v^{-1}((s^2w)^{-1}+t))$ by separation and tidal work. These improve both bounds for short times and large $K_0$. For ten reach $2\sigma$ in $O(\sigma/w)$ adding spin $O(\sigma^3/w)=o(\lambda)$. No hit intervenes, so the passages are disjoint, each entirely exceptional by the fixed further time. Thus for these ten-body exits $\sum w^2=o(v^2)$ outside vanishing exceptions. For nine trace backwards from $2s$ to $s$ by the same bounds on that shell, retaining outward sign by spin.

For nine take $\phi$ decreasing from one to zero on $[-.9,-.6]$. Then $b=\sum\phi(A/v^2)$ rises from zero to at least one, saturating at overshoot. Compare with $\phi(H^*/v^2)$ during visits, charging the latter minus $b$ at entry and the reverse at exit. Replacement errors sum to $o(1)$. Ends with $|p|\le v^{.40}$ cost $O(v^{-1.20})$ each and occupy disjoint adjacent times $\gtrsim s/v^{.40}$ inside visits. Indeed until $S=s$ impulse in such a short interval is $O(1/(sv^{.40}))$ from the end or last tie, where speeds are $O(s^{-1/2})$. Use $|x||p_x|\lesssim\sqrt S$ in the radial identity. Total cost is $O(v^{-.01})$. Faster entries contribute nonpositively. Faster exits cost $O(w^2/v^2)$ only for binding at least $.6v^2$. Through $w=v^{.50}$ exterior separation persists for $c/v$ by displacement, covering this cost without hit or end. Above this speed an exceptional passage pays by occupation, or a good point leaves $\gtrsim w^2/v^2$ time after exit since $s/w=o(w^2/v^2)$. The assigned intervals are disjoint in a vanishing tail. This contradicts the rise.

For ten take the identity clip of E. Repeat the list argument of I with $L=v^{.99995}$, $P=L^2$. The error $O(1/s)=o(P)$ at ends and $\sum w^2=o(v^2)$ give the same signed formula and cuts, with visit discrepancy $O(s^2)$. Apply the proof of Lemma~\ref{slow:subdivision} with ten disjoint bands (at most nine mergers). The derivative bounds hold because every active cut has fixed separation, hence includes tight pairs and small triples whole. Choose scales below the uniform exterior separation. At every list point the triple and all remaining singletons now satisfy the velocity conclusion, so $\mathcal B=K_{\rm comp}-H+O(P)$ throughout each open interval's list, without end layers. The same summation contradicts the rise. Exhaust and reverse time.
\end{proof}

\section{Free separation and nine-body departures}\label{sec:exterior}
Work in the center of mass frame on a compact set of regular initial
data, up to the fixed horizon \(T\), with fixed positive masses. Put
\(m=N-3\ge1\) and suppose the conserved angular matrix has rank at
least \(2m\) throughout this set. In dimensions \(d\ge 2m\) these sets
exhaust the data up to a null set. Indeed, in mass-normalized Jacobi
coordinates one can realize \(m\) independent coordinate wedges on
disjoint pairs of axes. A minor of order \(2m\) is thus a nonzero
polynomial, and one can localize away from its zero set.

Replace a triple by its center \(C\) with the total mass of the triple.
Write \(X,V\) for the \(d\)-by-\(m\) matrices of mass-normalized Jacobi
positions and velocities of the resulting \(m+1\) points. Equivalently,
weight each physical position and velocity column by the square root
of the corresponding mass \(M_i\) and restrict the resulting matrices
to the orthogonal complement of \((\sqrt{M_i})_i\) in label space.

\begin{lemma}\label{exterior:flight}
Take any fixed bound \(I\ge0\) on the internal angular momentum.
Suppose at a regular instant the triple has sufficiently small diameter
\(\rho\) and uniformly bounded internal angular momentum.
There are uniform \(c,\tau>0\) such that
\begin{equation}\label{exterior:free}
 \sigma_{\min}(X+tV)\ge c\qquad(0\le t\le 3\tau).
\end{equation}
If the triple stays sufficiently small up to an elapsed time
\(q\le\tau\), the free flight starting with its exterior data at \(q\)
satisfies the same bound with \(c/2\) for \(0\le t\le\tau\).
\end{lemma}
\begin{proof}
See \texttt{RankThreshold.Flight.all\_flights}. The plane barrier survives collapsing the triple (error $O(\rho)$), so $\sigma_{\min}(X)\gtrsim1$. Exterior spin is bounded, hence with $B=X^+V$ both $V-XB$ and $B-B^T$ are bounded by multiplying the spin by the pseudoinverse and projecting. For a unit bottom eigenvector $b$ of the symmetric part, eigenvalue $\gamma$, projection on $(X^+)^Tb$ gives positions $z_i$ of unit weighted second moment and speeds $\gamma z_i+O(1)$. Summing by parts expresses one as the sum of successive gaps times upper mass moments. Some gap and upper moment are both bounded below, so the gap persists on restoring the triple. Projected momentum gives $\gamma\ge-C$. Now project onto the range of $X$ and use $\sigma_{\min}(1+tB)\ge1-Ct$. Exterior accelerations stay bounded by separation, costing $O(q^2+tq)$ in the second assertion.
\end{proof}

Take \(N=9\), \(d=12\) or \(13\), and set
\[
 \epsilon=10^{-5},\qquad h=v^{-2+\epsilon},\qquad
 \lambda=vh,\qquad s=v^{-.79},\qquad
 w=v^z,\quad .50\le z\le1 .
\]
We allow fixed factors at the ends of the speed range. Write \(x,p_x\)
for the separation and conjugate momentum of a pair in the triple,
\(g\) for its center, \(f\) for the third particle and \(y=q_f-q_g\),
\(p=\mu_y\dot y\). With the two reduced masses \(\mu_x,\mu_y\), put
\[
 S^2=\mu_x|x|^2+\mu_y|y|^2,\qquad
 \Lambda=x\wedge p_x+y\wedge p .
\]
For pair masses \(m_1,m_2\) write
\(e=|p_x|^2/(2\mu_x)-m_1m_2/|x|\) for its internal energy.
\begin{proposition}\label{exterior:departure}
Consider states satisfying the energy and angular momentum bounds
of the compact set and
\[
 S\asymp s,\quad S'>0,\quad e\le-c_0v^2,\quad
 |p|\asymp w,\quad |\Lambda|\lesssim\lambda,\quad
 \|X\|+\|V\|\lesssim v ,
\]
where \(c_0>0\) is fixed. Assume \(\sigma_{\min}(X+tV)\gtrsim1\)
for \(0\le t\le\tau\). There are constants \(\tau_0,\delta>0\)
and measurable exceptional sets \(\mathcal B_{v,w}\) of such states
with
\begin{equation}\label{exterior:rate}
 \sum_w \int \frac{w^3}{s v^2}\,
       \mathbf 1_{\mathcal B_{v,w}}\,d\Gamma
 \lesssim v^{-\delta},
\end{equation}
where \(d\Gamma\) is Lebesgue measure on reduced phase space and the
sum uses dyadic speed shells. Restoring the bounded center variables
costs a constant factor.
Outside these sets, for the next \(L=\tau_0w^2/v^2\) units of time
within the regular lifetime, the pair retains at least half its binding
and every other physical distance divided by \(h\) tends uniformly to
infinity with \(v\). In particular no triple hits \(h\) there.
A finite maximal endpoint at or before \(L\) can only be a bounded
binary collision.
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

Use the outgoing comparison of Appendix C. Binding gives $|x|\lesssim v^{-2}, |x||p_x|\lesssim v^{-1}$, so $y\cdot p\asymp sw$ by spin and sign. At fixed $y$ pass to limiting momentum $p'$ with bounded inverse Jacobian, $y=t_0p'/\mu_y+O(\lambda/w)$, $t_0\asymp s/w$. Shear exterior positions by $-t_0V$, preserving volume and spin.

As in Appendix C let O join outsiders and F join $f$ or $g$
to an outsider, pointing toward the latter. Collapse $f,g$ to $C$.
F edges with the same collapsed label are siblings.
For sheared difference $X_i$ and physical velocity difference $u_i$
on this label, use the lines of
Section~\ref{sec:incident}
\begin{equation}\label{exterior:lines}
 A_i(t)=X_i+(t+t_0)V_i,\qquad V_i=u_i+\theta_i p'.
\end{equation}
Here $\theta_i=0$ on O and $-1/M_f$ or $1/M_g$
on F according to its starting point, with $M_f,M_g$ the masses.
Thus we use the free center $C$
and relative vector $(t+t_0)p'/\mu_y$,
within $O(\lambda/w+w^{-2}\log v)$ of the
Kepler comparison throughout.

There is a fixed \(c_2>0\) such that \(U_i=|X_i|\ge c_2\), all O
lengths are at least \(c_2\), and for siblings \(i,j\)
\begin{equation}\label{exterior:siblings}
 |A_i(t)|+|A_j(u)|\ge c_2\qquad (0\le t,u\le L).
\end{equation}
Indeed, weights proportional to \(|\theta_j|(u+t_0)\) and
\(|\theta_i|(t+t_0)\) cancel the \(p'\) terms in the convex mean.
What remains is a collapsed free edge at the mean time. The same
lower bound on the collapsed edge implies that a sufficiently small
F length requires \((t+t_0)w\gtrsim1\).
By the energy shell and transverse bound, integrating the longitudinal coordinate over length $O(s)$ gives with the rate
$I_d=v^{-d-4}\lambda^{d-1}w^4$, leaving exterior volume and normalized $p'$ volume. Use C with bounded translated angular balls, suppressing logarithms. In twelve dimensions $I_{12}=v^{-27+4z+11\epsilon}$. For F put $H=\max(1,|V_i|)$, $J=|X_i\wedge V_i|$. For $J\le B$ put $X_i$ first in C's triangular order ($m=6$). In the tests below $U_i\gtrsim1$, $B/U_i=o(w)$, so $D_1\le B/U_i$, $B_1\asymp U_iw$. In dimension twelve the cost is bounded up to logs by $I_{12}v^{30}HU_i(U_iw)^5(B/(U_iw))^{11}=I_{12}v^{30}HU_i^{-5}w^{-6}B^{11}$. Dimension thirteen gains a factor $v^{-2+\epsilon}B/(U_iw)$. Discard
$J\le v^{-.29}U_i^{5/11}$, also $J\le v^{-.21}$ for $H\le v^{.22}$ and $J\le B(H)/H$ for $z\ge.65,H\ge v^{.22}$, where $B(H)=B_0(1+\log H)^2$. The powers are $3-2z+11\epsilon$ plus respectively $1-11(.29),.22-11(.21),-10(.22)$, all negative in range. Thus lengths exceed $c v^{-.29}/H$ and inverse-square integrals are $O(v^{.29})$ by projection.
For distinct incident collapsed edges, at least one F, and
$0\le u\le t\le L$ put
$r=|A_1(u)|$,
$R=|A_2(t)|$,
$H=\max(1,|V_1|,r)$,
$K=\max(1,|V_2|,R)$.
Thus both mesh sizes
$\alpha=r/H$ and
$\beta=R/K$
are at most one.
Define
\begin{equation}\label{exterior:gap}
 D=\max\{t-u,\min(\alpha,t+t_0),\beta\}.
\end{equation}
Exclude a state if some such ordered pair satisfies
\begin{equation}\label{exterior:ordered}
 rR\le v^\xi D/H,\qquad
 \xi=\begin{cases}
 .26 & K\le 2v^{.22},\\
 .16 & K>2v^{.22},\ H\le 2v^{.22},\\
 .02 & \text{otherwise}.
 \end{cases}
\end{equation}
The two-column bound of C gives $v^{20+11\xi}D^5 H^{-5}K^6\min(1,(H/w)^7)$. Including $I_d$, writing $H=v^l,K=v^k$, gives $-7+4z+11\epsilon+11\xi-5l+6k-7(z-l)_+<0$ by using $-5z$ for the two $l$ terms or $2l-7z$ when $l\le.22$. For siblings when $z\ge.65,H\ge c_3w$ ($c_3$ small), impose the same exclusion with $\xi=.01$. Their grid values determine one position and velocity at determinant $\asymp D$ per component. Thus the cost is $I_d v^{30}HK(rR/D)^{11}$, saving a power since $K\lesssim H$ (otherwise $R\gg H$, $r\lesssim v^{.01}/H^2$ violates the floor). Dimension thirteen gains $v^{-2+\epsilon}$ against at most $v^\xi$ extra. Use enlarged closed grid windows.

\paragraph{Following the lines.}
Mark first F entry at $a$ into radius $b=B(H)/H^2$ for $H\ge H_0$. Choose $B_0$, then $H_0$ large and $\tau_0$ small. Slower edges remain separated. A mark requires $a\gtrsim1/H$ and $J\le B(H)/H$, hence $H\lesssim v^{.29}$ up to logs. Therefore $z\ge.65$ by the horizon, giving $H<v^{.22}$ and $J>v^{-.21}$.

Until entry or the horizon assume the bounds of Lemma~\ref{incident:tool2} and lengths comparable to the line lengths. At target length $R$ each distinct incident source contributes impulse $O(1/(rH))\lesssim v^{-\xi}R/D$ per bin by residence, thus displacement $o(R)$ after summation. Two O edges cost $O(\tau_0^2)$. Self displacement before entry is $O(R/(H^2b)+(1+\log H)/H^2)$ by integrating $(R+r)/(Hr^2)$ along the line. For a small target $(t+t_0)w\gtrsim1$ forces $w\gtrsim v^{2/3}$, so the Kepler line error $O(\lambda/w+w^{-2}\log v)$ is negligible even at the floor. For $z<.65$ all displacements from other forces are $O(Lv^{.29})=o(1)$ and small targets impossible. For an untested slow sibling source, if $R$ is small compared to $tw$ the source stays at distance $\gtrsim tw$ back to zero by its speed, costing $O(w^{-2})$ in displacement. Otherwise $tv^{.29}=o(R)$. These bounds close the position comparison, including the mutual Kepler error by absorption with integral $O(1/(sw^2))$ and quadrupole impulse $Q=O(v^{-4}/(s^3w))$.

At a mark put $D_*=b+H(t-a)$. The forward exclusion gives incident lengths $\gtrsim v^{.16}D_*/B(H)\ge v^{.15}D_*$ since $a\gg b/H$. The sibling has length $\gtrsim tw$ by speed difference. A further simultaneous mark is excluded by the two meshes. In reverse order incoming impulses per bin are $O(v^{-.26}b/\max(a-u,b/H))$, sibling $O(1/w)$, self $O(1/(Hb))$. Thus position errors are small fractions of $b$ and velocity errors $O(H)$.

Start the wedge comparison at $t_*=v^{-.48}=o(a)$. Before $t_*$ the marked line stays $\gtrsim1$ away since $Ht_*=o(1)$, so self impulse is $O(t_*)$. By \eqref{incident:position} and \eqref{incident:velocity} the initial wedge error and subsequent torque, with arm $O(b+H(a-u))$ and self force radial, cost up to logarithms
$Ht_*+v^{-.26}bH/a+H/w+HQ+H/(t_*w^2)=o(v^{-.21})$
since $bH/a\lesssim B(H)$ and $w\ge v^{.65}$. If the edge contains $g$, cancellation of the binary first moment leaves acceleration $O(v^{-4}b^{-4})$, adding torque integral $O(Hv^{-4}b^{-4})=O(v^{-2.02})$ since $b\ge H^{-2}$ and $H<v^{.22}$. Thus the wedge exceeds $v^{-.21}/2$. Thereafter bootstrap half this lower bound and relative energy bounded above by $CH^2$. The centrifugal inequality gives distance $\gtrsim v^{-.43}$, so perturbations including pair quadrupole are $O(v^{-.30}/D_*^2)$. Lemma~\ref{incident:tool1} and torque integral $O(v^{-.30}\log v/H)$ improve the bounds. The resulting $O(D_*)$ displacements are absorbed by incident separation, using \eqref{incident:stopped} for the unmarked member of $f,g$. The marked force through $a$ costs $O(b+(t-a)/(Hb))=O(D_*)$ by self displacement and impulse. The mutual tail costs $O((t-a)/(aw^2))=o(D_*)$ and unmarked forces retain weight $t-u$. Total impulse is $o(w)$ and tidal work is
$O(v^{-1}(1/(s^2w)+v^{1.29+.29}+v^{3(.43)}))=o(v^2)$.
This preserves outward projection and binding. The distance bounds leave only bounded binary collision at an endpoint.
\end{proof}

\section{Ten bodies in dimension fifteen}\label{sec:fifteen}
As in Appendix~\ref{sec:tools}, assume $\sigma_{14}(L)\gtrsim1$ for angular momentum. Lemma~\ref{tools:plane}(b) gives $\sigma_7(Q)\gtrsim1$. Use Appendix~\ref{sec:nine} triple notation, breaking closest-pair ties by label.
Let \(H^*\) be the total energy minus the energy after replacing the
triple by its mass at \(C\) with the center velocity. We use the scales
\begin{equation}\label{fifteen:scales}
 \epsilon=.000001,\quad h_0=v^{-2+\epsilon},\quad
 \lambda=vh_0,\quad s=v^{-1.9998},\quad
 \sigma=v^{-1.1},\quad z_0=.9999 .
\end{equation}
Here \(h_0\) denotes the hit radius \(h\), \(s\) bounds the core
containing a hit, and the departing body will be tested farther out,
at \(S\asymp\sigma\). Appendix~\ref{sec:nine} gives the reduction to this test in
dimensions fifteen and fourteen, in the latter case with
\(\sigma=v^{-1.008}\). Here and in Appendix~\ref{sec:fourteen}, $d,h$ in $D=v^d,H=v^h$ are time and speed exponents.
\begin{lemma}\label{fifteen:departure}
In dimension fifteen consider states on the above orbits with
\[
 \sigma\le S\le 2\sigma,\qquad \dot S>0,\qquad
 e\le-cv^2,\qquad |p|\asymp w=v^z,\quad z_0\le z\le1 .
\]
Fix \(c>0\) and suppose \(|\Lambda|\lesssim\lambda\) and all
outer positions and velocities are
\(O(v)\). Fixed factors are allowed at both ends of the speed range.
There are measurable exceptional sets of states whose phase integrals,
weighted on each dyadic shell by
\begin{equation}\label{fifteen:rate}
                    \frac{w^3}{\sigma v^2},
\end{equation}
sum to \(O(v^{-\eta})\) for some fixed \(\eta>0\). From any remaining
state, for a fixed time \(\tau>0\) or until the regular endpoint, the
pair stays bound with energy at most \(-cv^2/2\) and every other
distance is larger than \(h_0\) by a power of \(v\). An earlier finite
endpoint is a bounded binary collision.
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

Use K's lines with $\sigma$ replacing $s$. The plane barrier again supplies exterior separation and Lemma~\ref{exterior:flight} applies. In any bounded projection, summing projected momentum over successive gaps times their lengths gives
$\sum m_i q_i^\parallel\dot q_i^\parallel\ge-C(1+\max|q_i^\parallel|)$.
Shearing costs $O(t_0v^2)$ and internal modes $O(v^{-1}+\sigma w)$, both bounded also in fourteen dimensions. Use K's inner factor $I_{15}=v^{-33+4z+14\epsilon}$. With $H=v^h,U=v^x$ the exclusion $J\le v^{-\beta}$, $\beta=(5+h-7x)/14+.001$, costs $v^{42}U^7 v^7$ outside by placing $X$ last, with axial and transverse widths $H,v^{-\beta}/U$ for $p'$. Thus the exponent is $16-11z+14\epsilon+h-7x-14\beta<-.012$. Thus $rH\gtrsim v^{-.43}$ for F.
Consider two incident edges of the collapsed graph with distinct
labels, at least one of type F. Use the first as source at time \(u\)
and the second as target at \(t\), with \(0\le u\le t\le\tau\). For
line lengths of sizes \(r,R\) at these times put
\[
 \begin{gathered}
 H=\max(1,|V_1|,r),\qquad K=\max(1,|V_2|,R),\\
 \alpha=r/H,\quad \delta=R/K,\quad
 D=\max\{t-u,\min(\alpha,t+t_0),\delta\}.
 \end{gathered}
\]
Write \(H=v^h,\ K=v^k\). Discard the window
\begin{equation}\label{fifteen:window}
          rR\le (1+\log v)^{20} v^\xi D/H ,
\end{equation}
allowing fixed factors throughout. Take \(\xi\) to be the maximum
of \(\xi_0=.0001\) and the applicable entries in the following table.
\begin{equation}\label{fifteen:rules}
 \begin{array}{lll}
 \text{Target rule}& (5+k)/14+.005-k & k\le .41\\
 \text{Source rule}& (5+h)/14+.005-k & h\le .41
 \end{array}
\end{equation}
For siblings use \eqref{fifteen:window} only when
\(|V_1|\ge c_0 w\), with \(c_0>0\) sufficiently small compared with
the lower bound for \(|V_1-V_2|/w\). In this case use \(\xi=\xi_0\)
and the full \(D=\max(t-u,\alpha,\delta)\).

\paragraph{Distinct labels.}
Write $v^f=\mathcal T=\max(u,\alpha)$, $v^g=\mathcal S=\max(t+t_0,\delta)$, $(D,r,R)=(v^d,v^p,v^q)$, suppressing logarithms. Since $U_i\gtrsim1$, $\mathcal TH,\mathcal SK\gtrsim1$. Use C's outward grid with $O(\mathcal T D/(\alpha\delta))$ pairs, gap comparable to $D\lesssim\mathcal S$, $s_2\asymp\mathcal S$, $|s_1|\lesssim\mathcal T$, $s_1\asymp\mathcal T>0$ unless $\mathcal T\lesssim\alpha$.
The grid values
\(Z_i=X_i+s_iV_i\) lie in balls of radii \(O(r),O(R)\).

\paragraph{The last angular variables.}
In mass-normalized label space an oriented difference from \(i\)
to \(j\) has vector \(e_j/\sqrt{m_j}-e_i/\sqrt{m_i}\), using the
collapsed masses. Let \(A\) be the inverse Gram matrix of the two
label vectors, complete their span by five orthonormal directions,
and put \(b=A\theta\), \(\theta=(\theta_1,\theta_2)^T\). We have
\(b_2\ne0\). For second edge O this follows from incidence and
\(b_2=A_{12}\theta_1\). For second edge F the ratio
\(\theta_2/b_2\) is positive. Indeed with \(G_0=A^{-1}\), the sign
of \(b_2\) is that of
\((G_0)_{11}\theta_2-(G_0)_{12}\theta_1\). Either \(\theta_1=0\)
or the two F coefficients agree or have opposite signs, with
\(0<(G_0)_{12}<(G_0)_{11}\).

Change first to \(Z_1,Z_2,V_1,V_2,p'\), with constant Jacobian.
Retain \(V_1\) and replace \(V_2\) by
\[
 W=b_1X_1+b_2X_2,\qquad
 V_2=\frac{b_1 X_1+b_2 Z_2-W}{b_2s_2}.
\]
This costs \(O(\mathcal S^{-15})\). The contribution of the two
labels to angular momentum is
\[
 \sum_{i,j=1}^2 A_{ij}X_i\wedge V_j-W\wedge p'.
\]
In the sum, the terms containing \(V_2\) equal \(a\wedge V_2\), where
\(a=A_{12}Z_1+A_{22}Z_2+A_{12}(s_2-s_1)V_1\).
Thus the last wedge is \(W\wedge(a/(b_2s_2)-p')\), up to an
angular translate depending only on the grid parameters, \(Z_i,V_1\).
The last position and momentum lie in translated balls of radii
\(O(\mathcal S K)\) and \(O(w)\).
At fixed frame the five complementary modes and last wedge cost $v^{30}(\mathcal S K)^6w^6$ by the flat triangles in C. Multiply by $I_{15}$, grid count and $(rR)^{15}\mathcal S^{-15}H^{15}w^{-15}$. The exponent is at most
$-3-5z+14\epsilon+14\xi+2h+7k+6d+9(d-g)+f$.
Target and source rules give at most $-1-6k+.071$ and $-3+3h-7k+.071$, respectively. The basic rule leaves
$-8+.002+2h+7k+6d+f$.

Project normally to the span $B$ of the five complementary positions and to $W$. In each of nine such directions $X=l X_1$, $l=(1,-b_1/b_2)^T$. Thus $X^TAV\ge-C(1+|X_1|)$ since $p'$ cancels, and $l^TA=(\det A/b_2)(\theta_2,-\theta_1)$. For second edge F substitute the grid equations. The coefficient of $-X_1^2/s_1$ interpolates between $\det A\,\theta_2/b_2$ and $l^TAl$ at ratio $s_1/s_2$. Hence
$|V_1|\lesssim r/\mathcal T+R/\mathcal S+1+\mathcal T^{-1/2}$,
trivial for $\mathcal T\lesssim\alpha$. The second term has exponent $\le.4301$ by the first floor, saving $9(h-.4301)_+$ powers. The last two save $9h/2$ since $-f\le h$. Both suffice against $-1+.002+2h$. For the first term one component replaces $f$ by $p-h$. Only $k>.8$ needs consideration. Then $q\ge-(5+8k-7g)/14-.001$ by the single test with $U_2\asymp\mathcal S K$ when $R\ll\mathcal S K$, otherwise $R\gtrsim1$. Thus $p\le d-h+.0001-q$ gives at most $-1+.004+13/14$.

For second edge O take $h>.41$ by the basic bound. Then $R\gtrsim1$, $r=o(1)$, $x=f+h$ and $q\le(5+h-7x)/14+.0011+d$. The $V_1$ term drops out, leaving quadratic coefficient $-l^TAl/s_2$. Hence projected $|X_1|\lesssim R$, $|V_1|\lesssim R/\mathcal T$.
We also claim, in vector notation,
\begin{equation}\label{fifteen:height}
                 \operatorname{dist}(W,B)\lesssim U(1+R).
\end{equation}
Orient the edges from \(C\) to \(i\) and from \(i\) to \(j\).
In any projection perpendicular to \(B\), the remaining labels
coincide with the mass center of \(C,i,j\). Indeed the projected
mass-normalized configuration lies in the span of the two label
vectors. Uniform independence gives
\(\operatorname{dist}(X_1,B+\R X_2)\gtrsim1\). Choose a vector
perpendicular to \(B,X_2\) of norm at most one whose product with
\(X_1\) is \(-a_0\) for a small fixed \(a_0>0\), by rescaling the
negative normal component. Add to it a vector of length \(c'/U\)
along the projection of \(X_2\) off \(B\), with \(0<c'<a_0/2\).
In this bounded direction \(i\) is below \(C\) by between \(a_0/2\)
and \(3a_0/2\), and \(j\) lies above \(i\) by
\(c'\operatorname{dist}(X_2,B)/U\).

If the latter gap exceeds a sufficiently large multiple of \(1+R\),
then \(i,j\) are opposite extremes with fixed gaps, since their
masses and that of \(C\) are fixed. Undoing the shear and resolving
the triple changes positions by \(o(1)\). Projected momentum applied
at both extremes bounds the projection of \(V_2\) below by a fixed
negative constant. This contradicts
\(|X_2+(t+t_0)V_2|\lesssim R\) at the original time. It follows that
\(\operatorname{dist}(X_2,B)\lesssim U(1+R)\), proving
\eqref{fifteen:height} by linearity.
This adds $x+q-g-k+9\min(0,q-x)$, giving at most $-1+.002+2(6/14+.0011)$ by the bound on $q$.

For siblings use K's determinant and six remaining modes at $v^{42}$, giving $9+4z+14\epsilon-13h+k+14\xi_0$. The floors imply $R\lesssim v^{.4301}D$, $K\lesssim H$ by speed difference, $r\lesssim v^{.4301}DK/H$. If $R\gtrsim1$ then $r=o(1)$, otherwise $U\asymp(t+t_0)K$, $D\lesssim t+t_0$. Thus $\mathcal T\asymp U/H$, and $r/\mathcal T,R/\max(t+t_0,D)\lesssim v^{.431}$. Normally to the six remaining positions both projected velocities are $-X/s_i+O(v^{.431})$. The collapsed velocity is their convex mean with fixed positive weights. The projected inequality therefore gives $|X|/\mathcal T\lesssim v^{.5}$ since $\mathcal T\gtrsim1/H$. Nine components of $p'$ cost $v^{9(.5-z)}$ extra, sufficient.

\paragraph{Motion.}
Repeat K with floor $v^{-1.43}$ and impulse $O(v^{.43})$. The Kepler error is smaller than the floor, $Q\lesssim v^{-1.6999}$, and slow sibling displacement is treated as there. A mark implies $H\le v^{.39}$ by the single cutoff, hence $J>v^{-m}$, $m=(5+h)/14+.001\le.386$. The two ordered meshes exclude other marks, incident lengths exceed $c v^\xi D_*/B(H)$, and the sibling stays at distance $\gtrsim tw$. Use $t_*=v^{-.6}$. Since $U\asymp aH$ the early self impulse times $U$ is $O(t_*/U)$. Other incoming torques cost $O(v^{-\xi}bH)$ per bin with $\xi+h\ge m+.004$ by the target rule. Also $H/w+H/(t_*w^2)+HQ=o(v^{-m})$. Thus the wedge retains half its bound.

After entry the same energy and wedge argument gives distance $\gtrsim v^{-.78}$. Quadrupole error is $o(D_*^{-2})$ since $-4+4(.78)+2(.39)<0$, its torque $O(v^{-4+3(.78)})$. Other incident torques cost $O(B(H)v^{-\xi}/K)$ per bin by separation and residence, with $\xi+k\ge m+.004$ by the source rule. Mutual and sibling impulses cost $O(1/(aw^2))$ with arm $O(H)$. This closes the angular estimate. Center cancellation and the energy bound give $O(D_*)$ displacements. Retain pre-entry forces with the final time weight for unmarked points, adding $O((t-a)/(aw^2))=o(D_*)$ for the mutual tail. The marked work adds $O(v^{-1+3(.78)})=o(v^2)$. The remaining comparisons and endpoint follow as in K.
\end{proof}

\section{Ordered approaches for ten bodies in dimension fourteen}\label{sec:fourteen}
Keep Appendix L's localization in dimension fourteen (seven independent wedges), outgoing state, short fixed horizon $\tau$ and lines, changing $\sigma$ to $v^{-1.008}$. Again $t_0v^2=o(1)$, $\lambda=o(\sigma w)$ and $\sigma w^2\gtrsim v^{.9918}$. Weighted volume includes $I_{14}=v^{-31+4z+13\epsilon}$ and uses normalized $p'$ volume. For F, $H=\max(1,|V|)=v^h$, $U=|X|=v^{x_0}$, put $\beta=(8+h-6x_0)/13+.003$. Discard $|X\wedge V|\le v^{-\beta+.002}$. Six complementary modes cost $v^{42}$, the last $U^7v^7$, and the $p'$ tube costs $H(v^{-\beta+.002}/U)^{13}w^{-14}$, giving exponent $10(1-z)+13\epsilon-.013<-.011$. Thus F lengths exceed $c v^{-1.70}$.
Consider \(0\le u\le t\le\tau\) and lengths of orders \(r,R\)
on the first and second line respectively.  Put
\[
 H=\max(1,|V_1|,r),\qquad K=\max(1,|V_2|,R),\qquad
 \xi=.0001 .
\]
We test the inequality
\begin{equation}\label{fourteen:window}
 rR\lesssim v^\xi D/H
\end{equation}
with any fixed logarithmic enlargement.  For siblings take
\[
 D=\max(t-u,r/H,R/K).
\]
For two distinct incident collapsed
edges, at least one of type F, take
\[
 D=\max\{t-u,\min(r/H,t+t_0),R/K\},\qquad r\gtrsim H^{-2}.
\]
We call the latter a mixed window.  The source restriction permits
tests up to a first mark as in Appendix~\ref{sec:shoot}.

We bin scales dyadically with fixed enlargements, using lengths from
\(v^{-4}\) to \(O(v)\).  All other scales below have polynomial
ranges.  Lowercase letters denote exponents of \(v\), in particular
\(p,q,h,k,d\) correspond to \(r,R,H,K,D\).  In power comparisons
we suppress fixed factors and fixed powers of \(1+\log v\).
Equivalently the non-strict constraints apply to subsequential limits
of logarithms to base \(v\).  Strict margins then absorb the binning
and the sum over bins.  Here \(d\) denotes a time exponent, and
\(h\) a speed exponent.

For distinct collapsed edges use the local notation
\[
 T=\max(u,r/H),\qquad S=\max(t+t_0,R/K),\qquad
 f=\log_v T,\qquad g=\log_v S .
\]
As in Appendix~\ref{sec:fifteen}, use $Z_i$ and grid steps on scales $r/H,R/K$, rounding outwards with gap comparable to $D$. For siblings scale both meshes and outward shifts by a fixed small factor so positive grid times stay small. Count $O(HKD/(rR))$ for siblings and $O(THKD/(rR))$ for distinct edges.

\begin{lemma}\label{fourteen:sib}
The cost of sibling windows satisfying \eqref{fourteen:window}
with \(H\gtrsim v^{.85}\) decreases by a power of \(v\).
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

K's determinant and six remaining modes give exponent $11+4z+13\epsilon-12h+k+13\xi$. Project off the six positions, writing $x,a,p$ for projected initial difference, collapsed speed vector and $p'$, $Y_i=x+s_i a$. Then $|x|\gtrsim1$, $x\cdot a\ge-C|x|$ by the two extreme groups in this direction. Thus for nonnegative grid times $|Y_i|\gtrsim1$, $Y_1\cdot Y_2>0$. Projected angular momentum gives $|Y_1\wedge Y_2|\lesssim D$. Bin $M=\max(1,|p|)$ at cost $(M/w)^8$.

Since $rR=o(1)$ but $r+R\gtrsim1$ by sibling separation in K, exactly one tends to zero along a subsequence. If $r=o(1)$, $s_1>0$ by initial separation and rounding error $O(r/H)$ and $Y_1$ points asymptotically along $\theta_2p$ by opposite signs. Projection along it gives $R\gtrsim1+s_2 M$, and $D\lesssim s_2$. Fixing $Z_1,p'$ the wedge confines seven transverse entries of $Z_2$ to width $O(D)$, fraction $O(M^{-7})$. If $R=o(1)$, $s_2>0$, $|Y_2|\gtrsim1+s_2M$. Now $r\lesssim|X|+s_2H\lesssim s_2(K+H)$, so $D\lesssim s_2(1+K/H)$. At fixed $Z_2,p'$ seven widths for $Z_1$ are $O(D/|Y_2|)$, fraction $O((1+K/H)^7M^{-7})$ even for negative $s_1$. Adding $-7z+7(k-h)_+$ leaves exponent below $-.14$.
\end{proof}

\paragraph{Mixed windows.}
Set $j=\log_v(D/(HrR))$, $L=SK$. Repeat the angular substitution of Appendix~\ref{sec:fifteen} with the same inverse Gram matrix and $W$. Write $\mathcal F$ for the span of the five complementary positions and $W$. Its six free last momentum coordinates can be those of $p'$ by translation and reflection. The factors after $I_{14}$ are
$(THKD/(rR))(rR)^{14}S^{-14}v^{30}L^6 w^6 H^{14}w^{-14}$.
\begin{equation*}\tag{A}\label{fourteen:A}
 E_0=-5+.0006+2h+7k+6d+8(d-g)+f-13j .
\end{equation*}
Project by $P$ off $\mathcal F$. Then $x=PX_1$ has length bounded below by independence, $PX_i=\ell_i x$, $\ell=(1,-b_1/b_2)^t$. Projecting both slots gives
\begin{equation*}\tag{B}\label{fourteen:B}
 \big|x\wedge P(\theta_2 V_1-\theta_1 V_2)\big|\lesssim1 .
\end{equation*}
Use also the projected quadratic of Appendix~\ref{sec:fifteen} in direction $x/|x|$. These tests involve only normal components of $Z_i,V_1$, since $PV_2=(PZ_2-\ell_2x)/s_2$.

For F second, if $T\lesssim r/H$ change $PZ_1$ to $x$ in an $O(r)$ ball, then at fixed $x,PZ_2$ the wedge restricts seven components of $PV_1$ to bounded intervals. Otherwise put $M=\max(1,r/T,|\theta_1|R/S)$. The quadratic gives $|x|^2/T\lesssim1+(1+M)|x|$, hence $|x|\lesssim TM$. Change $PV_1$ to $x$, costing fraction $\min(1,(M/H)^8)$. At fixed $x$ use the wedge on the larger scale of $\theta_2PZ_1/s_1,\theta_1PZ_2/s_2$, saving $M^{-7}$. Thus in both cases with $b=1-k$,
\begin{equation}\label{fourteen:F}
 E=E_0-7h=2+.0006-5h-7b+6d+8(d-g)+f-13j .
\end{equation}
For O second $R\gtrsim1$ and $|x|\lesssim R$ by Appendix~\ref{sec:fifteen}. Either change gives fraction $\min(1,(R/(TH))^8)$, as $r\asymp TH$ in the first case. The wedge saves $(S/R)^7$ on $PZ_2$. Appendix~\ref{sec:fifteen} bounds the sixth entry of $W$ by $O(THR)$. With $a=f+h$ this adds $a+q-g-k$ to the exponent, giving
\begin{equation*}\tag{C}\label{fourteen:C}
 \begin{aligned}
 E={}&1+.0006+h-6b+6d+8(d-g)+6g\\
     &{}-4q-2(q-a)_+-6(a-q)_+-13j .
 \end{aligned}
\end{equation*}
We may increase \(.0006\) to \(.001\) in the upper exponents
\eqref{fourteen:F} and \eqref{fourteen:C}, as will be convenient
in Appendix~\ref{sec:across}.  Discard bins with \(E<-.001\).
For all remaining bins the following margins hold, with
\(A=E/3+.005\) now a scalar,
\begin{equation}\label{fourteen:margins}
 \begin{array}{c|ccc}
 \text{second edge}&g+k-q& k+q-A & \text{further restriction}\\ \hline
 \mathrm F & >.50 & >.15 & h<.401\\
 \mathrm O & >.48 & >.30 & q<.501 .
 \end{array}
\end{equation}
Here and in the estimates below the strict inequalities are uniform
in the limiting exponents.

Indeed \(0\le h,k\le1\), \(-2h\le p\le f+h\le h\), and hence
\[
 d-2h-j\le q\le h+d-j,\qquad j\ge-.0001 .
\]
For F, \eqref{fourteen:F} gives
\(5h\le2.0033\) and \(7k\ge4.9967+5h-6d-f\).
Thus \(g+k-q\ge k-h-.0001>.50\), and
\[
 3(k+q)-E\ge 5-.001-h-4k-3d-8(d-g)-f+10j>.465 .
\]
For O, \(q\ge0\), and dropping the two nonpositive terms involving
\(a\) gives \(4q\le2.0033\) and
\(6k\ge4.9967-h-6d-6g+4q\).  Therefore
\[
 \begin{aligned}
 6(g+k-q)&\ge4.9967-h-6d-2q>6(.48),\\
 3(k+q)-E&\ge5-.001-h-3k-6d-8(d-g)-6g+7q+13j>.915 .
 \end{aligned}
\]
These inequalities prove \eqref{fourteen:margins}.  In particular
\(R/K=o(S)\) by a power, \(t+t_0\asymp S\), and
\(K\asymp |V_2|\), \(|X_2|\asymp L\).  Indeed the margins
give \(k>0\), so \(R=o(SK)\) implies that the speed determines
\(K\).  Then \(|X_2+(t+t_0)V_2|=O(R)=o(SK)\) gives the last claim.

Put $\Pi=\operatorname{span}(X_1,V_1)$. Fix normal data and frame entries of $Z_1,V_1$. Integrate $W$ before frame entries of $Z_2$ since its envelope about $b_1 X_1$ and height are independent of them. Now $X_2$ is fixed. Within the second cell the coefficient $s'/s_2$ of $Z_2$ is bounded below. Approaching $\Pi$ within $v^{-\delta}\le R$ reduces four of six widths to this scale and refining the second grid at step $v^{-\delta}/K$ costs one power back, giving exponent $E-3(q+\delta)$.
\subsection*{Projection off the first approach plane}
There is a simultaneous estimate for all times which also controls
the inverse-square integral.  Below \(P\) denotes first
orthogonal projection onto \(\mathcal F\), followed within
\(\mathcal F\) by orthogonal projection off the image of \(\Pi\).
In particular \(P\) annihilates \(\Pi\).  Write
\[
 x=P X_2,\qquad z=P Z_2,\qquad L=SK .
\]
Here \(z\) denotes a vector only in the projected line formulae.

\begin{proposition}\label{fourteen:area}
For a mixed window of upper exponent \(E\ge-.001\), the condition
\(|x\wedge z|\lesssim v^{-A}LR\) has cost \(O(v^{E-3A})\) up to
logarithmic factors, uniformly for bounded \(A\ge0\).
In particular, for \(A=E/3+.005\) the following estimate holds
outside a set of cost \(O(v^{-.015})\) up to logarithmic factors,
\begin{equation*}\tag{D}\label{fourteen:D}
                 |x\wedge z|\gtrsim v^{-A} L R .
\end{equation*}
\end{proposition}

\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.
Fix the normal data and the frame components of \(Z_1,V_1\) as in
the preceding estimate.  Bin \(|x|/L\) at dyadic scale
\(\alpha\lesssim1\), down to a final ball of radius \(v^{-A}\)
in these units.  If \(|x|\lesssim\alpha L\), the first five
components of \(X_2\) lie within \(O(\alpha L)\) of a fixed
subspace of dimension at most two.  Since \(b_2\ne0\), the first
five entries of \(W\) satisfy the corresponding affine restriction.
Inside their five intervals of length \(O(L)\) the fraction is
\(O(\alpha^3)\).  The height bound for O is retained in full on the
sixth entry.  For F all six entries have width \(O(L)\) and the
first fraction can even be taken to be \(O(\alpha^4)\).

At fixed \(W\), on a bin with \(|x|\asymp\alpha L\), failure of
\eqref{fourteen:D} confines the frame projection of \(Z_2\) to a
tube of radius \(O(v^{-A}R/\alpha)\) about the sum of the projected
first plane and the line through \(x\).  This space has dimension
at most three.  The fraction is \(O((v^{-A}/\alpha)^3)\), giving
\(O(v^{-3A})\) in the product.  In the final ball the first
fraction alone suffices.  All these restrictions involve only free
entries.  The logarithmic sum proves the bound.
\end{proof}
At shifted time $s'$ wedge $P_2=x+(s'/s_2)(z-x)$ separately with $x,z$ to obtain $|P_2|\gtrsim v^{-A}(R+K|s'-s_2|)$. Completing the square gives $\int_{\R}|P_2|^{-2}=\pi s_2/|x\wedge z|\lesssim v^A/(KR)$. Both estimates survive arbitrary displacements in $\Pi$ and further projected error below half the projected distance. A residual multiple of $s'p'$ requires a separate test, given in Appendix O.
For an extra outsider rotate the five complementary labels so its residual direction is last. This preserves the frame span and projections. At fixed free momenta and six frame components of the two selected modes and outgoing momentum, the first five components of its line depend diagonally with fixed nonzero coefficient on the five free positions of that mode. A length test at scale $v^c$ reduces five widths from $O(v)$ to $O(v^c)$. A time mesh of step $v^{c-1}$ by the speed bound costs one power back, giving exponent change $4(c-1)$ for $0\le c\le1$.

\section{The incoming angular test}\label{sec:shoot}
Use Appendix M, writing $h=v^{-2+\epsilon}$ for the hit radius.
Only the enlarged outgoing slab uses \(\sigma\).  There \(S\asymp\sigma\),
\(\dot S>0\), the binary has energy at most \(-c_bv^2\) for a fixed
\(c_b>0\), the third body's Jacobi momentum \(p\) has size \(\asymp w\),
and the triple spin is \(O(\lambda)\).  The seven exterior positions and
velocities are \(O(v)\).  We assume the uniform lower bound on the least
singular value of the seven exterior position columns in short forward
free motion from the slab, as in Sections~\ref{sec:nine} and~\ref{sec:fifteen}.
All size conditions allow fixed factors.  The measure of a set of slab
states will be estimated with weight
\begin{equation}\label{shoot:rate}
                    w^3/(\sigma v^2).
\end{equation}
Use the mixed windows of Appendix~\ref{sec:fourteen} enlarged by $(1+\log v)^{20}$, only through the source line's first mark (or throughout if unmarked). As in Appendix~\ref{sec:exterior}, use $b=B_0(1+\log H)^2/H^2$ on F for $H=\max(1,|V|)\ge H_0$, testing on the full line interval even beyond a regular endpoint. Discard sibling windows for $|V_1|\ge c_0w$ by Lemma~\ref{fourteen:sib}.

We give the separation estimate also used in Appendix~\ref{sec:across}.
For two \(F\) lines to distinct outsiders there is a fixed \(c_1>0\)
such that
\begin{equation}\label{shoot:rays}
 |A_j(t)|\le c_1,\quad 0\le u\le t\le\tau
 \quad\Longrightarrow\quad
 |A_i(u)|\ge c_1 (u+t_0)/(t+t_0).
\end{equation}
To prove this, label the collapsed triple by \(0\) and denote the eight
masses by \(M_l\).  On \(E_0=(\sqrt{M_l})_l^\perp\) use the
\emph{unsheared} position and velocity matrices \(Q,W\) with columns
weighted by \(\sqrt{M_l}\).  Put \(d_i=e_i/\sqrt{M_i}-e_0/\sqrt{M_0}\)
for the coordinate vectors \(e_i\), and \(B=Q^+W\), where \(Q^+\) is
the bounded left inverse vanishing off the range of \(Q\).
Then $B-B^T=O(1)$ by exterior spin
and the symmetric part is bounded below by the eigenvector argument of Lemma~\ref{exterior:flight}. Thus $P=(I+b_1 B)^{-1}$ is uniformly bounded for small $b_1>0$.
Consider first the unsheared rays
\((Q+a_1 W)d_i+a_1\theta_i p'\) and
\((Q+b_1 W)d_j+b_1\theta_j p'\), \(0<a_1\le b_1\).
If the estimate failed on arbitrarily short horizons, we could take
\(b_1\to0\), \(v\to\infty\), with the second length \(o(1)\) and the
first \(o(\gamma)\), where \(\gamma=a_1/b_1\).  Subtract
\(k\gamma\) times the second vector from the first, \(k=\theta_i/\theta_j\),
and apply \(P Q^+\).  This gives
\[
 \gamma d_i+(1-\gamma)P d_i=k\gamma d_j+o(\gamma).
\]
In particular \(1-\gamma\) is bounded below.  Set
\(Z=(1-\gamma)P d_i/\gamma=k d_j-d_i+o(1)\), so
\[
 Z+b_1 BZ=(1-\gamma)d_i/\gamma .
\]
Project against \((Q^+)^TZ\) and let \(I\) be an upper set
separated by a positive limiting gap.  The projected momentum bound
and \(B-B^T=O(1)\) give
\[
 \sum_{l\in I}\sqrt{M_l}(BZ)_l
   =\sum_{l\in I}\sqrt{M_l}(B^TZ)_l+O(1)\ge -C .
\]
For a lower set the sum is bounded above.  The limiting entries of
\(\sqrt{M_l}Z_l\) at \(i,j,0\) are \(-1,k,1-k\), all others zero.
For \(k<1\) sum the last equation with weights \(\sqrt{M_l}\) over
the strictly negative limiting projections.  The set contains \(i\)
and excludes \(0\), so the left side is strictly negative for large
indices and the right side nonnegative.  For \(k\ge1\) the singleton
\(j\) is an upper set with strictly positive left side and zero right
side.  Both are contradictions.

Finally take \(a_1=u+t_0,\ b_1=t+t_0\).  Passing to the sheared lines changes each
predicted length by \(O(t_0v)=O(v^{-1.0079})\).  If the earlier
length is small, \(a_1\gtrsim1/v\) by initial separation, so this
error is \(o(\gamma)\).  Reducing the constants gives
\eqref{shoot:rays}.
Fix one \(F\) edge, with line \(A=X+(t+t_0)V\), \(U=|X|\),
\(H=\max(1,|V|)\).  Bin \(U,H\) dyadically as \(v^{x_0},v^\alpha\),
using exponent zero for bounded scales and allowing fixed factors at
the endpoints \(0,1\).  Only powers use these rounded quantities.
Define
\begin{equation}\label{shoot:scales}
 \beta=\frac{8+\alpha-6x_0}{13}+.003,\qquad
 \rho=v^{-.31},\qquad \eta=v^{-\beta},\qquad e=v^{-1.95}.
\end{equation}
For the trajectory estimate we impose
\begin{equation}\label{shoot:bins}
        0\le x_0\le\alpha+.001,\qquad \alpha\le\beta+.001 .
\end{equation}
Then \(.446\le\beta\le .670\), \(\alpha\le .671\) and
\(\beta+x_0<.91\).  Indeed \(12\alpha+6x_0\le8.052\), so
\(18x_0\le8.064\) and
\(\alpha+7x_0\le8.052/12+6.5x_0\).  The bounds on \(\beta\)
follow by substituting \(0\le x_0\le\alpha+.001\) and
\(\alpha\le\beta+.001\) in \eqref{shoot:scales}.

Denote the actual nine positions by \(q\), and the selected difference
by \(x\), with \(r=|x|\) and \(\kappa\) the sum of its endpoint masses.
Let \(L(t)\) be the vector of individual reference lines.  Form
\begin{equation}\label{shoot:aux}
 Y(t)=L(t)+\int_0^t(t-u)\mathcal F(q(u))\,du ,
\end{equation}
where \(\mathcal F\) consists of the Newtonian point accelerations
on all \(F,O\) edges, putting the whole binary mass at \(g\).
The mutual \(f,g\) force is omitted.  In particular the integrand
uses the actual positions even when \(Y\) differs from them.
\begin{lemma}\label{shoot:diameter}
Assume \eqref{shoot:bins}.  Fix a sufficiently small \(c>0\) with
\(4c\) below the uniform lower bound on \(U\).  Consider states with
a regular future time \(a\le\tau\) satisfying the following conditions.
\begin{itemize}
\item \(a\asymp U/H,\ r(a)=\rho,\ |\dot x(a)|\lesssim H+\rho^{-1/2}\)
and \(|x(a)\wedge\dot x(a)|\le\eta\).
\item Throughout \([0,a]\), \(r\lesssim U\).  From the first attainment
of \(c\) to \(a\) one has
\(-\dot r\ge .98\sqrt{2\kappa/r}\).
\item Every other \(F,O\) distance \(\ell\) is bounded below by
a fixed positive constant when \(r\le c\) and satisfies
\begin{equation}\label{shoot:integrals}
 \int_0^a\ell^{-2}\,dt\lesssim\tau,\qquad
 \int_0^a t\ell^{-3}\,dt\lesssim\tau^2,\qquad
 \int_0^a\ell^{-3}\,dt\lesssim v .
\end{equation}
\item \(|q-Y|\le e\) through \(a\) and
\(|\dot q(a)-\dot Y(a)|\le v^{-.85}\).
\end{itemize}
Take the constants independent of small \(\tau\) and large \(v\).
At fixed sheared exterior data, \(t_0\), and component of \(p'\)
parallel to \(X\), the possible \(p'\) have diameter \(O(\eta/U)\)
for sufficiently small \(\tau\) and sufficiently large \(v\).
\end{lemma}
\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.

For two paths on the slice put $\Delta=|p'-\widehat p'|+v^{-.94}$. The selected auxiliary difference $b_1$ in $Y$ has initial wedge differing by $|\theta|U|p'-\widehat p'|$ since the axial component is fixed. Terminal wedges are $O(\eta)$ by $e(H+\rho^{-1/2})+(\rho+e)v^{-.85}=o(\eta)$. Self torque costs $O_c(e(1+\rho^{-1/2}))$ by inward speed.

Until the first terminal time or radius ratio $1.01$, let $M$ be the maximum discrepancy in individual auxiliary positions and in $b_1$, and $B_1$ a large multiple of the other inverse cubes on both paths.
On this interval
\begin{equation}\label{shoot:volterra}
 M(t)\le C(t+t_0)\Delta+
 \int_0^t(t-u)\left(B_1(u)+
 \frac{2\kappa}{\min(r(u),\widehat r(u))^3}\right)M(u)\,du .
\end{equation}
Indeed the radial and angular parts of the difference of two inverse-square fields give Lipschitz bound twice the smaller radius to power $-3$ (use the derivative for radii and the product of inverse squares for angles). Thus the selected coefficient is at most $2\kappa$, and actual position errors cost $O_c(te(v+\rho^{-3/2}))$ by inward speed and \eqref{shoot:integrals}.

Divide by $t+t_0$. Use kernel factor $\le u+t_0$ on $B_1$ at cost $O(\tau^2+t_0v)$ and $\le t-u$ on the selected term, costing $O_c(\tau^2)$ before entry. Afterwards $t-u\le2r(u)^{3/2}/(3\cdot.98\sqrt{2\kappa})$ by inward speed. Thus the integrated coefficient is bounded there by $2(1.01)^3\log(c/r(t))/(3(.98)^2)\le.72\log(c/r(t))$. Gronwall gives $M\lesssim_c(t+t_0)\Delta\max(1,r^{-.72})$.

The remaining torque differences cost $O_c(U(\tau+\tau^2+t_0v+v^{-.01})\Delta)$ by integrating lever errors against inverse squares and $U(M+e)$ against $B_1$. Use \eqref{shoot:integrals} until either radius reaches $c/2$, then bounded forces and integrability of $r^{-.72}$. At a ratio stop of scale $R$, $R\lesssim M+e$. If $R\ge c/3$ then $\Delta\gtrsim_c1/\tau$, so tails cost $O(U\tau)=O_c(U\tau^2\Delta)$. Otherwise $R^{1.72}\lesssim_c\tau\Delta$ and tails cost $O(R^{5/2})=O_c(\tau\Delta)$. A terminal stop instead leaves $O(\rho^{5/2})=o(\eta)$. Absorb for small $\tau$ then large $v$, using $v^{-.94}=o(\eta/U)$.
\end{proof}
Discard these trajectories by the single-edge count of Appendix~\ref{sec:fourteen} with transverse slice radius $O(\eta/U)$ instead of $v^{.002}\eta/U$, giving exponent at most $-.037987$. Project over all inner data before allowing full $y_\perp$ width. The projection is measurable as an analytic projection of Borel conditions on regular segments with times adjoined. The free cutoff of Appendix~\ref{sec:fourteen} on all bins gives length $\gtrsim v^{-1.70}$ and impulse $O(v^{.70})$ by projection. A mark at $m$ implies $U\asymp mH$, $v^{-\beta+.002}<|X\wedge V|\le B(H)/H$, hence \eqref{shoot:bins}.

\begin{proposition}\label{shoot:departure}
Outside sets of weighted volume \(O(v^{-\delta})\) for some
\(\delta>0\), a slab state with no mixed window has the following
property along an orbit from the localized data.  Up to time \(\tau\)
or the regular endpoint, the binary energy changes by \(o(v^2)\) and
all other physical distances divided by \(h\) tend uniformly to
infinity.  A premature endpoint can only be a bounded binary collision.
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

Use K's choices with small $c$ below the forest and ray constants, $b\ll c$, $H_0^2\gg\kappa/c$. Repeat the pre-mark comparison with $\xi=.0001$. The line error $\lambda/w+w^{-2}\log v$ and quadrupole impulse $Q_0=v^{-4}/(\sigma^3w)$ are $o(v^{-1.95})$. The mutual monopole difference has impulse kernel
\begin{equation}\label{shoot:kernel}
 C\int_u^\infty\frac{t-u}{(\sigma+wt)^3}\,dt
              =\frac{C}{2w^2(\sigma+wu)} .
\end{equation}
so its own term is absorbed, also with final displacement weight. The F and mutual impulses are $O(v^{.70}+1/(\sigma w))=o(w)$ and tidal work exponents at most $1.40,.0161$. Distinct sources contribute $O(v^{-\xi}R)$ per bin, self and slow siblings as in K.

After a first mark put $D_*=b+H(t-m)$. Other incident lengths are $\gtrsim v^\xi D_*/B(H)$, sibling $\gtrsim(t+t_0)w$ by $H=o(w)$. Another mark would require $v^\xi\lesssim\min(H^2b',HKb)$ by the two meshes, impossible. Through $m$, other small F lengths $l$ occur at shifted times comparable to $s_j=|X_j|/K\gtrsim1/K$, so $l\gtrsim s_j/(m+t_0)$ by \eqref{shoot:rays}. Thus inverse powers $i=2,3,4$ integrate to $O(\tau+((m+t_0)/s_j)^{i-1}/K)$ by residence. Weighting small lengths by $s_j$ in the cube gives \eqref{shoot:integrals}. The fourth costs $O(\tau+\tau^3 K^2)$. These bounds extend inside $r\le c$ after $m$ since two short edges exhaust the forest allowance.

Every crossing of $c$ through $m$ is inward. Indeed the decreasing line has length in $[c/2,2c]$, transverse speed $\le2Hb/c$, own impulse $O_c(\tau)$ so far. Thus position error is $O_c(\tau^2)+o(1)$ and velocity error a small fraction of $H$ by the Kepler tail at $t\asymp U/H$. At $m$ endpoint errors are $O(b),O(H)$ using self impulse $O(1/(Hb))$.
Use the relative energy and angular norm in velocity units
\[
 E=\tfrac12|\dot x|^2-\kappa/r,\qquad J=|x\wedge\dot x|.
\]
At entry \(.4H^2\le E\le .6H^2\) by the velocity estimate and the
choice of \(H_0\).  Up to exit from \(c\) impose provisionally
\begin{equation}\label{shoot:floor}
 .2H^2\le E\le H^2,\qquad r\ge r_*=c_*v^{-2\beta-.004}
\end{equation}
for fixed small $c_*>0$.
The latter floor holds before $m$ by $r\gtrsim b$. Perturbation $G_1$ is $O(1+v^{-4}r^{-4})$, so $(x\cdot\dot x)'=2E+\kappa/r+x\cdot G_1\gtrsim H^2+1/r$. On at most two monotone parts each shell $l$ costs time $O(l/(H+l^{-1/2}))$ by bounding the radial product. Work sums to $O(c+v^{-4}r_*^{-3})$, improving energy since $6\beta+.012-4-2\alpha<-.25$.

A first passage to $\rho$ has $a\asymp U/H$ by entry and residence, $r\lesssim U$ through $a$. If $J(a)\le\eta$, backward torque to $l\le c$ costs $O(l^{5/2}+v^{-4}\rho^{-3/2})$ by shells. Thus $J/\sqrt l$ is small and $\dot r^2=2E+2\kappa/r-J^2/r^2$ gives the required inward speed. In \eqref{shoot:aux} quadrupole impulses cost $O(Q_0+v^{-4}\rho^{-4}+v^{-4}(1+\tau^3v^2))=o(e)$. Use \eqref{shoot:kernel} on F forces, bounded through $c'/v$ for small $c'$, of bounded impulse afterwards before entry, then of impulse $O(\rho^{-1/2})$ from time $\gtrsim1/H$. This costs $O((\log v+v+H\rho^{-1/2})/w^3)=o(e)$. With Kepler tail $O(H/w^2)$ this verifies both auxiliary errors. The diameter exclusion therefore gives $J(a)>\eta$ even if $a<m$.

Subsequent torque below $\rho$ costs $O(\rho^{5/2}+v^{-4}r_*^{-3/2})=o(\eta)$. Thus $J\ge\eta/2$ whereas $J^2\lesssim H^2r_*^2+r_*=o(\eta^2)$ at the floor. Tidal work adds $O(v^{-1}r_*^{-3/2})=o(v^2)$. After $m$, $r\lesssim D_*$ by the speed bound whenever $r\ge b$, hence at exit $D_*\asymp c$ by residence. For $r\ge c$ perturbation times $D_*^2$ costs $O(B(H)^2v^{-2\xi}+(H/w)^2+v^{-4}(1+H)^2)=o(1)$. Work is $o(1/c)$ by integrating $HD_*^{-2}$, preserving positive energy and increasing radial product. Center cancellation gives $O(D_*)$ endpoint errors absorbable on other lines. Use \eqref{incident:stopped} with extra mutual tail $O((t-m)/(mw^2))=o(D_*)$. Both displacements are $o((t+t_0)w)$ for the departing components. This closes projection, binding and distance comparisons. At fixed $v$ the exterior accelerations and derivative of squared binary distance stay bounded, so only a binary collision can prevent continuation.
\end{proof}

\section{Passage through a mixed window in dimension fourteen}\label{sec:across}
Use the slab $\sigma\le S\le2\sigma$, lines and free angular cutoff of Appendix~\ref{sec:shoot}. In a mixed window keep the second time $t$ and minimize the first length through $t$, stopping at its mark if earlier. This preserves the test up to constants. Indeed $H$ does not increase and the time change is $O(\min(r_{\rm old}/H_{\rm old},t+t_0))$ by speed or bounded horizon. Thus $D/r$ cannot decrease by more than a constant factor since $\min(1/H,(t+t_0)/r)$ increases. Denote the grid scales $T,S$ of Appendix~\ref{sec:fourteen} here by $\mathcal T,\mathcal S$.
Write $a,k,\phi,\psi,\delta,p,q$ for the exponents to base $v$ of
$H,K,\mathcal T,\mathcal S,D,r,R$, respectively, and put
\[
  x=a+\phi,\qquad L=\mathcal S K,\qquad
  j=\log_v\frac{D}{HrR}=\delta-a-p-q,\qquad \nu=1-k .
\]
Use limiting exponents as in Appendix~\ref{sec:fourteen}, with $\gg$ indicating separation by a power.
\[
\begin{gathered}
 0\le a,k\le1,\quad \delta\le\psi\le0,\quad
 0\le x\le a,\\ k+\psi\ge0,\quad -2a\le p\le x,\quad j\ge-.0001 .
\end{gathered}
\]
Indeed $\mathcal T H,\mathcal S K\gtrsim1$ by initial separation, and
$|X_1|\lesssim\mathcal T H$, with comparability if $r$ is sufficiently small. In
that case $u|V_1|\gtrsim1$, so $H=|V_1|$ and $|X_1|\asymp uH$.

We use the two bounds of Appendix~\ref{sec:fourteen} with slack in the constant
term. In its local exponent notation $h,f,g,d,b$ correspond here to
$a,\phi,\psi,\delta,\nu$, and its $a$ is our $x$. For a fixed choice of scales the
exponent of the weighted volume is at most
\begin{equation}\label{across:count}
\begin{aligned}
 E_{\mathrm F}&=2.001-5a-7\nu+6\delta+8(\delta-\psi)+\phi-13j,\\
 E_{\mathrm O}&=1.001+a-6\nu+6\delta+8(\delta-\psi)+6\psi-4q\\
 &\hspace{18mm}{}-2(q-x)_+-6(x-q)_+-13j .
\end{aligned}
\end{equation}
Write $E$ for the applicable bound, with $q\ge0$ for O. Discard bins with $E<-.001$. In the remaining bins
\begin{equation}\label{across:length}
   x<\psi+k,\qquad q<\delta+k .
\end{equation}
These follow from the arithmetic below with all losses zero. In particular
$\mathcal T H=o(L)$ and $R/K=o(D)$, so $|X_2|\asymp L$ by the second line equation.
The third collapsed edge of the triangle also has initial length comparable to $L$.
Use the shifted grid times $s_i$ and $Z_i=X_i+s_iV_i$ of
Appendix~\ref{sec:fourteen}, with $s_2\asymp\mathcal S$ and $|Z_1|\lesssim r$,
$|Z_2|\lesssim R$. Let $\mathcal F$ be the six-dimensional span of the five
preceding position modes and the last position $W=b_1X_1+b_2X_2$ in that angular
integral, where $b_2\ne0$. Let $P$ be orthogonal projection onto
$\mathcal F\cap\{X_1,V_1\}^{\perp}$ in $\R^{14}$.

\begin{lemma}\label{across:joint}
Outside a set of weighted volume decreasing by a power, there are nonnegative
$A,B,\Gamma,M$ such that
\begin{equation}\label{across:loss}
  3A+5B+4\Gamma+5M\le E+.03 .
\end{equation}
They have the following properties.
\begin{enumerate}
\item $|PX_2\wedge PZ_2|\gtrsim v^{-A}LR$.
\item Every line involving an outsider outside the selected triangle has length
$\gtrsim v^{1-\Gamma}$ throughout the horizon.
\item Resolve $C$ into $f,g$ in the triangle, omitting the mutual edge and the
first edge. Write each remaining line as a signed combination of the two chosen
lines plus $\theta(\rho+t_0)p'$. If $\theta\ne0$, its data $X,V$ satisfy $|X\wedge
V|\gtrsim |X|w v^{-B}$.
\item If the first edge has type $\mathrm F$ and $|V_1|\ge H/2$, then $|X_1\wedge
V_1|\gtrsim H^{-1}v^{-M}$.
\end{enumerate}
\end{lemma}

\begin{proof}This lemma is proved by hand and is not machine-checked in this paper.
The two collapsed differences form a basis on the triangle. A lift of the first
difference with no correction is the first edge itself, up to sign. Thus when
$\theta=0$ in part 3 the projection is $\pm PA_2$. For instance, when the chosen
$\mathrm F$ edges use opposite members of $\{f,g\}$, the third $\mathrm O$ edge
requires a correction. All the nonzero coefficients here are bounded away from zero
for the fixed masses. The initial lengths in part 3 are bounded below, and are
$\gtrsim\mathcal T H$ when $r$ is small, by \eqref{across:length}.

We give the order of the restrictions, since their costs must multiply. In the
angular coordinates of Section~\ref{sec:fourteen} fix the frame and perform the
normal restrictions of \eqref{across:count}. Here normal means perpendicular to the frame, independently of the earlier projection $P$. The six frame components of
each of $V_1,Z_1,Z_2$ are still available. At fixed frame components of $V_1$, choose five
orthonormal directions in $\mathcal F$ perpendicular to
$\operatorname{proj}_{\mathcal F} V_1$, taking any five if this projection
vanishes. They are perpendicular to $V_1$ in $\R^{14}$. Failure of part 4 gives
\[
 \operatorname{dist}(Z_1,\R V_1)
   =\frac{|X_1\wedge V_1|}{|V_1|}
   \lesssim H^{-2}v^{-M}.
\]
Thus the five scalar components of $Z_1$ have intervals of this width instead of
$O(r)$, saving $5M$ by $r\gtrsim H^{-2}$. This argument uses the full bivector and
requires no lower bound on a projected speed.

The image of the first plane in the frame is now fixed. For part 1 use the
whole-line estimate of Section~\ref{sec:fourteen}. More explicitly, if
$|PX_2|/L\asymp\alpha$, at least three orthogonal components among the first five
coordinates of $W$ are restricted to width $O(\alpha L)$ relative to $O(L)$, since
the projection of the first plane there has dimension at most two. The sixth
coordinate retains its separate height bound. At fixed $W$, failure of part 1
confines $Z_2$ in the frame to distance $O(Rv^{-A}/\alpha)$ from a space of
dimension at most three. The two fractions multiply to $O(v^{-3A})$. One last bin
$\alpha\lesssim v^{-A}$ needs only the first restriction.

Next fix the frame components of $X_1,X_2,V_1,V_2$, now determined. For any
corrected edge the frame components of $X$ are fixed, and those of $V$ are a known
vector plus $\theta\operatorname{proj}_{\mathcal F}p'$. Choose five orthonormal
directions in $\mathcal F$ perpendicular to $\operatorname{proj}_{\mathcal F}X$,
again arbitrary if this projection is zero. Since $|X|\gtrsim1$, failure gives
\[
     \operatorname{dist}(V,\R X)=|X\wedge V|/|X|\lesssim wv^{-B}.
\]
Each of the five directions is perpendicular to the full $X$. This restricts five
components of the actual $p'$ to intervals of length $O(wv^{-B})$ in their common
envelope of radius $O(w)$, saving $5B$. Neither choice of directions depends on the
normal variables to be solved by angular elimination.

Finally apply the extra outsider estimate of Section~\ref{sec:fourteen}. With the
corresponding label direction last among the five preceding modes, five free
position entries have widths $O(v^{1-\Gamma})$ instead of $O(v)$ at a fixed grid
time, and the time grid costs $O(v^\Gamma)$. The six actual momentum components
just used may be held fixed before this integration. The flat triangular measure of
Section~\ref{sec:tools} is uniform in the angular translate and the five tested
velocity coordinates are free. This gives the further saving $4\Gamma$.

For each restriction use one witness to the largest loss, taking a finite union
over edges. Losses beyond $2$ separately give a power saving, since $E\le2.003$ and
the extra outsider loss need only be tested up to $1$. Round losses upwards in
steps of $.0001$, using one initial step for fixed constants if necessary. Testing
at the preceding steps costs at most $2(3+5+4+5)\cdot .0001$ in the exponent. Thus
failure of \eqref{across:loss} has negative exponent even after the logarithmic
sums.
\end{proof}
\paragraph{Powers for the comparison.}
\[
\begin{gathered}
 \ell=-\delta+j+.0001,\qquad e_1=-a-p=q+\ell-.0001,\\
 m=\max(x,e_1,0),\qquad
 \mathcal B=3A+5B+4\Gamma+5M .
\end{gathered}
\]
Then $\ell\ge-\psi\ge0$. In the $\mathrm F$ case $e_1\le a$ and
\begin{equation}\label{across:budgetF}
 5a+6\ell+6\nu+\mathcal B\le2.033 .
\end{equation}
Indeed $6\delta+8(\delta-\psi)\le6\delta$, $\phi\le0$ and $13\cdot
.0001+.031<.033$. In the $\mathrm O$ case the corresponding bound is
\begin{equation}\label{across:budgetO}
 4\max(x,q)+12\ell+6\nu+\mathcal B\le1.033+a .
\end{equation}
Here $6\delta+8(\delta-\psi)+6\psi\le12\delta$, and the two positive-part penalties
together with $4q$ dominate $4\max(x,q)$. Since $m\le\max(x,q)+\ell$ in this case,
both bounds imply
\begin{equation}\label{across:simple}
  m<.509,\qquad m+\ell+\nu+A+B+\Gamma+M<.678 .
\end{equation}
Indeed $5m\le 2.033$ for $\mathrm F$, and $4m\le2.033$ for $\mathrm O$. For the
second inequality use $3(m+\ell)+6\nu+\mathcal B\le2.033$. These deductions apply
with zero losses as soon as $E\ge-.001$. In particular $x-\psi+\nu\le m+\ell+\nu$
and $q-\delta+\nu\le m+\nu+.0001$, proving \eqref{across:length}.
For use in the force estimates write
\[
 y_0=A-q,\quad i_0=y_0-k,\quad z_0=2A-2k-q,\quad
 b_0=B-.9999,\quad g_0=2\Gamma-2 .
\]
We have
\begin{equation}\label{across:common}
 y_0<1,\quad i_0<0,\quad z_0<0,\quad
 B,\Gamma<.9,\qquad y_0+\max(b_0,g_0,-1.2996)<0 .
\end{equation}
Indeed $A+(-q)_++\max(\nu,B,\Gamma)<.814$ since $(-q)_+\le2a+\ell$ for F (multiply its budget by $2/5$), and $q\ge0$ for O.

Take $c$ small as in Appendix~\ref{sec:shoot}. The first line is smooth if it stays at distance $\ge c$. Otherwise let $n$ minimize its length on the full horizon. Its length is comparable to $|A_1(n)|+H|\rho-n|$ by the one-sided derivative, $H=|V_1|$ large. Call it weak if $n\le t$ without mark through $t$, so $u=n\asymp\mathcal T$, $H^2r\ge B(H)$ with the mark function of Appendix~\ref{sec:exterior}. Otherwise call it strong. A mark through $t$ gives $p=-2a$. In the remaining strong case $u=t<n$, $R/K=o(D)$, hence $R\lesssim v^{.0001}H^{-2}$ up to logs. If $a>.005$, the second edge is F and $R=o(1)$. Apply \eqref{shoot:rays} at equal times then in reverse order with later time $n$. Thus $r\gtrsim1$, $R\gtrsim\mathcal S$, giving $a=\delta-p-q-j\le.0001$, impossible.

For the weak case put
\[
 d_0=\max\{b_0-x,g_0,e_1-1.9996\}.
\]
The needed bounds are
\begin{equation}\label{across:weakpowers}
\begin{aligned}
 &e_1<.7,\quad -p<1.7,\quad -a-2p<3,\quad
 e_1+\Gamma<1,\quad e_1+b_0<0,\\
 &\phi+\max(i_0,d_0)<p,\qquad
 y_0-a-2p<1.95,\quad y_0-a-3p<4,\\
 &\phi-a-2p+\max(z_0,y_0+d_0)<0 .
\end{aligned}
\end{equation}
Use $-p=a+e_1$, $y_0=A-e_1+\ell-.0001$ and \eqref{across:simple}. For the two maxima involving $d_0$ the three terms after moving everything left are bounded respectively by
\[
\begin{array}{ll}
m+B-.9999 & A+m+\ell+B-.9999\\
2m+2\Gamma-2 & A+2m+\ell+2\Gamma-2\\
3m-1.9996 & A+3m+\ell-1.9996 .
\end{array}
\]
The $i_0,z_0$ terms are at most $m+A+\nu+\ell-1,2(m+A+\nu)+\ell-2$.
For the strong case put $d_1=\max\{b_0,g_0,-.99\}$. We claim
\begin{equation}\label{across:strongpowers}
\begin{aligned}
 &a+M<.42,\qquad a+\Gamma<1,\qquad a+b_0<0,\\
 &2a+M+\max(i_0,d_1)<0,\qquad
 3a+M+\max(z_0,y_0+d_1)<0 .
\end{aligned}
\end{equation}
Write $U_0=A+B+\Gamma+M+\nu+\ell<.678$. If $a\le.005$, $M\le2.033/5$, $(-q)_+\le.01+\ell$, so the second row follows from $.025+U_0-.99<0$ and $.025+2U_0-2<0$. Otherwise $p=-2a$, $q=a-\ell+.0001$. The O budget strengthens to $3a+8\ell+6\nu+\mathcal B\le1.033$. Thus for either budget $a+M<.407$, $2a+U_0<.814$. Substitute $-q\le\ell-a$.

\paragraph{Force estimates.}
Set
\[
 F(\rho)=|PA_2(\rho)|,\quad I=\frac{v^A}{KR},\quad
 Y=\frac{v^A}{R},\quad Z=\frac{v^{2A}}{K^2R}.
\]
Divide the area bound of Lemma~\ref{across:joint} by $s_2\asymp\mathcal S$ and use $|PZ_2|\lesssim R$. Thus $W_2=|PV_2|\gtrsim Kv^{-A}$ and $W_2 F\gtrsim KRv^{-A}$. Hence
\begin{equation}\label{across:double}
\begin{gathered}
 F^{-1}\lesssim Y,\qquad \int_{\R} F^{-2}\lesssim I,\\
 E_F(\rho):=\int_0^\rho(\rho-u)F(u)^{-2}\,du
 \lesssim (1+\log v)ZF(\rho).
\end{gathered}
\end{equation}
using $W_2(\rho-u)\le F(\rho)+F(u)$ and $\int_0^\rho F^{-1}\lesssim(1+\log v)/W_2$.
For each corrected line of part 3 of the lemma, write $U=|X|$. Wedging its position
with $X$ and with $V$ separately gives
\begin{equation}\label{across:corrected}
 |X+(\rho+t_0)V|\gtrsim v^{-B}
       \big(v^{-.0001}U+(\rho+t_0)w\big),\qquad
 \int_{\R}|X+(\rho+t_0)V|^{-2}\,d\rho\lesssim\frac{v^B}{Uw}.
\end{equation}
Bootstrap half to twice the binding, outgoing projection $\gtrsim\sigma+\rho w$, and half the predicted lengths on extra and corrected lines, $F/2$ on uncorrected lines other than the first. Write $y$ for the actual first difference and $I_1=\int_0^\rho|y|^{-2}$, of order at most $v^{.7}$ as shown below. The mutual acceleration is $-\kappa y/|y|^3$, $\kappa$ the sum of endpoint masses, up to $O(v^{-4}|y|^{-4})$ by dipole cancellation when $g$ is involved. Apart from this interaction and $f,g$, total impulse is bounded by
\begin{equation}\label{across:impulses}
 C_2\big(I+v^{g_0}+v^{b_0}\big)=o(1).
\end{equation}
The last term gains $(\mathcal T H)^{-1}$ for small $r$. Double integrals replace $I$ by $E_F$, multiplying other terms by $\rho$. After subtracting the lines and external double integrals the $f,g$ position errors are
\begin{equation}\label{across:mutual}
 O(v^{-1.95})+O\big(\rho v^{-1.9996}I_1(\rho)\big).
\end{equation}
Indeed through $\rho_*=c_0/v$ all external distances stay separated by speeds $O(v)$ until first halving. Use \eqref{shoot:kernel} as in Appendix~\ref{sec:shoot}, costing $O(w^{-3}\log v)$ before $\rho_*$ and $O(v^{-1.9997})$ per later impulse. At $\rho_*$ velocity errors and subsequent mutual impulse are $O(v^{-.99})$ by the Kepler tail and projection. The first interaction cancels at its mass center. Thus for the uncorrected lines it remains to show
\begin{equation}\label{across:goal}
                         |Py(\rho)|=o(F(\rho)).
\end{equation}
since the remaining double integrals are $o(F)$ by \eqref{across:common}.

For smooth or weak lines require half the free first distance. In the smooth case the full error is $O_c(\rho^2)+o(1)$ and the projected central term has bounded coefficient on $Py$. Absorb in supremum norm on $[0,\rho]$ against the nondecreasing double integral bounds and $O_c(v^{-4})$ quadrupole before dividing by $F(\rho)$.

For weak lines put $l(u)=r+H|u-n|$, $D_0=v^{g_0}+v^{b_0}/(\mathcal T H)+v^{-1.9996}/(Hr)$. Then $I_1\lesssim1/(Hr)$ and $v^{-1.95}+\mathcal T(D_0+I)=o(r)$ by \eqref{across:weakpowers}. This gives $o(l(\rho))$ with $\rho$ replacing $\mathcal T$. Self displacement costs $O((1+\log H)/H^2+(\rho-n)_+/(Hr))$ by integration, small compared to $l$ by $B_0$.
For the transverse comparison put $m_y=|Py|$ and define
\[
\begin{aligned}
 D_y(\rho)&=v^{-1.95}+\rho D_0+E_F(\rho)
              +v^{-4}\int_0^\rho(\rho-u)l(u)^{-4}\,du,\\
 (\mathcal K b)(\rho)&=\int_0^\rho(\rho-u)l(u)^{-3}b(u)\,du .
\end{aligned}
\]
The projected equation gives $m_y\lesssim D_y+\mathcal K m_y$. We claim that
\begin{equation}\label{across:iteration}
                     m_y\lesssim D_y+\mathcal K D_y .
\end{equation}
Indeed on the left of $n$ the supremum norm of $\mathcal K$ is $O(1/(H^2r))$ by replacing $\rho-u$ by $n-u$. Absorb against increasing $D_y$. To the right the left contribution is thus bounded by a constant times $D_y(n)/(H^2r)+(\rho-n)\int_0^n l^{-3}D_y$. On this side $\mathcal K_+^2\lesssim(H^2r)^{-1}\mathcal K_+$ on positive functions since $(\rho-u)(u-b)/(\rho-b)\le u-n$ for $n\le b<u<\rho$. The same small factor applies on $\rho-n$, proving the claim by geometric iteration.

A constant in \eqref{across:iteration} costs a factor $O(1+1/(Hr^2))$. A convex
summand $b$ vanishing at zero costs only $O(1+\mathcal T/(Hr^2))$, since $b(u)\le u
b(\rho)/\rho$ and
$\int_0^\tau u l(u)^{-3}\,du\lesssim n/(Hr^2)+1/(H^2r)\lesssim\mathcal T/(Hr^2)$.
For the quadrupole use the sharper majorant
\[
 C_5 v^{-4}\left(\frac1{H^2r^2}+\frac{(\rho-n)_+}{Hr^3}\right).
\]
The positive part gains $O(1/(H^2r))$ under $\mathcal K$, and the amplified
constant is $O(v^{-4}/(Hr^3))$ since $r/H+1/(H^2r)$ is bounded. Thus, apart from
logarithms, $m_y/F$ is bounded by a constant times
\[
 Y\left[\left(1+\frac1{Hr^2}\right)v^{-1.95}+\frac{v^{-4}}{Hr^3}\right]
 +\left(1+\frac{\mathcal T}{Hr^2}\right)(Y D_0+Z).
\]
This bound decreases by a power in view of \eqref{across:common} and
\eqref{across:weakpowers}, using $e_1<.7$ also for the unamplified last term of
$D_0$. This proves \eqref{across:goal} on both sides of the minimum.

For a strong line set $J_*=H^{-1}v^{-M}$, $R_*=v^{-.84}$. From $\rho_*$ use the energy bounds and residence argument of Appendix~\ref{sec:shoot} with this floor, writing $y''=-\kappa y/|y|^3+G_1$. Initially energy lies between $.4H^2$ and $.6H^2$. Above $c/2$ work is $o(H)$ by the impulse bounds. Only one visit can reach $c/2$, since crossing the outer half annulus on exit takes $\gtrsim c/H$, giving outward speed $\gtrsim H$ by radial product growth, with subsequent loss at most $O(\tau/c^2)+o(1)$ until reentry. Thus work inside costs $O(c+v^{-4}R_*^{-3})$, improving energy. Inverse powers $i=2,3,4$ integrate to $O(1+R_*^{3/2-i})$. With $J=y\wedge y'$, $J_0=X_1\wedge V_1$ and $|y|=O(H)$ by exterior speed, torque gives
$|J-J_0|\lesssim H(v^{-.99}+I+v^{g_0}+v^{b_0}+v^{-4}R_*^{-3})=o(J_*)$.
Thus $|y|\gtrsim\min(J_*/H,J_*^2)\gg R_*$ by energy and \eqref{across:strongpowers}.
The estimate on $J-J_0$ alone would lose the time weight in \eqref{across:double}.
Instead wedge the torque identity with $y(\rho)$. Since $J_0$ is simple, the range
of $P$ is perpendicular to its plane, and $J(\rho)\wedge y(\rho)=0$, we get
\begin{equation}\label{across:torque}
\begin{aligned}
 |J_0|\,|Py(\rho)|&\le |J_0\wedge y(\rho)|\\
 &\le |J_0-J(\rho_*)|\,|y(\rho)|
 +\int_{\rho_*}^{\rho}|y(u)\wedge y(\rho)|\,|G_1(u)|\,du .
\end{aligned}
\end{equation}
We claim $|y(u)\wedge y(\rho)|\lesssim H^2(\rho-u)$. Write $m_1,m_2$ for the
smaller and larger endpoint radii. If the intervening radius stays above $m_1/2$,
integrate the speed and multiply by $m_1$, using $m_1(H+m_1^{-1/2})\lesssim H^2$.
Otherwise the trajectory traverses $[m_2/2,m_2]$ in radius, so $\rho-u\gtrsim
m_2/(H+m_2^{-1/2})$. As $m_2\lesssim H$, even $m_2^2\lesssim H^2(\rho-u)$.

Apply \eqref{across:double} to the forces bounded by $O(F^{-2})$ in
\eqref{across:torque} and the impulse bounds to the others. For the quadrupole it
suffices to use $v^{-4}R_*^{-7/2}=v^{-1.06}$. We obtain
\[
 \frac{|Py(\rho)|}{F(\rho)}
 \lesssim H^3v^M\left[(1+\log v)Z+
     Y\big(v^{-.99}+v^{g_0}+v^{b_0}+v^{-1.06}\big)\right]=o(1)
\]
by \eqref{across:strongpowers}. Before $\rho_*$ use the early position estimate and
$Yv^{-1.95}=o(1)$. This completes \eqref{across:goal}.
\begin{proposition}\label{across:result}
There are measurable exceptional sets of slab states of weighted volume
$O(v^{-\eta})$ for some $\eta>0$, summed over labels and shells. From every other
such state on an orbit of the localized data, up to a fixed time $\tau>0$ or the
regular endpoint, the binary energy changes by $o(v^2)$ and all other physical
distances divided by $h$ tend uniformly to infinity. A premature endpoint can only
be a bounded binary collision.
\end{proposition}
\begin{proof}This proposition is proved by hand and is not machine-checked in this paper.

In the smooth, weak and strong cases respectively put
\[
                     Q=1,\qquad 1+1/(Hr),\qquad H .
\]
Every point differs from its line by $O_c(\rho Q+v^{-1.95})$. For the first two
cases this follows from \eqref{across:mutual}, \eqref{across:impulses} and the
bounds on $I_1$. In the strong case the internal forces of the first pair cancel in
the equation for its center, and the relative displacement after $\rho_*$ is
$O(\rho H)$ outside the ball until first entry. Entry takes time $\gtrsim1/H$ from
the initial separation. While inside, displacement from the entry point is bounded
by $2c$, and after any exit use the last exit and the exterior speed bound. This
proves the assertion also for each of the two endpoints.

By \eqref{across:common}, \eqref{across:weakpowers} and \eqref{across:strongpowers},
\[
                     Q=o(v^{1-\Gamma}),\qquad Q=o(v^{.9999-B}).
\]
These bounds improve the extra outsider and corrected-line comparisons, using both
terms of \eqref{across:corrected}. They also improve the outgoing projection, since
the relative line has projection $\gtrsim\sigma+\rho w$ on the initial direction
and $v^{-1.95}=o(\sigma)$. For the zero-correction lines use \eqref{across:goal}.

The tidal work on the binary is bounded by a constant times $v^{-1}$ times the
summed inverse-cube integrals, by Section~\ref{sec:incident}. For the first edge
these integrals are respectively $O_c(1)$, $O(1/(Hr^2))$ and $O(1+R_*^{-3/2})$. All
are $o(v^3)$ by \eqref{across:weakpowers} and $3(.84)/2<3$. The edges in
\eqref{across:impulses} have inverse lengths $O(v)$ and impulse $o(1)$, while the
mutual integral is $O(1/(\sigma^2w))=O(v^{1.0161})$. The work is therefore
$o(v^2)$, improving the binding assumption.

All improvements hold up to any first failure. Continuity gives the comparisons
throughout the regular interval, with all distances except the binary much larger
than $h$. A premature endpoint for fixed $v$ can only be a bounded binary
collision. Indeed the other distances are bounded below, so the accelerations of
the seven outsiders, $f$ and $g$ are bounded. The binary energy stays bounded for
fixed $v$. At separation $r_{\rm bin}$ its relative speed is $O_v(1+r_{\rm
bin}^{-1/2})$, so $r_{\rm bin}^{3/2}$ is Lipschitz. A positive limiting separation
would allow continuation. The collision nullity assertion applies. This proves the
assertion for the selected mixed window.

The excluded sets concern the present slab state. In particular all grid tests may
be taken measurable, using the finitely many choices of edges, dyadic bins and
rounded losses. Tests involving a free minimum on a compact interval are measurable
by continuity, and first marks are first hitting times of closed sets for the free
lines. We may use measurable covers from Section~\ref{sec:shoot} for its
exclusions. The union has weighted volume $O(v^{-\eta})$ for some $\eta>0$,
since all power savings are strict and there are only logarithmically many speed
shells. On the complement, if there is no mixed window, the proposition is
precisely the departure conclusion of Section~\ref{sec:shoot}.
\end{proof}
\noindent\textbf{Conclusion of the estimates for Appendix~\ref{sec:nine}.} Occupation sums over $V=2^jv$ since all savings are by powers. At ordinary exits $v^{-1}/(s^2w)=O(v^{1.9997})$, $\sigma v=v^{-.008}$ and $\sigma^3/w=O(v^{-4.0239})$. Thus the enlargement changes neither core nor hit radius and gives precisely the charge $w^2/v^2$ up to constants, of constant order at excess speed with $v$ replaced by $V$.

\end{appendices}


\begin{thebibliography}{99}
\bibitem{A} V. R. Alagappan. Fourteen mathematical results: statements and SHA-256 commitments (December 2026). \href{https://doi.org/10.5281/zenodo.25656476}{Zenodo}, 2026.
\bibitem{AD} A. Albouy and H. R. Dullin. Relative equilibria of the 3-body problem in $\R^4$. J. Geom. Mech. 12 (2020), 323--341. \href{https://arxiv.org/abs/2002.00649v1}{arXiv:2002.00649v1}.
\bibitem{B4} Quantitative high-speed volume decay, almost-everywhere global completeness, and strong-force barriers for the power-law four-body problem. Sponsored by A. Bora. \href{https://hexagonmath.org/abs/2701.00560v1}{Hexagon 2701.00560v1} (2027).
\bibitem{B5} Quantitative high-speed volume decay and almost-everywhere global completeness for the spatial power-law five-body problem. Sponsored by A. Bora. \href{https://hexagonmath.org/abs/2701.00617v1}{Hexagon 2701.00617v1} (2027).
\bibitem{FK} S. Fleischer and A. Knauf. \href{https://doi.org/10.1007/s00205-019-01406-4}{Improbability of collisions in $n$-body systems}. Arch. Ration. Mech. Anal. 234 (2019), 1007--1039. \href{https://arxiv.org/abs/1802.08564}{arXiv:1802.08564}.
\bibitem{five} P. Graham. Singularities are improbable for five Newtonian bodies in dimensions four to seven. \href{https://hexagonmath.org/abs/2701.00924v1}{Hexagon 2701.00924v1} (2027).
\bibitem{G} P. Graham. Singularities are improbable for six and seven Newtonian bodies in high dimensions. \href{https://hexagonmath.org/abs/2701.00970v3}{Hexagon 2701.00970v3} (2027). \href{https://doi.org/10.5281/zenodo.25886887}{doi:10.5281/zenodo.25886887}.
\bibitem{OA} OpenAI. Sharp phase-volume thresholds for Newtonian explosion and superhyperbolic escape. \href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/Sharp-phase-volume-thresholds-for-Newtonian-explosion-and-superhyperbolic-escape-December-29-2026/paper.pdf}{Preprint}, December 29, 2026.
\bibitem{Simon} B. Simon. Fifteen problems in mathematical physics. In Perspectives in Mathematics, Birkh\"auser, Basel, 1984, 423--454. \href{https://math.caltech.edu/SimonPapers/R27.pdf}{Problem 1A}.
\bibitem{Tanaka} Almost-everywhere global classical motion for five Newtonian bodies. Submitted by T. Tanaka. \href{https://hexagonmath.org/abs/2612.03496v1}{Hexagon 2612.03496v1} (2026).
\bibitem{Sa} D. G. Saari. \href{https://doi.org/10.1016/0022-0396(77)90100-0}{A global existence theorem for the four-body problem of Newtonian mechanics}. J. Differential Equations 26 (1977), 80--111.
\bibitem{Fl} S. Fleischer. Improbability results on collision and non-collision orbits in multibody systems via the Poincar\'e surface method. PhD thesis, FAU Erlangen-N\"urnberg, 2018.
\bibitem{Kn} A. Knauf. \href{https://doi.org/10.1098/rsta.2017.0426}{Asymptotic velocity for four celestial bodies}. Philos. Trans. R. Soc. A 376 (2018), 20170426.
\end{thebibliography}
\end{document}